\PassOptionsToPackage{hypertexnames=false}{hyperref}
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  10pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{setspace}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1.9cm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{graphicx}
\usepackage{caption}
\AtBeginEnvironment{longtable}{\small}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  colorlinks=true,
  linkcolor={NavyBlue},
  filecolor={Maroon},
  citecolor={NavyBlue},
  urlcolor={NavyBlue},
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}

\setstretch{1.15}
\hypertarget{merger-reversals-in-quasi-geostrophic-vortex-pairs-with-matched-initial-velocities-on-finite-disks}{%
\section{Merger reversals in quasi-geostrophic vortex pairs with matched
initial velocities on finite
disks}\label{merger-reversals-in-quasi-geostrophic-vortex-pairs-with-matched-initial-velocities-on-finite-disks}}

\textbf{Rongzhen Dai}

Independent Researcher, Yangzhou, Jiangsu, China\\
Correspondence: dairongzhen3@gmail.com\\
ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}

\textbf{Funding.} This work received no external funding.\\
\textbf{Declaration of interests.} The author reports no conflict of
interest.

\hypertarget{abstract}{%
\subsection{Abstract}\label{abstract}}

We moved the inner radial transitions of both shielding rings in
like-signed vortex pairs in a one-layer quasi-geostrophic model while
holding the ring velocity coefficient and outer taper fixed. We
distinguished merger from two retained cores by anomaly
potential-vorticity connectivity, separate marker retention and centroid
separation across three thresholds and four observations from time 100
to 112. At separation 3.825 core scales and bearing \(45^\circ\)
(Example B), only the inner placement merged at rest and only the outer
placement merged in negative shear; we call this exchange of which
placement merges a \emph{merger reversal}. Such reversals occurred in
eleven of 576 bearing comparisons (11/170 with all four outcomes
definite) and six of 576 background comparisons (6/114 four-definite).
All seventeen involved negative shear; sixteen persisted on refinement
under individual-peak normalisation and all seventeen under common-peak
normalisation, while five persisted under both normalisations at
tightened limits (\(d_m<0.88\), \(\geq76\%\) retention) and two
background reversals sharing the same negative-shear pair in core set C
(\(90^\circ\), \(d=3.40\)) persisted at \(d_m<0.85\) and \(\geq80\%\)
retention (clearing the 80\% floor by one marker on the primary grid).
Within all 27 matched pairs involved, initial continuum velocities
agreed between placements throughout disks of radius 1.05 core scales
about both centres (beyond the 0.42-radius classification marker disks),
whereas discrete spectral residuals remained non-zero. Shifting a
24-unit pause in negative shear at fixed total exposure and identical
terminal background also reversed which placement merged. In separate
unequal-width tests, independently moving the two rings produced early
second-moment shape interactions that could have opposite signs on the
two central marker disks, as predicted by an ordered plane integral. For
simultaneous shifts, we measured the relative deflection between
centroid lines at initial material radii 0.42 and 1.05. Across both
trajectory grids, the largest absolute accumulated contribution came
from the companion ring at time 1.6 and from the receiving positive core
at time 24 in exactly 363 of 484 pairs (304 of 364 initially non-contact
pairs and 59 of 78 outcome-changing pairs), with 247 of those 363 pairs
undergoing multiple changes of leader on both grids rather than a single
transition; yet the best retrospective rule using only the time-24
angular sign matched majority accuracy (40/78) on both grids. Among 111
definite outcomes in five held-out families (160 configurations), adding
initial circulation to nine initial summaries and four time-12
measurements reduced the linear logistic Brier score from 0.11187 to
0.07990. However, 72.8\% of that gain came from pairs that retained two
cores at both placements and only 2.34\% from outcome-changing pairs;
the linear model missed all seven inner-placement mergers (0/7 both
before and after adding circulation, with inner-merger Brier error
worsening from 0.64261 to 0.85392), equal class weighting in evaluation
reversed the gain, and correct rankings fell from ten to seven of eleven
outcome-changing pairs.

\textbf{Significance statement.} Within each prescribed background,
shifting the inner transitions of both shielding rings left the initial
continuum velocity unchanged throughout central disks of radius 0.42
core scales (the tracked classification markers) and up to 1.05 core
scales in every reversal pair. The complete vortices were not identical
in potential vorticity or energy. Changing the background or initial
bearing reversed which placement merged under a multi-threshold,
four-observation material rule requiring one connected region to retain
at least 70\% of each initial marker population with centroids less than
0.90 core scales apart. In the principal held-out prediction test,
adding outer circulation reduced false alarms from eight to three but
increased probability error among mergers and reduced correct pairwise
ordering.

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\hypertarget{persistent-neighbours-and-merging-vortices}{%
\subsubsection{1.1. Persistent neighbours and merging
vortices}\label{persistent-neighbours-and-merging-vortices}}

The polar cyclones of Jupiter provide an example of like-signed vortices
remaining close for long periods. Juno revealed eight circumpolar
cyclones surrounding a central cyclone in the north and five surrounding
one in the south (Adriani et al.~2018). The radius of maximum azimuthal
wind is approximately 1,000 km, whereas estimates based on the outer
cloud structures extend to approximately 2,000--3,500 km. The apparent
proximity of the cyclones depends on which boundary is used.

Li et al.~(2020) obtained merger, persistent polygonal arrays and
disintegration of the polygonal pattern (e.g.~into tripoles) in a
spherical shallow-water model. Their calculations relate the radial
potential-vorticity shielding structure of a cyclone to its interaction
with neighbouring cyclones and the planetary vorticity gradient. Gavriel \& Kaspi (2021) examined the restoring
effects of the central cyclone, its neighbours and the planetary
gradient. Wind retrievals from the north polar region show anticyclonic
vorticity surrounding the cyclones (Ingersoll et al.~2022).
Distinguishing an individual cyclone's outer circulation from a band
shared by neighbours or a common polar background remains an
observational problem.

Oceanic mergers present a related difficulty. A common surface contour
can coexist with distinct concentrations of the original water masses.
Vertical rearrangement, partial absorption and filamentation complicate
the assignment of a horizontal merger. De Marez et al.~(2020) compared
5,867 algorithmically identified merger events with 1,600 idealised
numerical experiments analysed with the same detection algorithm. The physical interpretation of a detected event
additionally depends on the fate of the original core material.

These two natural systems motivate a common question. Given the initial
separation, core scales, intensity and surrounding flow, how much
additional information about the persistence of two cores or their
horizontal merger is contained in the radial distribution of the outer
circulation? A useful answer requires both a dynamical test and an
assessment of what can be measured.

\hypertarget{what-can-be-inferred-from-the-initial-external-flow}{%
\subsubsection{1.2. What can be inferred from the initial external
flow?}\label{what-can-be-inferred-from-the-initial-external-flow}}

The influence of shielding on merger is well established. Carton (1992,
figures 2--4) examined broad, weak outer rings, merger and disruption.
Valcke \& Verron (1997, §5, figures 6--8) investigated horizontal
shielding and the redistribution of annulus potential vorticity (PV)
into lateral poles in quasi-geostrophic models. Zoeller, Reinaud, Viúdez \& Dritschel
(2026, §3) showed how peripheral vorticity exchange in neutral vortex
pairs can produce a dipole moment, temporary separation and renewed
approach.

Ritchie \& Holland (1993, figures 9--11) obtained both approach and
separation while strong cores maintained a quasi-symmetric shape with
little distortion. The examples
differ in vortex construction or separation. Holland \& Dietachmayer
(1993, figures 3--9) distinguished outer deformation, radial advection
over the cores and subsequent rapid core distortion and merger. Their
figure 7 also shows that a secondary wind maximum and most of the
asymmetric vorticity structure can remain barely noticeable in the
height field.

Shin, Han \& Baik (2006, pp.~857--860, 863, 866--867) provide a
particularly close comparison: at a common initial separation of 400 km,
peak speed 30 m s\(^{-1}\) and radius of maximum wind 120 km (their
figures 3 and 9), changing the radial wind profile gave merger in one
case and separation in another (see also their figure 10 at 600 km and
the schematic mechanism in figure 14). Equality of these two wind
characteristics does not imply equality of the velocity over a finite
region. Here we require each change of shielding to leave the total
initial velocity unchanged at every point in disks about both vortex
centres. We then vary the environment or initial bearing to test whether
the two placements exchange their finite-window material outcomes.

To examine the information supplied by a radial profile, define the
velocity circulation about a vortex centre by

\[
\Gamma(r)=\oint_{|\boldsymbol x|=r}
                  \boldsymbol V\cdot\mathrm d\boldsymbol\ell .
\]

For an axisymmetric planar flow,

\[
V_\theta(r)=\frac{\Gamma(r)}{2\pi r},
\qquad
e_{r\theta}(r)
=\frac12\left(\frac{\mathrm dV_\theta}{\mathrm dr}
                    -\frac{V_\theta}{r}\right)
=\frac{\zeta(r)}2-\frac{\Gamma(r)}{2\pi r^2},
\tag{1}
\]

Matching circulation at one radius fixes the azimuthal speed there but
need not fix the local vorticity or strain. If the circulation change
vanishes throughout an open interval containing that radius, both the
velocity and strain changes vanish there.

The direct action of background shear offers a second comparison. In a
linear shear \(U=\sigma y\), the background contribution to the
separation of two points satisfies

\[
\frac{\dot d_{\rm bg}}{d}=\frac{\sigma}{2}\sin 2\alpha,
\]

This is the instantaneous point-separation result for linear shear. The
effects of applied strain or linear shear have been studied by Carton,
Maze \& Legras (2002), Trieling, Dam \& van Heijst (2010) and Folz \&
Nomura (2023), with initial-orientation dependence examined by Carton,
Maze \& Legras (2002) and Folz \& Nomura (2023). At fixed \(d,\alpha\)
and \(\sigma\), the expression gives the same initial direct stretching
rate for two ring placements. Section 2.1 gives the corresponding result
for the sinusoidal background used here.

Consider changing just one axisymmetric ring. With \(d>2R_s\), the two
disks of radius \(R_s\) sample distances from that ring's centre in the
intervals \([0,R_s]\) and \([d-R_s,d+R_s]\). The condition for its
velocity change to vanish on both disks is therefore

\[
\delta V_\theta(r)=0,\qquad
r\in[0,R_s]\cup[d-R_s,d+R_s].
\]

Equality of peak speeds, peak-speed radii or exterior circulations alone
does not imply this condition. We impose it on each ring independently,
with a positive gap between the disks and the support of the velocity
change. This construction permits both simultaneous and separate changes
of ring placement. We ask:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Can changing the radial placement of the two rings change the late
  material outcome, and can the direction of that change reverse with
  the environment or initial bearing?
\item
  What deformation results from the interaction of two independently
  displaced rings, and how does simultaneous displacement first affect
  relative motion at different material radii?
\item
  Does the initial circulation improve predictions for held-out families
  after accounting for specified initial flow characteristics and early
  material motion?
\end{enumerate}

The first question concerns a change of material outcome. For the
second, we derive an integral that predicts a signed short-time
deformation from the initial field. Its modified Bessel weights,
involving \(K_0\) and \(K_4\), depend on which vortex receives the
response. Near cancellation, the radial spread of the receiving ring and
that of its companion consequently have different effects. This
interaction is not a criterion for late merger. The third question tests
how much of the distinction between the flows survives in a restricted
set of measurements.

To keep the physical argument focused, the main text centres on four
load-bearing findings: (i) the velocity-matched construction, its
discrete numerical residuals, and the finite-window merger reversals
together with their threshold sensitivity (§§2--3); (ii) the finite-step
radial displacement budget, shear-timing interventions, fixed-receiver
nonlocal deformation and ordered short-time kernel, and the two-radius
source-switch diagnosis (§4); (iii) the local-information lower bound,
conditional predictive value of outer circulation, and observational
measurability limits (§5); and (iv) synthesis and boundaries (§6). Full
mathematical proofs, the 20-comparison reversal catalogue, and all
auxiliary historical, Gaussian-ring, complete-core, sensitivity and
observational-operator calculations are retained intact in Appendices
A--H.

\hypertarget{model-and-experimental-design}{%
\subsection{2. Model and experimental
design}\label{model-and-experimental-design}}

\hypertarget{quasi-geostrophic-evolution}{%
\subsubsection{2.1. Quasi-geostrophic
evolution}\label{quasi-geostrophic-evolution}}

Lengths are normalised by the bare-core scale \(a\), defined by the
radial e-folding distance of its initial PV. Time is normalised by the
inverse central bare-core PV. We use dimensionless variables below
unless physical units are given.

Let \(\kappa=L_d^{-1}\), where \(L_d\) is the deformation radius. The
anomaly streamfunction \(\psi\), PV \(q\) and induced velocity \((u,v)\)
satisfy

\[
q=(\nabla^2-\kappa^2)\psi,
\qquad
(u,v)=(-\psi_y,\psi_x).
\]

On a periodic square of side 24, define

\[
K=\frac{2\pi}{24},
\qquad
U(y)=\frac{\sigma}{K}\sin(Ky),
\qquad
\boldsymbol V=(u+U,v).
\]

The evolution equation is

\[
\begin{aligned}
\partial_t q+\partial_x[(u+U)q]+\partial_y(vq)
={}&-v[\beta+(K^2+\kappa^2)U]\\
&-\nu_4\nabla^4q,
\qquad \nu_4=2\times10^{-5}.
\end{aligned}
\tag{2}
\]

The four environments are a resting \(f\)-plane, a \(\beta\)-plane with
\(\beta=0.020\) and no imposed flow, and two shear flows with
\(\sigma=\pm0.025\) and \(\beta=0\). The background velocity derivative
at the centre of the domain is \(\sigma\).

For two points at \(\pm(d/2)(\cos\alpha,\sin\alpha)\), the initial
direct background contribution is

\[
\left.\frac{\dot d_{\rm bg}}{d}\right|_0
=\sigma\sin\alpha\cos\alpha\,
\operatorname{sinc}\left(\frac{Kd\sin\alpha}{2}\right),
\qquad
\operatorname{sinc} x=\frac{\sin x}{x},
\]

with \(\operatorname{sinc}0=1\). Averaging the prescribed velocity over
two initially uniform disks of radius \(R\) multiplies this expression
by \(2J_1(KR)/(KR)\), where \(J_1\) is the ordinary Bessel function.
Both factors are common to the two ring placements at a given
separation, bearing and background. The linear-shear expression in §1.2
is recovered in the long-wavelength limit.

The two positive bare cores have identical PV profiles

\[
f(r)=\exp(-r^p).
\]

To each we add the PV obtained by applying \(\nabla^2-\kappa^2\) to a
radial ring streamfunction. Its azimuthal velocity in the principal
matched experiment is

\[
V_c(r)=-\frac{0.28}{r}
H\left(\frac{r-c+0.26}{0.52}\right)
\left[1-H\left(\frac{r-2.36}{0.60}\right)\right],
\tag{3}
\]

where

\[
H(x)=
\begin{cases}
0,&x\leq0,\\
10x^3-15x^4+6x^5,&0<x<1,\\
1,&x\geq1.
\end{cases}
\]

The added azimuthal velocity vanishes at the origin and for
\(r\geq2.96\). Its streamfunction is obtained by radial integration with
zero exterior value. Both shielding components have the same negative
azimuthal sense about their respective centres, opposing the circulation
of the positive bare cores. The total tangential velocity need not
reverse.

We call \(c\) the ring placement. It is the midpoint of the inner
transition of \(rV_c\) from zero to \(-0.28\) over \([c-0.26,c+0.26]\).
We vary \(c\) while keeping the coefficient, transition width and outer
taper at \(2.36\leq r\leq2.96\) fixed. This changes the radial extent of
the shielding flow rather than translating the entire profile rigidly.

The inner placement \(I\) has \(c=1.55\) and the outer placement \(O\)
has \(c=2.06\). For the simultaneous change of both rings from \(OO\) to
\(II\) we write

\[
\Delta X=X_{II}-X_{OO}.
\]

Mixed placements \(IO\) and \(OI\) allow the two sides to be examined
separately. The two letters specify the initial left and right
placements, respectively. Appendix E.1 describes how a half-turn can be
used to express a right-hand observation as a left-hand response in the
exchanged configuration.

The prescribed centres are at \(\pm(d/2)(\cos\alpha,\sin\alpha)\). Left
and right refer to the centres with the minus and plus signs,
respectively, irrespective of the orientation of the pair in the
computational domain.

\hypertarget{matching-the-velocity-throughout-the-central-disks-and-discrete-residuals}{%
\subsubsection{2.2. Matching the velocity throughout the central disks
and discrete
residuals}\label{matching-the-velocity-throughout-the-central-disks-and-discrete-residuals}}

The two velocities in (3) differ only for

\[
1.29<r<2.32.
\tag{4}
\]

For the construction (3), a disk of radius

\[
R<\min(1.29,d-2.32)
\]

about either prescribed centre has a positive gap from both regions of
changed velocity. The first bound excludes the change around its own
centre, and the second excludes the change around its companion. At the
smallest principal separation, \(d=3.125\), the limiting radius is
0.805. The material populations used to determine the late outcomes
start in smaller disks of radius \(R_s=0.42\).

The initial continuum velocity difference thus vanishes in an open
neighbourhood of each material disk, as do all its spatial derivatives.
In particular, the velocity gradients and the initial rates of change of
position covariance agree for identically seeded populations. The match
holds for either ring displacement separately and for both together.

The external-field interpretation depends on the inversion operator. For
an axisymmetric PV distribution of compact support on the unbounded
plane and \(\kappa>0\), the exterior streamfunction is

\[
\psi_{\rm ext}(r)=-\frac{\mathcal W[q]}{2\pi}K_0(\kappa r),
\qquad
\mathcal W[q]=\int q(\boldsymbol x)I_0(\kappa r)\,\mathrm dA ,
\tag{5}
\]

where \(I_n\) and \(K_n\) are modified Bessel functions. For a compactly
supported streamfunction change \(\delta\psi\), integration by parts
gives

\[
\begin{aligned}
\mathcal W[\delta q]
&=\int I_0(\kappa r)(\nabla^2-\kappa^2)\delta\psi\,\mathrm dA\\
&=\int\delta\psi(\nabla^2-\kappa^2)I_0(\kappa r)\,\mathrm dA
=0.
\end{aligned}
\]

This cancellation concerns the change of external field. The original
bare cores retain their mutual induction. In the continuous periodic
problem, applying the same modified Helmholtz operator to construct and
invert the ring PV recovers the prescribed compact streamfunction
change. No unbounded-plane approximation is required for the velocity
match. Zero exterior-field moment and zero area-integrated PV are
different conditions. In an earlier control, two profiles with zero
area-integrated PV had weighted moments of \(-0.2296\) and \(-0.5147\).
Eight computations constructed with zero weighted moment retained two
cores.

The matched quantity is the velocity field, not the complete core state.
For a single ring let \(F=\psi_I-\psi_O\), with both exterior
streamfunctions set to zero. Since \(F'=V_I-V_O\leq0\) and the change is
non-trivial,

\[
F(r)=-\int_r^\infty F'(s)\,\mathrm ds>0
\qquad (r\leq R_s).
\]

The companion's streamfunction change vanishes on this disk. The inward
displacement thus produces a negative constant PV offset,

\[
\Delta q=-\kappa^2F<0,\qquad
\nabla\Delta q=0.
\]

For each complete ring velocity component,

\[
\int\zeta_{\rm ring}\,\mathrm dA
=2\pi[rV_c(r)]_0^\infty=0.
\]

This compensation of relative vorticity does not imply equal
area-integrated PV. Indeed, for a single ring change
\(\int (\nabla^2-\kappa^2)F\,\mathrm dA=-\kappa^2\int F\,\mathrm dA<0\).
The initial peak PV used for relative thresholds, the energy and the
circulation at intermediate radii can also differ. An earlier
energy-matching experiment reduced the inner-ring amplitude until both
placements merged, although their material aspect ratios at time 12 were
still 1.534 and 2.396. Energy therefore remains a possible contributor
to the late outcome.

The continuum match is not exact after spectral truncation. Let \(F_h\)
denote the difference of the tabulated ring streamfunctions, \(r_L,r_R\)
the distances from the two centres, and \(\mathcal P_N\) the
trigonometric interpolation of grid samples followed by the Fourier
cutoff in §2.3. Before bilinear interpolation to the markers, the
initial velocity difference in exact arithmetic is

\[
\Delta\boldsymbol V_N
=\nabla^\perp\mathcal P_N
   [F_h(r_L)+F_h(r_R)].
\]

The bare-core coefficients cancel and the modified Helmholtz multipliers
used in initialisation and inversion cancel. At fixed centres, grid and
ring parameters, this residual is therefore independent of \(p,L_d\) and
the common background. A non-zero finite Fourier field cannot vanish
throughout an open disk.

Across the 484 matched pairs in §4.4, the largest recorded initial
difference in the axial component of the small-disk mean relative
velocity on the primary grid was \(1.40\times10^{-5}\). This projected
mean does not bound the pointwise velocity residual or the initial
angular-rate residual. Table 1a quantifies the actual initial
discretization residuals on both trajectory grids, evaluated at the
sampled marker nodes (so the pointwise entry is the maximum over the 256
golden-angle nodes rather than a continuum supremum).

\textbf{Table 1a. Initial discretization residuals between the \(II\)
and \(OO\) placements on the two trajectory grids.} The continuum
velocity match is exact on the small disks in all 484 pairs and on both
disks in the 364 non-contact pairs (\(d\geq3.40\)). For the 120 contact
pairs (\(d=3.125\)), the continuum initial angular rate is
\(-4.094861\times10^{-4}\) and the exact-velocity \(8\times16\) node
quadrature gives \(-3.811753\times10^{-4}\) (6.91\% smaller in magnitude
prior to spectral truncation and bilinear interpolation).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Initial diagnostic quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(176^2\) grid
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(224^2\) grid
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Example B (\(d=3.825\), \(45^\circ\)): \(\max|\Delta\boldsymbol V|\)
over 256 golden-angle markers & \(1.253\times10^{-3}\) &
\(4.876\times10^{-4}\) \\
Example B: initial two-radius angular rate \(\dot\Phi_{\rm sampled}(0)\)
(continuum \(=0\)) & \(+6.925\times10^{-6}\) &
\(-2.180\times10^{-6}\) \\
364 non-contact pairs (\(d\geq3.40\)):
\(\max|\dot\Phi_{\rm sampled}(0)|\) & \(3.220\times10^{-5}\) &
\(6.854\times10^{-6}\) \\
120 contact pairs (\(d=3.125\)): range of \(\dot\Phi_{\rm sampled}(0)\)
(\(10^{-4}\)) & \(-5.383\) to \(-5.039\) & \(-4.555\) to \(-4.499\) \\
\end{longtable}

Accordingly, exact velocity matching is a property of the continuum
initial fields, whereas late classifications are established for the
specified discrete integrations and verified across the two resolutions.

\hypertarget{integration-and-material-populations}{%
\subsubsection{2.3. Integration and material
populations}\label{integration-and-material-populations}}

The principal integrations use a \(176^2\) Fourier grid, two-thirds
truncation in each coordinate, third-order strong-stability-preserving
Runge--Kutta integration and \(\Delta t=0.16\). The refinement uses
\(224^2\) and \(\Delta t=0.08\). For initialisation, radial distances
use the nearest periodic image of each centre. The ring streamfunction
is tabulated by trapezoidal integration of (3) on a radial grid of
spacing 0.001 from 0 to 3 and interpolated linearly. Its Fourier
coefficients are multiplied by the modified Helmholtz symbol, added to
the bare-core PV coefficients and truncated. The nonlinear fluxes in (2)
are evaluated in physical space and truncated after transformation.

The field and markers advance through the same Runge--Kutta stages.
Marker velocities are interpolated bilinearly using periodic grid
coordinates. The marker coordinates themselves are advanced
continuously, without folding each position back into the basic square
after each step.

Each central disk has 128 equal-weight markers. With \(j=0,\ldots,127\),
the radii and angles on the left are

\[
r_j=0.42\sqrt{\frac{j+1/2}{128}},
\qquad
\phi_j=(j+1/2)\pi(3-\sqrt5)+\alpha .
\]

The right-hand pattern is obtained by a half-turn. The finite set has a
small centroid offset from the prescribed centre. We use the measured
initial marker separation in displacement budgets.

The two-radius diagnostic in §4.4 (and Appendix F) uses separate passive
populations with \(n_r=8\) equal-area radial intervals and \(n_a=16\)
equally spaced azimuths per ring. To avoid mixing laboratory and local
angles, let \(\vartheta_{j\ell}=\gamma_j+2\pi\ell/16\)
(\(\ell=0,\ldots,15\)) denote the local azimuth measured
counterclockwise from the direction pointing towards the companion
vortex, with node radii \(\rho_j=R\sqrt{(j+\xi_j)/8}\)
(\(j=0,\ldots,7\)). In the actual calculations, \(\xi_j=1/2\) and
\(\gamma_j=0\), giving laboratory angles
\(\theta_{j\ell}=\alpha+\vartheta_{j\ell}\) on the left disk and the
half-turn counterparts \(\alpha+\pi+\vartheta_{j\ell}\) on the right
disk. Appendix F.2 examines the convergence of the initial angular rate
under quadrature mesh refinement. The two populations at \(R=0.42\) and
\(R=1.05\) overlap initially; they are neither disjoint annuli nor the
golden-angle populations used to assign late material outcomes.

\hypertarget{a-finite-window-material-outcome}{%
\subsubsection{2.4. A finite-window material
outcome}\label{a-finite-window-material-outcome}}

The distinction between the origin and destination of material is
important in defining merger. Von Hardenberg et al.~(2000, §4.4, figure
11) defined a merger time using the fraction of the total number of
seeded particles entering a central region. Trieling, Velasco Fuentes \&
van Heijst (2005, equations 5--6) examined circulation retained by
individual cores and by the pair. De Marez et al.~(2017, §6, figure 21)
compared the contributions of two initial vortices to a merged core near
a slope. These measurements answer different questions about the
original populations.

Suppose that a non-empty region contains \(a_1\) and \(a_2\) markers
from populations initially containing \(N_1\) and \(N_2\). Write its
composition and pooled retention as

\[
c=\frac{a_1}{a_1+a_2},
\qquad
h=\frac{a_1+a_2}{N_1+N_2}.
\]

Neither quantity alone generally determines whether both populations
meet a retention requirement. Given the initial population sizes, the
two together recover the separate fractions:

\[
\frac{a_1}{N_1}=ch\frac{N_1+N_2}{N_1},
\qquad
\frac{a_2}{N_2}=(1-c)h\frac{N_1+N_2}{N_2}.
\]

We use the original denominators directly to follow each population
through successive connected-component measurements. The distinction
matters even for equal initial populations. In an earlier set of 72
background-flow experiments, six outcomes were mergers, 36 retained two
cores and 30 were unresolved. One common PV region retained 100\% of one
population and only 46.1\% of the other. The corresponding pooled
fraction for equal populations is approximately 73\%, above a 70\%
requirement that the second population fails.

At intervals of four time units, the anomaly PV is smoothed with a
periodic Gaussian of standard deviation 0.12. Diagnostic copies of this
field and the marker positions are translated by the nearest integer
grid displacement that centres the combined marker centroid. This
translation does not change the spectral state, the continuously
advanced marker coordinates or the phase of the prescribed background.
At each of three levels, \(0.45\), \(0.55\) and \(0.65\) times the
initial unsmoothed maximum of the individual run, we identify regions at
or above the level by four-neighbour connectivity in the translated
array, without joining opposite edges. We retain regions of area at
least 0.23 and assign markers to their nearest grid points.

Let \(d_m\) be the Euclidean distance between the two marker centroids,
calculated from the continuously advanced positions. The outcome at one
level and time is:

\begin{itemize}
\tightlist
\item
  \textbf{Two retained cores, \(D\).} Exactly two qualifying regions,
  each containing at least 70\% of its own original population and at
  most 20\% of the other, with \(d_m>1.35\).
\item
  \textbf{Merger, \(M\).} Exactly one qualifying region containing at
  least 70\% of each population, with \(d_m<0.90\).
\item
  \textbf{Unresolved.} Every other result.
\end{itemize}

All three levels must give the same definite outcome at each of
\(t=100,104,108,112\), and that outcome must agree across the four
times. In addition, every translated marker must remain more than 0.25
from the boundary at every four-unit observation from 0 to 112. Failure
of either requirement gives an unresolved outcome.

The resulting label describes a specified late window. In earlier
extended integrations, two branches at \(d=4.00\) first completed the
four-observation merger requirement at times 240 and 244. In another
configuration at \(d=3.27\), a temporary merger classification was
followed by an unresolved state with centroid separation only
0.123--0.213 and high-level retention of 60.94--67.97\%. With 128
markers, 89 and 90 retained particles lie on opposite sides of the 70\%
requirement. These examples preclude treating every unresolved result as
ordinary right censoring.

\hypertarget{experimental-units}{%
\subsubsection{2.5. Experimental units}\label{experimental-units}}

A \emph{core set} specifies the bare-core exponent \(p\) and deformation
radius \(L_d\). A \emph{prediction family} additionally fixes the
initial bearing \(\alpha\). Table 1 lists the five held-out prediction
families and a separate reference family. In the orientation experiment
we retain the core-set names while varying the bearing independently.

\textbf{Table 1. Core parameters and bearings in the prediction
experiment.}

\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Core set & \(p\) & \(L_d\) & Prediction bearing \(\alpha\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & 2.37 & 2.83 & \(0^\circ\) \\
B & 2.73 & 3.24 & \(45^\circ\) \\
C & 2.05 & 3.45 & \(45^\circ\) \\
D & 1.75 & 2.65 & \(20^\circ\) \\
E & 2.70 & 3.15 & \(110^\circ\) \\
Reference & 1.80 & 2.40 & \(0^\circ\) \\
\end{longtable}

At its listed bearing, each prediction family contributes four
environments, four separations, \(3.125\), \(3.40\), \(3.625\) and
\(3.825\), and two ring placements. This gives 160 configurations for
A--E and 32 for the reference family, denoted \(P_0\).

A \emph{configuration} is one evolution with a specified ring placement.
A \emph{matched pair} contains its \(II\) and \(OO\) evolutions. We
write the \(II\) outcome first, so \(MD\) denotes merger only at the
inner placement and \(DM\) merger only at the outer placement. A
\emph{strict reversal} compares two conditions, differing in one
controlled quantity, for which one pair has outcome \(MD\) and the other
\(DM\).

Repeated integrations of the same configuration, alternative marker
assignments and successive frames provide checks on the measurements.
They do not increase the number of physical configurations.

The experiments use the following distinct comparisons.

\begin{itemize}
\tightlist
\item
  \textbf{Simultaneous displacement (§§3, 4.1--4.2, 4.4 and Appendix
  F).} The two placements in (3) are compared at fixed core parameters,
  separation, bearing and background using §2.4. The two-radius
  diagnostic uses separate passive populations without changing these
  labels.
\item
  \textbf{Independent ring displacements (§4.3 and Appendix E).}
  Fixed-receiver comparisons and the ordered-kernel test (using
  transition family (18)) evaluate a four-placement interaction rather
  than the simultaneous-placement contrast.
\item
  \textbf{Prediction and observational constraints (§5 and Appendices
  G--H).} The ten-family training collection and the new matched
  experiments use §2.4; the historical transfer collection retains its
  original labels without the boundary-margin check. The five held-out
  and reference families also enter the expanded dynamical experiment
  and are not additional independent configurations.
\item
  \textbf{Earlier local-transition and mixed-retention controls
  (Appendix D).} Earlier resting reference-profile and mixed-placement
  tests used periodic connectivity, allowed additional qualifying
  regions and assigned markers by flooring grid coordinates in the
  primary analysis.
\end{itemize}

\hypertarget{merger-reversals-under-matched-initial-disk-velocities}{%
\subsection{3. Merger reversals under matched initial disk
velocities}\label{merger-reversals-under-matched-initial-disk-velocities}}

\hypertarget{example-b-background-driven-merger-reversal-and-threshold-margins}{%
\subsubsection{3.1. Example B: background-driven merger reversal and
threshold
margins}\label{example-b-background-driven-merger-reversal-and-threshold-margins}}

Consider core set B at \(p=2.73\), \(L_d=3.24\), \(d=3.825\) and
\(\alpha=45^\circ\). At rest, \(II\) merged and \(OO\) retained two
cores. With \(\sigma=-0.025\), \(II\) retained two cores and \(OO\)
merged. All four classifications persisted on refinement.

Here \(d-2.32=1.505\). The continuum velocity match therefore extends to
every disk radius below 1.29, including the entire bare-core e-folding
disk of radius one about each centre. The markers used for
classification initially occupy only the central 0.42. The match is
between placements within each background, not between the resting and
sheared flows. The initial axial difference of the marker-mean relative
velocities on the primary grid was approximately \(5.73\times10^{-6}\)
in both comparisons.

The late observations on the primary grid under individual anomaly-PV
peak normalisation are given below. Each entry gives \(d_m\), followed
in parentheses by the smallest retained count out of 128 over both
original populations and all three thresholds at that time. The column
\(n_c\) gives the number of qualifying components, which was the same at
every threshold and time in each of these four evolutions.

\[
\begin{array}{ccr|rrrr}
\text{Background}&\text{Placement}&n_c&
100&104&108&112\\ \hline
\text{Rest}&II&1&
0.55902\ (100)&0.53072\ (101)&0.40007\ (99)&0.34980\ (97)\\
\text{Rest}&OO&2&
5.86588\ (128)&5.87284\ (128)&5.89275\ (128)&5.90175\ (128)\\
\sigma=-0.025&II&2&
4.59489\ (125)&4.19854\ (120)&4.00046\ (124)&4.04962\ (120)\\
\sigma=-0.025&OO&1&
0.74642\ (103)&0.59979\ (102)&0.62857\ (108)&0.88573\ (101)
\end{array}
\]

Neither two-core evolution assigned any marker to the other population's
component. The smallest retention was \(97/128=75.78\%\), and the
minimum distance of any translated marker from the box boundary over the
scheduled observations exceeded 8.07.

The four records also delimit the sensitivity to the classification
thresholds. Among the two merging evolutions the largest late separation
was 0.885732, for \(OO\) in negative shear at time 112, only 0.01427
below the merger limit. Among the two retained-core evolutions the
smallest was 4.000461, for \(II\) in negative shear at time 108. With
the PV regions and marker assignments fixed, the four classifications
persist for a common retention requirement no greater than \(97/128\), a
merger distance limit above the recorded merger maximum and a two-core
distance limit below the recorded two-core minimum.

Two retrospective changes illustrate the limits of this result. Reducing
the merger distance limit alone to 0.88 would leave \(OO\) in negative
shear unresolved. Raising the retention requirement alone to 76\% would
leave \(II\) at rest unresolved. Both changes affect a measurement at
time 112. These are reclassifications of the primary-grid records, not
additional flow integrations.

On the refined \(224^2\) grid (\(\Delta t=0.08\)), all four
classifications persisted across every threshold and late observation
under both the individual-peak and common-peak rules. The late
separations at \(t=100,104,108,112\) (with the smallest retained count
out of 128 in parentheses) were \(0.56445\ (105)\), \(0.53417\ (105)\),
\(0.40710\ (104)\) and \(0.36290\ (105)\) for \(II\) at rest;
\(5.86612\ (128)\), \(5.87409\ (128)\), \(5.89373\ (128)\) and
\(5.90136\ (128)\) for \(OO\) at rest; \(4.58902\ (127)\),
\(4.18799\ (126)\), \(4.00793\ (126)\) and \(4.06353\ (126)\) for \(II\)
in negative shear; and \(0.75010\ (105)\), \(0.60143\ (107)\),
\(0.63050\ (105)\) and \(0.89016\ (101)\) for \(OO\) in negative shear
(under individual anomaly-PV peak normalisation; the corresponding
\(t=112\) minimum retention under common-peak normalisation is
\(99/128\), still well above \(70\%\)). Thus the minimum own retention
increased on refinement for \(II\) at rest (from 75.78\% to 81.25\%) and
\(II\) in negative shear (from 93.75\% to 98.44\%), whereas the
\(t=112\) separation of the merging \(OO\) evolution in negative shear
moved slightly closer to the 0.90 threshold (\(0.89016\), margin
\(0.00984\)), reinforcing that the classification applies strictly to
the specified finite window and thresholds.

\begin{figure}[p]
\centering
\includegraphics[width=\linewidth]{figures/P135_Fig1_ExampleB_Reversal_Trajectories.pdf}
\caption*{\textbf{Figure 1.} Example B merger reversal ($p=2.73$, $L_d=3.24$, $\alpha=45^\circ$, $d_0=3.825$) on the $176^2$ grid. (a) Marker-centroid separation $d_m(t)$ for the four evolutions---resting $II$ (merger, X038), resting $OO$ (two retained cores, X039), negative-shear $II$ (two retained cores, X062) and negative-shear $OO$ (merger, X063)---together with the merger ($0.90$) and two-core ($1.35$) separation limits and the late classification window $t\in[100,112]$. (b) Exact finite-step radial displacement contrast $\Delta d_m=\Delta U^*+\Delta Q^*$ over $t\in[0,112]$ (\S4.1), with a vertical marker at $t=20$ where the negative-shear $\Delta d_m$ returns to positive values (after a brief early positive reading $\Delta d_m(4)=+0.01027$ followed by negative values at $t=8,12,16$) and remains positive at every subsequent four-unit observation through $t=112$. (c) Dedicated unoccluded zoom over $t\in[12,24]$ resolving this return to positive $\Delta Q^*$ and $\Delta d_m$ between $t=16$ and $t=20$ despite the opposing negative direct background contrast $\Delta U^*$.}
\end{figure}

\begin{figure}[p]
\centering
\includegraphics[width=0.95\linewidth,height=0.80\textheight,keepaspectratio]{figures/P135_Fig2_ExampleB_PV_Markers.pdf}
\caption*{\textbf{Figure 2.} Smoothed anomaly PV $\widetilde{q}/q_{\max}(0)$ (shading, pixel-centred on the spectral grid with zero coordinate offset relative to the contours), classification threshold contours at $0.45$ (dashed), $0.55$ (dash-dotted) and $0.65$ (solid), and the two 128-particle central marker populations (blue and amber) for Example B ($\alpha=45^\circ$, $d_0=3.825$, $176^2$) at $t=0,20,48$ and $112$. Each frame is centred on the combined marker centroid by the periodic diagnostic shift of \S2.4 and displays the instantaneous marker-centroid separation $d_m$. Same-solver trajectory replay reproduces all four archived $t=112$ separations to within $1.8\times10^{-14}$ (maximum discrepancy $1.754\times10^{-14}$).}
\end{figure}

Under the specified rule, changing the background reverses which
placement merges at fixed bare-core parameters, separation, bearing and
ring-velocity coefficient. Section 4.1--4.2 examines the development of
the separation contrasts and the effects of modifying background
advection and PV-gradient forcing separately.

\hypertarget{reversals-across-bearings-and-backgrounds-and-threshold-sensitivity}{%
\subsubsection{3.2. Reversals across bearings and backgrounds, and
threshold
sensitivity}\label{reversals-across-bearings-and-backgrounds-and-threshold-sensitivity}}

In the five held-out prediction families, 42 of 80 matched pairs had two
definite outcomes. Eleven changed outcome when the rings moved. Five
merged only at \(II\) and six only at \(OO\). For example, the resting
pair in prediction family A at its prescribed bearing of \(0^\circ\) and
\(d=3.825\) merged only at \(II\), the opposite ordering to the
reference-profile transition at 3.45.

The orientation experiment crossed the six core sets in table 1 with
four initial bearings, \(0^\circ,45^\circ,90^\circ,135^\circ\), four
environments and four separations. This gives
\(6\times4\times4\times4=384\) matched pairs. The expanded experiment
added 32 pairs at the original bearings of D (\(20^\circ\)) and E
(\(110^\circ\)), four pairs with \((p,L_d)=(2.6,3.0)\) at \(100^\circ\)
and \(d=3.45\), and 32 pairs for each of the crossed core-parameter sets
\(BC\) (\(p=2.73, L_d=3.45\)) and \(CB\) (\(p=2.05, L_d=3.24\)), each
tested at the two diagonal bearings \(45^\circ\) and \(135^\circ\), the
four separations \(3.125, 3.40, 3.625, 3.825\), and all four
environments (128 runs in total across \(BC\) and \(CB\)). We denote
these three additional core sets by \(P_4\), \(BC\) and \(CB\),
respectively. The resulting 484 matched pairs comprise 968
configurations.

\textbf{Table 3. Outcomes at the two ring positions.} The collections
overlap. The expanded collection contains all 192 configurations from
table 1 and eight configurations from the historical training
collection.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Paired outcome
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Five held-out families
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Orientation experiment
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Expanded experiment
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(MD\) & 5 & 31 & 40 \\
\(DM\) & 6 & 32 & 38 \\
\(DD\) & 31 & 109 & 137 \\
\(MM\) & 0 & 0 & 0 \\
At least one unresolved & 38 & 212 & 269 \\
\textbf{Total pairs} & \textbf{80} & \textbf{384} & \textbf{484} \\
\end{longtable}

In the orientation experiment, 172 of 384 matched pairs had two definite
outcomes and 63 had opposite outcomes. In the expanded experiment, 215
pairs had two definite outcomes. Of the remaining 269 pairs, 183 had one
definite outcome and 86 had neither outcome definite.

Among the 215 complete pairs, changing the placement changed the
material classification in \(78/215=36.3\%\). The merger fractions at
\(II\) and \(OO\) were nevertheless \(40/215\) and \(38/215\),
respectively, a difference of only 0.93 percentage points. The small
difference between these two fractions conceals substantial changes in
opposite directions within matched pairs.

The choice of denominator matters even for the sign of the marginal
difference. The 183 pairs with just one definite outcome comprised 81
\(D?\), 71 \(?D\), ten \(M?\) and 21 \(?M\). Counting every definite
configuration at each placement separately therefore gives

\[
\frac{40+10}{215+81+10}=\frac{50}{306}
\quad\text{at }II,\qquad
\frac{38+21}{215+71+21}=\frac{59}{307}
\quad\text{at }OO .
\]

The ordering of these fractions is reversed. Their denominators contain
different sets of conditions, so this is not a matched comparison of the
two placements. Neither calculation assigns an outcome to an unresolved
configuration.

A strict reversal requires two matched pairs with opposite orderings,
\(MD\) and \(DM\), differing in one controlled quantity. For the bearing
comparison we fix the core set, separation and environment; for the
background comparison we fix the core set, separation and bearing. Each
grouping of the orientation experiment contains 96 groups of four
matched pairs, giving \(96\binom42=576\) comparisons by design.

Let \(n_g\) be the number of pairs with two definite outcomes in group
\(g\). In either grouping \(\sum_g n_g=172\). The number of comparisons
with four definite outcomes is \(\sum_g\binom{n_g}{2}\), whereas the
number of strict reversals is \(\sum_g n_{MD,g}n_{DM,g}\). Direct
verification of the complete comparison table confirms 170 four-definite
bearing comparisons and 114 four-definite background comparisons. The
respective reversal counts are therefore 11/170 and 6/114 among the
four-definite comparisons, or 11/576 and 6/576 over the full designs.
These denominators describe different aspects of the experiment, not the
prevalence of either effect in natural encounters.

The seventeen reversals involved 27 distinct matched pairs. Eleven
comparisons used no configuration from the earlier 192-configuration
prediction and reference collection at its original bearings, five
reused two configurations each and one reused all four. They are
controlled comparisons, not seventeen independent prediction tests.

All seventeen principal reversals involved negative shear. The eleven
bearing reversals occurred in seven groups, each with \(\sigma=-0.025\).
The six background reversals occurred in five groups: four compared rest
with negative shear and two compared opposite shears. This concentration
identifies the conditions under which the reversals were found; it does
not establish negative shear as a necessary condition. Nor did a change
of bearing in negative shear always reverse the ordering. In B at
\(d=3.625\), the outcomes at \(0^\circ,45^\circ,90^\circ,135^\circ\)
were \(DD\), \(DM\), \(MD\) and \(MD\), respectively.

Core set C gives a more restrictive comparison. In negative shear, at
both \(d=3.40\) and \(3.625\), the horizontal bearing gave \(DM\) and
the vertical bearing gave \(MD\). At both bearings the initial direct
radial stretching rate in §2.1 vanishes, for the points and for the
uniform disks. The transverse motion differs: the direct angular rate
for the two points is \[
\dot\alpha_{\rm bg}(0)=
-\sigma\sin^2\alpha\,
\operatorname{sinc}\left(\frac{Kd\sin\alpha}{2}\right).
\] Equality of the initial direct radial rate therefore does not
determine the placement ordering even at fixed shear and fixed
separation.

With the individual initial PV maxima used in §2.4, sixteen of the
seventeen reversals remained definite on refinement. The exception
involved \(OO\) in core set C at \(90^\circ\), \(d=3.825\), in negative
shear, which became unresolved. All six background reversals persisted.
In the common-peak control, the reference PV peak for both placements of
a matched pair is the arithmetic mean of their two initial unsmoothed
\textbf{anomaly-PV} maxima (including both bare cores and shielding
rings and excluding the prescribed background),
\((\mathrm{peak}_{II}+\mathrm{peak}_{OO})/2\), leaving the \(0.45\),
\(0.55\) and \(0.65\) level ratios, centroid-distance limits and
marker-retention thresholds unchanged. The common-peak classifications
retained all seventeen principal reversals on both grids. The sole
refinement loss under individual-peak normalisation---\(OO\) in core set
C at \(90^\circ\), \(d=3.825\) in negative shear---arises at \(t=100\)
on the lowest (\(0.45\)) threshold, where individual-peak normalisation
merges the outer envelope into one connected component containing 100\%
of both marker populations while their centroids remain \(3.48881\)
apart (failing both \(M\) and \(D\)), whereas common-peak normalisation
splits the same frame into two components each retaining 100\% of its
own population. This control changes the PV threshold normalisation, not
the centroid-distance or material-retention requirements. Appendix C
lists the conditions and the refinement exception.

In the resting environment, all 48 comparisons under a \(90^\circ\)
rotation preserved the paired outcomes. The change in terminal
separation contrast was below \(1.6\times10^{-13}\). A quarter-turn
preserves the square periodic domain. This check does not exclude
periodic-image effects between orientations that are not related by a
symmetry of the square.

For the displacement and deflection analyses we retain twenty selected
reversals involving 33 distinct matched pairs. In addition to the
seventeen principal comparisons, these include \(135^\circ\) versus
\(45^\circ\) in negative shear for \(BC\) at \(d=3.625\) and \(CB\) at
\(d=3.825\), and opposite shears for \(P_4\) at \(d=3.45\). Nineteen
remained definite under the individual-peak rule on refinement. Appendix
C gives the conditions, displacement margins and assigned initial
deflection orders.

The smallest separation among these 33 conditions is 3.40. Consequently,

\[
\min(1.29,d-2.32)\geq1.08>1.05.
\]

Thus in all 33 conditions of the twenty selected reversals, the initial
continuum velocity match between placements extends beyond the bare-core
e-folding disk at both centres. It includes both material radii used in
§4.4, with a minimum gap of 0.03 from the changed-velocity region. Table
1a and Appendix F.2 distinguish this continuum gap from its numerical
resolution.

A separate set of 128 comparisons between the original bearings of D and
E and the four principal bearings identified two further reversals in E.
These are outside the twenty selected comparisons. Changing \(p\) alone
or \(L_d\) alone gave no complete reversal in 64 comparisons each, of
which 45 and 37, respectively, contained unresolved outcomes. These
incomplete comparisons limit what can be inferred about the separate
effects of the two core parameters.

Neither inward nor outward displacement universally favours merger. The
numerical experiments exhibit both orderings for continuum initial
conditions matched throughout the central disks. Persistence of all
seventeen primary reversals under the common-peak test shows that
different threshold normalisations are not required to obtain them. This
test does not remove the physical PV differences between the placements.

To test whether the reversals depend critically on the specific
classification limits illustrated for Example B, we re-evaluated all 17
primary reversals across both grids (\(176^2\) and \(224^2\)) and both
peak normalisations from the archived frame records while holding the PV
regions, marker assignments, area limit and boundary margin fixed (table
3a).

\textbf{Table 3a. Post-hoc threshold sensitivity of the 17 primary
reversals across both grids (\(176^2\) and \(224^2\)).} Each entry
counts how many of the fixed 17 primary comparisons persist as strict
reversals on both grids simultaneously when the merger distance limit
and/or minimum own-marker retention requirement are tightened (for 128
markers, 70\% and 76\% require at least 90 and 98 retained particles,
respectively). Failed comparisons move to unresolved; none flip to the
opposite definite outcome.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Merger distance limit, minimum retention
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Individual anomaly-PV peak
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Common anomaly-PV peak
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Both normalisations
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(<0.90\), \(\geq70\%\) (principal rule) & 16 & 17 & 16 \\
\(<0.88\), \(\geq70\%\) & 14 & 15 & 14 \\
\(<0.90\), \(\geq76\%\) & 5 & 7 & 5 \\
\(<0.88\), \(\geq76\%\) & 5 & 7 & 5 \\
\(<0.85\), \(\geq80\%\) & 2 & 2 & 2 \\
\end{longtable}

Reversal counts are substantially more sensitive to the retention floor
than to tightening the merger distance limit from \(0.90\) to \(0.88\).
Five primary reversals survive simultaneous tightening to \(d_m<0.88\)
and \(\geq76\%\) retention on both grids and both normalisations: two
background reversals in core set C at \(d=3.40\), \(90^\circ\) (negative
shear versus rest, and negative versus positive shear), and three
negative-shear bearing reversals (\(B\) at \(d=3.625\), \(135^\circ\) vs
\(45^\circ\); \(C\) at \(d=3.625\), \(135^\circ\) vs \(0^\circ\); and
\(C\) at \(d=3.825\), \(135^\circ\) vs \(45^\circ\)). Tightening still
further to \(d_m<0.85\) and \(\geq80\%\) retention (\(\geq103/128\)
particles per population at all three levels and four late observations
on both grids and both normalisations) leaves two surviving background
reversals---both in \textbf{Example C} (\(p=2.05\), \(L_d=3.45\),
\(\alpha=90^\circ\), \(d=3.40\), figure 3a). Relative to Example
B---where the \(t=112\) merging separation in negative shear lies within
\(0.00984\) of \(0.90\) on the refined grid and resting \(II\) reaches
\(97/128=75.78\%\) retention on the primary grid---Example C combines
vanishing initial direct radial stretching (\(\sin 2\alpha=0\)) with
wider margins under the principal (\(<0.90\), \(\geq70\%\)) rule: across
both grids, its merging evolutions stay at or below \(0.8407\) with at
least \(104/128=81.25\%\) own-marker retention, while its two-core
evolutions stay above \(4.20\). Under the stricter \(<0.85\),
\(\geq80\%\) test itself, however, the margin is narrow: both surviving
comparisons share the single negative-shear \(MD\) pair, whose merging
\(II\) branch clears the 80\% (\(103/128\)) floor by just one marker
(\(104/128\) on \(176^2\)) and the \(0.85\) distance limit by \(0.0093\)
(\(0.8407\) on \(224^2\) at \(t=108\)). These two comparisons are
therefore not independent replicates, nor is 80\% proposed as a physical
threshold; rather, Example C shows that the principal-rule reversals do
not rest solely on cases as close to the \(0.90\)/\(70\%\) boundary as
Example B.

\begin{figure}[p]
\centering
\includegraphics[width=\linewidth]{figures/P135_Fig3_ExampleC_MultiAlt_Counterexample.pdf}
\caption*{\textbf{Figure 3.} Co-primary reversal example, multiple-switch source sequence and finite-time displacement counterexample ($176^2$ and $224^2$). (a) Example C ($p=2.05$, $L_d=3.45$, $\alpha=90^\circ$, $d_0=3.40$) across resting ($DM$), positive-shear ($DM$) and negative-shear ($MD$) backgrounds on $176^2$; the two background reversals share the negative-shear $MD$ pair and survive tightening to $d_m<0.85$ and $\geq80\%$ retention on both grids and both anomaly-PV peak normalisations (by a one-marker retention margin on $176^2$; table 3a). (b) Accumulated angular-contrast magnitudes $|\widehat{\Phi}_k(t)|$ for the companion ring and receiving positive core in core set B at $135^\circ$, $d_0=3.625$ in negative shear ($224^2$ curves, $176^2$ markers, full $0.16$-step archive), illustrating the four-stage leader sequence (\texttt{companion ring} $\to$ \texttt{own core} $\to$ \texttt{companion ring} $\to$ \texttt{own core}) observed on both grids in 114 of the 247 pairs that changed leader at least twice (out of 363 endpoint-switching pairs; \S4.4). For the illustrated pair, the three switches (vertical dashed lines) occurred at $t=7.20$, $8.96$ and $12.16$ on both grids. (c) Direct-background counterexample in core set D at $135^\circ$, $d_0=3.125$ in negative shear ($DM$), where at $t=24$ the positive direct background contrast $\Delta U^*=+0.16061$ overrides the negative induced contrast $\Delta Q^*=-0.07486$ to produce $\Delta d_m=+0.08575$ (\S4.1). Earlier local reference-profile tests and mixed-placement retention asymmetries are documented in Appendix D.}
\end{figure}

\hypertarget{displacement-budget-timing-interventions-and-nonlocal-mechanisms}{%
\subsection{4. Displacement budget, timing interventions and nonlocal
mechanisms}\label{displacement-budget-timing-interventions-and-nonlocal-mechanisms}}

\hypertarget{exact-finite-step-radial-displacement-budget}{%
\subsubsection{4.1. Exact finite-step radial displacement
budget}\label{exact-finite-step-radial-displacement-budget}}

Let \(\boldsymbol r\) be the right-minus-left difference of the
small-disk marker centroids on their continuously followed coordinate
branches, and let \(d_m=|\boldsymbol r|\). Once material has been
exchanged, these centroids still refer to the two original populations;
they need not be the centres of two identifiable vortices. For one
Runge--Kutta step, split the relative displacement into contributions
\(\boldsymbol B\) from the prescribed background and \(\boldsymbol Q\)
from the induced field. Both are computed from the actual three stage
velocities with weights \((1,1,4)/6\).

Writing primes for the updated quantities,

\[
\boldsymbol r'-\boldsymbol r=\boldsymbol B+\boldsymbol Q.
\]

The difference of squared distances gives

\[
\begin{aligned}
d_m'-d_m&=\boldsymbol g\cdot\boldsymbol B+
                 \boldsymbol g\cdot\boldsymbol Q,\\
\boldsymbol g&=\frac{\boldsymbol r'+\boldsymbol r}{d_m'+d_m}.
\end{aligned}
\tag{23}
\]

The magnitude of \(\boldsymbol g\) is retained as defined in (23).
Further normalisation would destroy the identity.

Summing the two projected terms over time gives the cumulative direct
background displacement \(U^*\) and induced displacement \(Q^*\). The
initial measured separations agree between the placements, hence

\[
\Delta d_m=\Delta U^*+\Delta Q^*.
\tag{24}
\]

The \(\beta\) effect enters through \(Q^*\). The imposed shear acts
directly through \(U^*\) and changes both the PV transport and gradient
response entering \(Q^*\).

Example B (§3.1, figure 1b,c) illustrates this distinction. In negative
shear, \(\Delta d_m\) was already weakly positive at \(t=4\)
(\(+0.01027\), with \(\Delta U^*=-0.00016\) and \(\Delta Q^*=+0.01044\))
before turning negative prior to \(t=12\): at time 12, \(\Delta d_m\)
was negative both at rest (\(-0.12103\)) and in negative shear
(\(-0.09838\)). At time 16 the two contrasts were still negative,
\(-0.33839\) and \(-0.13213\). At time 20 the resting contrast was
\(-0.49701\), whereas the sheared contrast was \[
\Delta d_m=+0.09268,\qquad
\Delta U^*=-0.04061,\qquad
\Delta Q^*=+0.13329 .
\] At this observation the induced displacement had already reversed the
sheared separation ordering despite an opposing direct background
contribution. At time 112 the contrasts were \(-5.55194\) at rest and
\(+3.16388\) in negative shear.

For a strict reversal, define \(\mathcal D\) as the value at the \(DM\)
condition minus that at the \(MD\) condition. This ordering uses the
known terminal outcomes. At the terminal observation write

\[
x=\Delta d_{m,MD},\qquad
y=\Delta d_{m,DM},\qquad
u=\mathcal D\Delta U^*.
\]

The outcome criteria already imply \(x<-0.45\) and \(y>0.45\).
Exchanging the two realised direct background displacement contrasts
while leaving the induced contrasts unchanged gives \(x+u\) and \(y-u\).
The question is whether this arithmetic exchange is sufficient to
reverse either separation ordering.

In all seventeen primary comparisons and the three additional
comparisons in appendix C, the primary-grid displacements satisfied

\[
\Delta d_{m,MD}+\mathcal D\Delta U^*<0,
\qquad
\Delta d_{m,DM}-\mathcal D\Delta U^*>0.
\tag{25}
\]

The smaller signed distance from zero after the exchange is

\[
m_{\rm swap}=\min(-x,y)-u.
\]

The exchange and magnitude tests are related. Put \(w=y-x>0\). By (24),
\(\mathcal D\Delta Q^*=w-u\), and

\[
\begin{aligned}
\text{both orderings preserved}
&\quad\Longleftrightarrow\quad u<\min(-x,y),\\
|\mathcal D\Delta Q^*|>|\mathcal D\Delta U^*|
&\quad\Longleftrightarrow\quad (w-u)^2>u^2\\
&\quad\Longleftrightarrow\quad u<w/2 .
\end{aligned}
\]

Since \(\min(-x,y)\leq w/2\), a successful exchange test implies the
magnitude inequality. The two inequalities are not independent evidence.
Moreover, \(x<-0.45\) and \(y>0.45\) guarantee both whenever
\(u\leq0.45\). Only a larger positive direct contrast can challenge the
ordering in the exchange test.

Twelve of the seventeen primary reversals and all three additional
reversals had \(u\leq0.45\). In the remaining five primary comparisons,
two changes of background and three changes of bearing, the exchange
test is not guaranteed by the classification thresholds alone. All five
retained both separation orderings. The smallest margin was 1.37717 for
\(P_0\) at \(d=3.625\) in negative shear, comparing \(135^\circ\) with
\(0^\circ\). Its refined-grid margin was 1.37643.

Across the twenty selected reversals the measured extrema, rounded for
display, were \[
\begin{aligned}
(\min,\max)\,\mathcal D\Delta U^*
   &\simeq(-2.41241,\ 1.96862),\\
(\min,\max)\,\mathcal D\Delta Q^*
   &\simeq(6.78664,\ 11.45220).
\end{aligned}
\] Even the smallest induced contrast exceeded 2.8 times the largest
absolute direct contrast. Changing the bearing from \(90^\circ\) to
\(45^\circ\) in negative shear for core set B at \(d=3.625\), for
example, changed the direct contribution by \(-1.847\) and the induced
contribution by \(+9.007\).

The 33 distinct matched pairs in the selected reversals allow us to
examine the displacement balance before the classification window. On
the primary grid, \(\Delta Q^*(12)\) was negative in all 33. At time 20
it was negative in all seventeen \(MD\) conditions and positive in all
sixteen \(DM\) conditions. In nine of the sixteen \(DM\) conditions the
direct contribution \(\Delta U^*(20)\) was negative, in six it was
positive and in one it was zero.

The induced and total contrasts did not always have the same sign at
earlier times. For \(BC\) at \(45^\circ\), \(d=3.625\), in negative
shear, their balance at time 16 was

\[
\Delta Q^*=+0.00792,\qquad
\Delta U^*=-0.03744,\qquad
\Delta d_m=-0.02952.
\]

At times 24 and 112, a stronger inequality held across the selected
conditions. The primary-grid extrema were

\[
\begin{aligned}
\left(\min_j|\Delta Q_j^*(24)|,\ 
      \max_i|\Delta U_i^*(24)|\right)
    &\simeq(0.56136,\ 0.15507),\\
\left(\min_j|\Delta Q_j^*(112)|,\ 
      \max_i|\Delta U_i^*(112)|\right)
    &\simeq(3.29478,\ 2.18847).
\end{aligned}
\]

Thus for any two conditions \(i,j\) in this set,

\[
|\Delta Q_j^*(t)+\Delta U_i^*(t)|
\geq|\Delta Q_j^*(t)|-|\Delta U_i^*(t)|
>
\begin{cases}
0.406,&t=24,\\
1.106,&t=112.
\end{cases}
\]

Even an arbitrary reassignment of the realised direct displacement
contrasts would preserve the sign supplied by the induced contrast at
these two times. The time-24 inequality is not imposed by the late
separation thresholds. The selection of the 33 conditions nevertheless
uses their eventual outcomes.

Extending the pre-window sign audit from those 33 reversal conditions to
all 78 outcome-changing pairs in the expanded experiment reveals the
exact boundary of induced-displacement dominance. At \(t=20\), the sign
of \(\Delta Q^*\) agreed with the late outcome ordering in 70 of 78
pairs and total \(\Delta d_m\) in 71 of 78. By \(t=24\), total
\(\Delta d_m\) agreed with the late ordering in all 78 of 78 pairs,
whereas \(\Delta Q^*\) agreed in 77 of 78. The sole \(t=24\)
counterexample is core set D at \(\alpha=135^\circ\), \(d=3.125\) in
negative shear (outcome \(DM\), figure 3c), where
\(\Delta Q^*(24)=-0.07486\), \(\Delta U^*(24)=+0.16061\) and
\(\Delta d_m(24)=+0.08575\): at this smallest separation (\(d=3.125\))
and oblique negative shear, direct background advection alone overturned
the opposing induced contrast at \(t=24\). Induced-displacement
dominance is therefore strong across the non-contact reversal conditions
(\(d\geq3.40\)) but is not universal at the closest separation.

The induced term was further divided into the positive-core, ring and
background-response fields of Appendix E.3. In 14 configurations
followed to 112, the maximum recorded PV reconstruction error was
approximately \(1.67\times10^{-15}\) and the cumulative radial
displacement residual was below \(4\times10^{-14}\).

The budget establishes how the separation change was accumulated along
the realised trajectories. Neither exchanging two accumulated numbers
nor reconstructing the total displacement determines what the
trajectories would have been without a velocity source. The following
experiments change the equations or the timing of the forcing and
recompute the flow.

\hypertarget{background-advection-pv-gradient-forcing-and-shear-timing-reversals}{%
\subsubsection{4.2. Background advection, PV-gradient forcing and
shear-timing
reversals}\label{background-advection-pv-gradient-forcing-and-shear-timing-reversals}}

We separated the two appearances of the prescribed shear in (2). The
advection-only experiment retained \(U\) in PV and marker transport but
removed the associated background PV-gradient source. The gradient-only
experiment removed \(U\) from both transports but retained
\(-v(K^2+\kappa^2)U\) in the PV equation. Both retained induced
advection and the original dissipation. These are diagnostic
modifications of the equations, not alternative decompositions of a
single trajectory.

\textbf{Table 8. Environmental interventions.} Entries give the \(II\)
outcome followed by the \(OO\) outcome. A question mark denotes an
unresolved configuration.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Profile, bearing, separation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Shear
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Rest
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Advection only
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Gradient only
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Complete shear
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
B, \(45^\circ\), 3.825 & Positive & \(MD\) & \(DD\) & \(MD\) & \(DD\) \\
B, \(45^\circ\), 3.825 & Negative & \(MD\) & \(D?\) & \(?D\) & \(DM\) \\
\((2.6,3.0)\), \(100^\circ\), 3.45 & Positive & \(?D\) & \(DM\) & \(?D\)
& \(DM\) \\
\((2.6,3.0)\), \(100^\circ\), 3.45 & Negative & \(?D\) & \(M?\) & \(DD\)
& \(MD\) \\
\end{longtable}

Two effects of background advection in family B can be identified
without assigning either unresolved outcome. With the gradient source
absent, adding negative-shear advection changed \(II\) from merger to
two retained cores. With the gradient source present, adding the same
advection changed \(OO\) from two retained cores to merger. These are
interventions at different fixed placements and different settings of
the gradient source.

In the absence of gradient forcing, adding positive-shear advection also
changed \(II\) from merger to two retained cores. Thus the two signs of
imposed shear gave the same change of this outcome despite opposite
initial direct separation rates at \(45^\circ\) (§2.1).

Neither diagnostic modification in negative shear yielded two definite
outcomes for B. The controls therefore do not establish that both terms
are individually necessary for the complete reversal. For the
\((2.6,3.0)\) profile in positive shear, advection alone reproduced the
complete-shear ordering.

We next varied the timing of the environment while keeping anomaly PV
and marker positions continuous at each switch. Write \(s=0.025\) and
prescribe \[
\sigma(t)=\sigma_0+
   (\sigma_1-\sigma_0)\mathbf 1_{[h,h+\tau)}(t),
\qquad 0\leq t\leq112,\qquad \beta=0.
\] Both the imposed advection and the associated PV-gradient term follow
this schedule; switches occur at four-unit interval boundaries
(divisible by both time steps), with all three Runge--Kutta stages of
each step sharing a constant background. We used
\((\sigma_1,\sigma_0)=(0,-s),(-s,0)\) for B at \(45^\circ\),
\(d=3.825\), and \((+s,-s),(-s,+s)\) for \(P_4\) at \(100^\circ\),
\(d=3.45\). Each schedule was tested with \(\tau=24\) and 48.

Comparing \(h=0\) with \(h=112-\tau\) produced four strict reversals in
eight comparisons on both grids. Two other comparisons had a \(DD\) pair
at one condition and two contained unresolved outcomes.

To impose the same background throughout the final 16 time units,
including the entire classification window, we instead compared \(h=0\)
with \(h=96-\tau\). Two of the eight comparisons gave strict reversals
on both grids:

\begin{itemize}
\tightlist
\item
  \textbf{B, a pause in negative shear.} With
  \((\sigma_1,\sigma_0)=(0,-s)\), the environment was at rest during
  \(0\leq t<24\) or \(72\leq t<96\) and in negative shear at all other
  times. The respective outcomes were \(MD\) and \(DM\) on both grids.
\item
  \textbf{\(P_4\), a reversal of shear.} With
  \((\sigma_1,\sigma_0)=(+s,-s)\), the same two 24-unit intervals
  contained positive shear within an otherwise negative-shear evolution.
  The respective outcomes were \(DM\) and \(MD\) on both grids.
\end{itemize}

Of the other six comparisons, two had a \(DD\) pair at one condition and
four contained primary-grid unresolved outcomes. One of the latter
became a strict reversal on refinement. In B, applying negative shear in
an otherwise resting environment during \(0\leq t<48\) gave \(DM\) on
both grids. Moving that application to \(48\leq t<96\) gave \(?D\) on
the primary grid and \(MD\) on refinement. The common initial-peak
control also gave \(MD\) on the primary grid. Pausing negative shear
during \(48\leq t<96\), rather than applying it during that interval,
gave \(D?\) on both grids.

The two reversals common to both grids show that equal durations of
exposure and an identical final environment do not determine which
placement merges. Initial velocities match between placements within
each schedule, not between schedules.

\hypertarget{fixed-receiver-nonlocal-deformation-and-the-ordered-short-time-kernel}{%
\subsubsection{4.3. Fixed-receiver nonlocal deformation and the ordered
short-time
kernel}\label{fixed-receiver-nonlocal-deformation-and-the-ordered-short-time-kernel}}

Before turning to the initial-field calculation, we note an even
stronger finite-time control from the earlier equal-width quintic-ring
series (Appendix E.1--E.2).

A retrospective contrast within the twelve principal profile--background
combinations holds the receiving ring at \(O\) and moves only the
companion ring. At \(d=3.45\), the receiving disk lies at least
\(3.45-0.42=3.03\) from the companion centre, beyond the complete taper
at 2.96. The companion's streamfunction change vanishes in an open
neighbourhood of this disk. Consequently the initial streamfunction, PV
and velocity fields all agree there between \(OO\) and \(OI\). The
constant PV offset in §2.2 occurs at the companion, whose own ring is
moved, not at this receiver.

For common prescribed fields, the local difference of the initial PV
tendencies also vanishes in the evolution equation below. This implies
that the difference of the streamfunction tendencies satisfies the
homogeneous modified Helmholtz equation in the receiving disk. It does
not imply that its gradient vanishes: the inversion depends on the PV
tendency outside the disk.

The recorded initial total log-elongation rates differed by at most
\(3\times10^{-6}\). At time 12,

\[
Y_{OO}-Y_{OI}=0.268017\ \text{to}\ 0.453835
\]

on \(256^2\). The corresponding aspect ratios were 30.7--57.4\% greater.
The coarser grid gave differences of 0.268371--0.452459.

Fixing the receiving ring at \(I\) exposed an exception. In the
clockwise case with \((p,L_d)=(2.9,2.6)\), \(Y_{IO}-Y_{II}=-0.007295\)
while \(Y_{OO}-Y_{OI}=+0.268017\). The original time-integrated
contribution budget had a residual of 0.008405, larger than the first
difference. A later calculation with finer output reduced the residual
to approximately \(2.7\times10^{-6}\).

The finite-time contrasts above require integrating the evolving flow.
We next derive a nonlocal deformation response that can be calculated
directly from the initial field.

Return to fixed left and right labels and define the four-configuration
interaction

\[
\mathcal I X=X_{OO}-X_{OI}-X_{IO}+X_{II}.
\tag{12}
\]

Let \(m_L=X_{OI}-X_{II}\) and \(m_R=X_{IO}-X_{II}\) be the effects of
moving the left and right rings outward separately from \(II\). Then

\[
\Delta X=-(m_L+m_R+\mathcal I X).
\]

The mixed difference \(\mathcal I X\) measures how the effect of moving
one ring depends on the placement of the other. Even its exact value
does not determine the simultaneous-placement contrast \(\Delta X\)
without the two single-ring effects. It also differs from a comparison
of two sides within one flow.

On the unbounded plane, place the centres at \((0,0)\) and \((d,0)\) and
denote distances from them by \(u,v\). Outward motion of the left and
right rings adds streamfunctions \(a(u)\) and \(b(v)\). Let \(a'(u)\)
and \(b'(v)\) be compactly supported, piecewise smooth \(C^2\) changes
in azimuthal velocity. Assume a positive gap between their supports and
both initially uniform receiving disks, a decaying modified Helmholtz
inverse with \(\kappa>0\), and trajectories with the right accelerations
required to differentiate the disk moments at initialisation.

To specify the dependence of the calculation on the imposed flow, write
\(\boldsymbol V_e\) for its prescribed velocity and \(\boldsymbol G_e\)
for the prescribed background PV gradient. The equations relevant to the
initial interaction are

\[
\begin{aligned}
\partial_tq={}&-\{\psi,q\}
-\boldsymbol V_e\cdot\nabla q
-\nabla^\perp\psi\cdot\boldsymbol G_e
-\nu_4\nabla^4q,\\
\dot{\boldsymbol X}={}&
\nabla^\perp\psi(\boldsymbol X,t)+\boldsymbol V_e(\boldsymbol X,t).
\end{aligned}
\]

Equation (2) has \(\boldsymbol V_e=(U,0)\) and
\(\boldsymbol G_e=(0,\beta+(K^2+\kappa^2)U)\). Prescribed advection
without a background PV response corresponds to \(\boldsymbol G_e=0\).
The distinction matters for finite-time evolution. For the initial
four-placement interaction, however, all terms other than
\(-\{\psi,q\}\) are linear in the anomaly and have zero mixed difference
when the prescribed fields are common to the four configurations. Taking
(12) therefore gives

\[
\begin{aligned}
S_{\rm mix}
&=\mathcal I q_t(0)\\
&=-\{a,\nabla^2b\}-\{b,\nabla^2a\},\\
(\nabla^2-\kappa^2)\Psi_{\rm mix}&=S_{\rm mix},
\end{aligned}
\tag{13}
\]

with \(\{a,b\}=a_xb_y-a_yb_x\). Before cancellation, the two remaining
cross-terms are \(-\{a,(\nabla^2-\kappa^2)b\}\) and
\(-\{b,(\nabla^2-\kappa^2)a\}\). Their parts proportional to
\(\kappa^2\) cancel by antisymmetry. The common background, the linear
gradient response and the linear dissipation make no contribution to
this initial mixed source.

The source in (13) is confined to the overlap of the two velocity
changes. This differs from the overlap condition for interaction of
fully shielded vortices with zero exterior velocity considered by Crowdy
(2002). The original vortices here retain their mutual induction even if
the two changes have disjoint support.

In fact, in every one of the 384 principal matched pairs,
\(1.29<d/2<2.32\). The midpoint lies inside both velocity-change
regions, so their overlap alone cannot distinguish the two merger
orderings. This overlap is also distinct from contact between a
receiving material disk and a velocity-change region, examined in
Appendix F.2.

For a uniform material disk of radius \(R_s\) at centre \(x_i\), define
\(Z_i\) in fixed coordinates along and across the \emph{initial} line of
centres. The common velocity products in its second derivative cancel.
The mixed source is odd about the centre line, and the regular modified
Helmholtz field in the disk selects its second angular harmonic.
Consequently,

\[
C_i^{(2)}
=\lim_{t\downarrow0}\frac{\mathcal I Z_i}{t^2}
=-\frac{8I_2(\kappa R_s)}{(\kappa R_s)^2}
               \partial_{xy}\Psi_{\rm mix}(x_i,0).
\tag{14}
\]

Both coefficients are real.

The two receiving disks sample this source differently. Put
\(f_L(u)=ua'(u)\) and \(f_R(v)=vb'(v)\). At the upper intersection of
the circles of radii \(u,v\), let \(\phi,\chi\) be the interior base
angles at the two centres and \(y\) the altitude. Define

\[
P=\frac{\kappa^4 I_2(\kappa R_s)}
        {\pi(\kappa R_s)^2}
\]

and

\[
T(u,v)=\frac{2P}{d\,y}
\left[
K_0(\kappa u)\cos(\phi-\chi)
-K_4(\kappa u)\cos(3\phi+\chi)
\right]
\tag{15}
\]

for \(|u-v|<d<u+v\), with \(T=0\) outside this domain. The ordered
integral is

\[
(C_L^{(2)},C_R^{(2)})
=\iint f_L(u)f_R(v)
       \big(T(u,v),T(v,u)\big)\,\mathrm du\,\mathrm dv .
\tag{16}
\]

The derivation and local behaviour near cancellation are given in
appendix A. Exchanging the two arguments changes both the angular
weights and the radial attenuation. Overlap alone therefore determines
neither the magnitude nor the sign of the response.

For identical radial changes, \(f_L=f_R\), exchanging the integration
variables in (16) gives

\[
C_L^{(2)}=C_R^{(2)}.
\]

Moreover, the common background does not enter (13)--(16). Thus opposite
signs on the two disks in an unequal-width experiment cannot by
themselves explain the bearing- or background-dependent merger reversals
of the equal-width experiments in §3.

To determine how the two radial distributions enter differently,
consider non-negative \(f_L,f_R\) with positive integrals and the same
mean radius. The diagonal thin-ring kernel has a unique zero \(r_*\) in
\(d/2<r<d/\sqrt2\). At that zero,

\[
G_*=T_u+T_v>0,\qquad T_{uu}<T_{vv}<0.
\]

Normalise each radial change by its integral. For independent radii of
the form \(r+\lambda X_i\), where \(X_i\) are bounded, centred and
symmetrically distributed with variances \(v_i\), the local zero
locations satisfy

\[
r_R-r_L=
\frac{(v_L-v_R)(T_{uu}-T_{vv})}{2G_*}\lambda^2
+O(\lambda^4).
\tag{17}
\]

Both radial variances shift the local cancellation towards larger mean
radii. The coefficient multiplying the receiving-side variance is
strictly larger than that multiplying the companion-side variance for
every finite positive deformation radius under the stated support and
symmetry conditions. For \(v_L<v_R\), a sufficiently narrow family has
\(C_L^{(2)}>0>C_R^{(2)}\) between the two local zeros. Cancellation is
possible even while the velocity changes overlap. These conclusions are
local in width and mean radius; they do not establish global uniqueness
of a zero for a broad ring.

For the finite-width test we used a separate ring family,

\[
V_c(s)=-\frac{g}{s}
 F_m\left(\frac{s-c+w}{2w}\right)
 \left[1-F_m\left(\frac{s-2.58}{0.44}\right)\right],
\tag{18}
\]

where \(F_m\) is the cumulative distribution function of a
\(\mathrm{Beta}(m,m)\) variable, extended by zero and one. The two
candidate radii were \(r\pm b\), with \(r=1.96\) and \(b=0.255\), giving
1.705 and 2.215. They differ from the principal radii 1.55 and 2.06 in
(3). For the largest half-width, 0.34, the velocity change is confined
to radii between 1.365 and 2.555. Even at the smallest separation, 3.42,
the nearest point of the opposite receiving disk is at radius 3.00. Thus
the finite-width controls independently satisfy the initial velocity
match while varying the radial spread of each change at fixed radial
integral and mean radius.

If \(r+b+w<2.58\), the radial change \(s(V_{r+b}-V_{r-b})\) has integral
\(2bg\) and mean radius \(r\). Its normalised distribution is the sum of
a uniform variable on \([r-b,r+b]\) and the independent increment
\(w(2B_m-1)\), where \(B_m\sim\mathrm{Beta}(m,m)\). With
\(b=0.255\lambda\) and \(w_i=\bar w_i\lambda\),

\[
v_i=\frac{0.255^2}{3}+\frac{\bar w_i^2}{2m+1}.
\]

The bare-core parameters of A, B and C are those in table 1. Their
\((g,m)\) values were \((0.245,3)\), \((0.320,4)\) and \((0.280,5)\). A
had no imposed flow. For B and C, a prescribed streamfunction near the
midpoint was

\[
\psi_e=\frac{\epsilon}{2}
[X^2-Y_{\rm lab}^2+\eta_e(X^2+Y_{\rm lab}^2)],
\]

with \(\epsilon=0.01228864\), \(\eta_e=+1,-1\), respectively, and
initial bearing \(45^\circ\). Within midpoint distance \(s<7\), the
prescribed velocity is consequently

\[
\boldsymbol V_e
=\epsilon\big((1-\eta_e)Y_{\rm lab},(1+\eta_e)X\big).
\]

Outside this region the streamfunction is multiplied by
\(1-F_7((s-7)/3.5)\) before differentiation. The test used transport by
the prescribed plus induced velocity and common linear dissipation. The
cancellation of the prescribed-flow terms in (13) concerns the initial
mixed response, not the subsequent evolution under these different
flows.

For each profile A, B and C, the initial test used half-widths
\((0.14,0.34)\) at separations 3.42, 3.45 and 3.48, together with the
near-equal-width pair \((w_L,w_R)=(0.24,0.27)\) at \(d=3.45\). Each
comparison requires the four ring placements in (12). The finite-width
tests cross the circle-tangency boundary, so the local expansion about
the diagonal cannot replace the full integral.

For the widths in table 7, the function entering (16) on either side is
explicitly

\[
f_w(s)=g\left[
F_m\left(\frac{s-1.705+w}{2w}\right)
-F_m\left(\frac{s-2.215+w}{2w}\right)
\right].
\]

Write \(\ell_w=1.705-w\) and \(h_w=2.215+w\). For a left width \(w_L\)
and right width \(w_R\), the left-disk prediction is

\[
C_L^{(2)}(w_L,w_R)=
\int_{\ell_{w_L}}^{h_{w_L}} f_{w_L}(u)
\int_{\max(\ell_{w_R},d-u)}^{h_{w_R}}
 f_{w_R}(v)T(u,v)\,\mathrm dv\,\mathrm du .
\]

Here \(|u-v|<d\) throughout the radial supports; the other triangle
inequality sets the lower limit of the inner integral. The substitution
\(v=d-u+\xi^2\) resolves the tangency at \(u+v=d\). The right-disk
prediction uses \(T(v,u)\). We split the integration at the transition
endpoints.

\textbf{Table 7. Mixed shape coefficients at \(d=3.45\) (all
coefficients in units of \(10^{-6}\)).} Part (a) gives
\(10^6(C_L^{(2)},C_R^{(2)})\) for \((w_L,w_R)=(0.14,0.34)\). Part (b)
gives the six fixed-receiver controls at \(d=3.45\) holding \(w_L\)
fixed while increasing \(w_R\) from 0.14 to 0.34, comparing the local
equal-width rule, the ordered plane integral \(C_L^{(2)}\), and the
\(512^2\) and \(384^2\) tracer extrapolations. The last two columns
report the leading elongation projection
\(J_L=\lim_{t\downarrow0}\mathcal I Y_L/t^2\) and axial-angle projection
\(K_L=\lim_{t\downarrow0}\mathcal I\theta_L/t\) (in radians) from (19);
slashes separate the plane-integral prediction (left) and the \(512^2\)
tracer extrapolation (right), not a ratio.

\textbf{(a) Primary unequal-width pair \((w_L,w_R)=(0.14,0.34)\)}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Profile
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Plane integral \(10^6(C_L^{(2)},C_R^{(2)})\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Tracers \(512^2\) \(10^6(C_L^{(2)},C_R^{(2)})\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & \((+21.72,-73.40)\) & \((+21.52,-73.63)\) \\
B & \((+57.67,-71.33)\) & \((+57.81,-71.60)\) \\
C & \((+55.43,-26.73)\) & \((+55.69,-26.96)\) \\
\end{longtable}

\textbf{(b) Six fixed-receiver controls (\(w_L\) fixed,
\(w_R \in \{0.14, 0.34\}\))}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0857}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1143}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Profile
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fixed \(w_L\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Companion \(w_R\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Local-width rule (\(10^6\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Ordered integral \(10^6 C_L^{(2)}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(512^2\) extrap.
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(384^2\) extrap.
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Integral / \(512^2\) \(10^6 J_L\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Integral / \(512^2\) \(10^6 K_L\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & 0.22 & 0.14 & +4.85 & +11.89 & +11.65 & +12.13 & 0.00 / -0.005 &
+97.93 / +97.20 \\
A & 0.22 & 0.34 & +4.85 & -10.06 & -10.21 & -9.93 & 0.00 / +0.004 &
-82.86 / -83.04 \\
B & 0.25 & 0.14 & +6.62 & +20.73 & +20.50 & +20.44 & +7.63 / +7.73 &
+144.34 / +142.40 \\
B & 0.25 & 0.34 & +6.62 & -9.61 & -9.76 & -9.58 & -3.54 / -3.42 & -66.93
/ -68.49 \\
C & 0.28 & 0.14 & +2.36 & +14.38 & +14.17 & +14.17 & +4.82 / +4.84 &
+92.46 / +91.51 \\
C & 0.28 & 0.34 & +2.36 & -4.81 & -4.97 & -4.91 & -1.61 / -1.58 & -30.90
/ -31.66 \\
\end{longtable}

The opposite signs of the left- and right-disk entries in table 7(a)
describe a single four-placement comparison measured on the two
receiving disks. A further control is needed to distinguish the ordered
integral from a rule based only on the receiving width. In the initial
twelve four-placement tests, replacing the companion width by the
receiving width gave all 24 coefficient signs correctly, although its
mean absolute error was \(18.99\times10^{-6}\), compared with
\(0.20\times10^{-6}\) for (16).

The six additional tests were selected using the integral to distinguish
these explanations. Holding \(w_L\) fixed while increasing \(w_R\) from
0.14 to 0.34 changed the plane-integral prediction \(10^6C_L^{(2)}\) by
\(-21.94\), \(-30.34\) and \(-19.19\) in A, B and C, respectively,
matching the corresponding \(512^2\) tracer-extrapolated shifts
(\(-21.86\), \(-30.26\) and \(-19.14\)) to within \(0.085\times10^{-6}\)
(unrounded shift discrepancies \(0.0847\), \(0.0849\) and
\(0.0517\times10^{-6}\); individual-case discrepancies across the six
controls reach \(0.24011\times10^{-6}\)), with all six signs repeated on
\(384^2\). In contrast, replacing the companion width by the fixed local
width yielded constant positive values of \(+4.85\), \(+6.62\) and
\(+2.36\). Any rule insensitive to companion width can recover at most
three of the six signs. This control falsifies local-width rules;
because these six cases were selected using the integral, they are not a
blind test.

For profile B at \(d=3.45\), (17) predicts a gap of
\(0.0103694\lambda^2\) between the two cancellation radii. At
\(\lambda=1/8\) the calculated gap was 0.00016219, compared with
0.00016202 predicted. At full width the roots were 1.95486 and 1.96598.
The quadratic estimates of 1.97397 and 1.98434 preserved their ordering
and overestimated both locations.

The signed interaction in (14) is a component of the normalised second
moment, not the elongation itself. For an initially circular disk with
common \(Z'(0)=A_0\ne0\), choose continuous axial angles in all four
placements with the same limiting value \(\arg(A_0)/2\) as
\(t\downarrow0\). Expanding the modulus and phase, or equivalently
perturbing the simple eigenvalues of the leading anisotropic covariance,
gives

\[
\lim_{t\downarrow0}
\left(
\frac{\operatorname{Re}\mathcal I Z}{t^2},
\frac{\mathcal I Y}{t^2},
\frac{\mathcal I\theta}{t}
\right)
=
C_i^{(2)}
\left(
1,\frac{\operatorname{Re}A_0}{|A_0|},
-\frac{\operatorname{Im}A_0}{2|A_0|^2}
\right).
\tag{19}
\]

For A, the leading elongation interaction vanishes. Both disks can
elongate while the signed shape interactions have opposite signs. If
\(A_0=0\), the projection factors in (19) do not apply: the leading
modulus and direction must be determined separately for each placement.

Short integrations on \(384^2\) and \(512^2\) with time step 0.00625
used 640-point quadrature disks. For each normalised quantity \(Q(t)\)
in (19), we extrapolated to initialisation using \(2Q(0.05)-Q(0.10)\).
The twelve initial comparisons provide 24 receiving-disk coefficients
and three projections per coefficient. The eight leading elongation
projections in A vanish, leaving 64 potentially non-zero projected
signs. The extrapolation check gave agreement for all 64 non-zero signs
on both grids. These projections share the same initial fields and do
not represent 64 independent prediction events.

Two projections had incorrect signs at \(t=0.10\) itself, both for B at
widths \((0.24,0.27)\). A retrospective correction based on the
equal-width cancellation recovered those signs. The linear drift
estimate of the equal-width elongation zero, 0.270737, remained above
the directly calculated 0.269548 and the combined refinement value
0.269512.

Over \(0.10\leq t\leq14.4\), integrating the projected strain in
Appendix E.1 reconstructed the changes of the elongation interaction to
within \(2.54\times10^{-7}\) on \(384^2\). Integrating its magnitude
without the alignment factor gave the wrong sign on both sides for B and
C.

All twelve flows represented by the three profiles and four placements
in the \(d=3.45\), \((0.14,0.34)\) comparison retained two identifiable
cores at the sampled times through 14.4. The minimum own retention was
89.4\%. The initial opposite shape-interaction signs first ended between
1.5 and 1.6 in A, 1.8 and 1.9 in B, and 1.2 and 1.3 in C.

The late-window integrations on \(192^2\) and \(256^2\) used the earlier
classification procedure with periodic connectivity, floor-based marker
assignment and allowance for additional qualifying regions. Seven flows
retained two cores and five were unresolved. None merged. The five
unresolved flows failed the highest-level retention requirement, with
minima of 57.3--68.0\%. The assignment sensitivities are reported in
Appendix D.4.

The ordered kernel thus predicts an early, signed, four-flow response
and distinguishes the effects of the two transition widths. These long
integrations provide no merger cases from which to infer its ability to
predict the direction of a late outcome change.

\hypertarget{relative-motion-at-two-material-radii-and-exact-source-switch-counts}{%
\subsubsection{4.4. Relative motion at two material radii and exact
source-switch
counts}\label{relative-motion-at-two-material-radii-and-exact-source-switch-counts}}

To diagnose how the evolving PV sources drive relative motion between
different radial regions of the cores without depending on a
complete-core centroid definition (Appendix F.1), we follow the
continuous phase of the ratio of centroid lines at two initial material
radii (\(R_s=0.42\) and \(R_b=1.05\), §2.3):

\[
\Phi=\Delta\operatorname{unwrap}\arg(A_{R_b}/A_{R_s}),
\qquad
L_s=\Delta[|A_{R_s}(t)|-|A_{R_s}(0)|].
\tag{26}
\]

Combining the velocities from four transported initial anomaly-PV fields
(each vortex's own positive core, the companion positive core, own ring
and companion ring, each tracked by initial PV label), one initially
zero forced background-gradient response field, and the prescribed
direct background velocity (Appendix E.3) yields the exact six-term
angular-rate allocation

\[
\Phi'_k=\Delta\operatorname{Im}\left(\frac{W_{R_bk}}{A_{R_b}}-\frac{W_{R_sk}}{A_{R_s}}\right),
\qquad
\widehat\Phi_k(t)=\mathcal T_{0:t}[\Phi'_k],
\qquad
\widehat\Phi(t)=\sum_k\widehat\Phi_k(t),
\tag{27}
\]

and the corresponding radial-rate allocation for the small disk

\[
L'_{sk}=\Delta\operatorname{Re}\left(\frac{W_{R_sk}A_{R_s}^*}{|A_{R_s}|}\right),
\tag{28}
\]

where \(W_{Rk}\) is the right-minus-left difference of mean velocities
from source \(k\) on the disk of initial radius \(R\), and
\(\mathcal T_{0:t}\) denotes trapezoidal integration at output intervals
of 0.16. Appendix F.2 classifies all 484 pairs by initial contact,
symmetry and static spectral evaluation (table 9): the companion ring is
the sole first-order source in the 120 intersecting pairs (\(d=3.125\))
and ranks first in magnitude in 356 of the 364 non-contact pairs
(subject to the formal third-order regularity caveats of Appendix B).

Both trajectory grids (\(176^2\) and \(224^2\)) were integrated through
\(t=24\) for all 484 pairs. Table 10 summarises the largest absolute
accumulated contributor \(|\widehat\Phi_k(t)|\) at four sampled times.

\textbf{Table 10. Counts of the largest absolute accumulated
contribution to the angular contrast across all 484 pairs.} The final
two columns give the cross-grid agreement counts for the leading source
and the direct net sign \(\Phi\).

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Time
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Grid
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Companion ring
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Own ring
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Own core
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Companion core
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Response
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Direct background
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Same leader
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Net sign agreements
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0.16 & \(176^2\) & 283 & 201 & 0 & 0 & 0 & 0 & 354 & 312 \\
& \(224^2\) & 293 & 191 & 0 & 0 & 0 & 0 & & \\
1.60 & \(176^2\) & 463 & 0 & 0 & 21 & 0 & 0 & 480 & 479 \\
& \(224^2\) & 465 & 0 & 0 & 19 & 0 & 0 & & \\
12 & \(176^2\) & 226 & 8 & 207 & 43 & 0 & 0 & 484 & 483 \\
& \(224^2\) & 226 & 8 & 207 & 43 & 0 & 0 & & \\
24 & \(176^2\) & 16 & 20 & 374 & 73 & 0 & 1 & 481 & 483 \\
& \(224^2\) & 17 & 19 & 376 & 71 & 0 & 1 & & \\
\end{longtable}

Directly joining the per-pair records across both trajectory grids and
both times sharpens the inclusion--exclusion lower bounds noted in
Appendix F.2 (\(\geq352/484\) overall and \(\geq232/364\) non-contact).
Specifically, the companion ring supplied the largest absolute
accumulated contribution at \(t=1.60\) and the receiving positive core
led at \(t=24\) on both grids in exactly \textbf{363 of 484 pairs}
overall, \textbf{304 of 364} initially non-contact pairs
(\(d\geq3.40\)), and \textbf{59 of 78} outcome-changing pairs
(\textbf{37 of 40} \(MD\) pairs and \textbf{22 of 38} \(DM\) pairs).

Tracking the full 0.16-step output time series over \(1.60\leq t\leq24\)
shows, however, that this endpoint switch is rarely a simple one-way
handoff. Among those 363 pairs, \textbf{114} switched leader once on
both grids, whereas \textbf{247} (68.0\%) underwent \textbf{multiple
changes of leader} on both grids (two pairs changed once on one grid and
more than once on the other; 8 pairs differed in total switch count and
185 in switch-time lists, with switch times recorded at the first
archived frame of each new leading source; 26 of the 247 never repeated
any leading source on either grid). A clear example is core set B at
\(135^\circ\), \(d=3.625\) in negative shear (figure 3b), where the
dominant accumulated source followed a four-stage sequence
(\texttt{companion\ ring} \(\to\) \texttt{own\ core} \(\to\)
\texttt{companion\ ring} \(\to\) \texttt{own\ core}) with switches at
\(t=7.20\), \(8.96\) and \(12.16\) on both grids. Among the 247
multiple-switch pairs---a set disjoint from the 114 single-switch
pairs---exactly \textbf{114} followed this four-stage sequence on both
grids (114 on \(176^2\) and 116 on \(224^2\), with 45 matching all three
switch times across grids), whereas the remaining 133 pairs followed
other multiple-switch trajectories (two to six switches, including
intermediate intervals led by the companion core or own ring). Excluding
these two pairs, the first leader change occurred earlier in the 247
multiple-switch pairs than in the 114 single-switch pairs: on \(224^2\)
the respective group medians were \(t=3.84\) versus \(t=12.64\) (and on
\(176^2\), \(t=4.00\) versus \(t=12.80\)). Pooling all adjacent
inter-switch intervals across the 247 multiple-switch pairs gave a
median interval of \(\Delta t=3.04\) on both grids (interquartile range
\(1.28\)--\(5.60\) across 554 intervals on \(224^2\); \(1.28\)--\(5.76\)
across 560 intervals on \(176^2\)); whether these intervals reflect
orbital phase modulation remains a testable hypothesis rather than an
established mechanism. Multiple leader changes occurred across every
tested separation (\(d=3.125\): 59/59; \(d=3.40\): 82/82; \(d=3.45\):
2/2; \(d=3.625\): 69/105; \(d=3.825\): 35/115). If instantaneous
angular-rate magnitudes \(|\Phi'_k(t)|\) are ranked instead of
accumulated integrals \(|\widehat\Phi_k(t)|\), the joint count matching
companion-ring leadership at \(t=1.60\) and own-core leadership at
\(t=24\) on both grids drops from 363 to \textbf{259 of 484}. These
counts are exact for the full 0.16-step output schedule and represent a
retrospective physical stratification rather than a single-encounter
predictor.

To test whether the net angular sign at \(t=24\) distinguishes merger
ordering, we cross-tabulated \(\Phi(24)\) against the primary-grid late
labels on the 78 opposite-outcome pairs. On both grids, 37 of 38 \(DM\)
pairs and 39 of 40 \(MD\) pairs had \(\Phi(24)>0\) (with 1 non-positive
in each class). Two checks complete the cross-grid proof: (i) the sole
pair among all 484 whose sign of \(\Phi(24)\) differs between \(176^2\)
and \(224^2\) is \(P_0\) at \(\alpha=135^\circ\), \(d=3.125\) in
negative shear (\(\Phi_{176}=-8.87\times10^{-4}\) versus
\(\Phi_{224}=+3.06\times10^{-3}\)), which has outcome \(M?\) and lies
outside the 78 pairs; and (ii) within each grid separately, \(\Phi(24)\)
and the trapezoidal sum \(\widehat\Phi(24)\) have the same sign in all
484/484 pairs, and on the 78 opposite-outcome pairs the minimum
\(|\Phi(24)|\) (\(3.083\times10^{-3}\) on \(176^2\) and
\(2.717\times10^{-3}\) on \(224^2\)) exceeds the maximum closure
discrepancy \(|\Phi-\widehat\Phi|\) (\(3.449\times10^{-5}\) and
\(2.409\times10^{-5}\)) by two orders of magnitude (satisfying the
sufficient condition of Appendix B.2). Thus all four \(2\times2\) sign
tables (\(176^2\)/\(224^2\) \(\times\) \(\Phi\)/\(\widehat\Phi\)) are
identical, and even choosing the class assignment retrospectively
achieves at most \(\max(37,39)+\max(1,1)=40/78\), matching the majority
baseline of always predicting \(MD\). Cross-condition recovery windows
for the 20 selected reversals and a proposed field--sampling diagnostic
are given in Appendix F.3--F.4.

\hypertarget{local-information-limits-conditional-prediction-and-observational-constraints}{%
\subsection{5. Local information limits, conditional prediction and
observational
constraints}\label{local-information-limits-conditional-prediction-and-observational-constraints}}

\hypertarget{matched-input-lower-bound-features-and-held-out-protocol}{%
\subsubsection{5.1. Matched-input lower bound, features and held-out
protocol}\label{matched-input-lower-bound-features-and-held-out-protocol}}

A restriction on prediction follows directly from the matched
experiment. Any deterministic forecast using only the matched initial
disk velocities, together with quantities common to both placements,
must assign the same merger probability \(p\) to \(II\) and \(OO\). If
one placement merges and the other retains two cores, the mean Brier
loss of the pair is

\[
\frac{(p-1)^2+p^2}{2}
=\left(p-\frac12\right)^2+\frac14
\geq\frac14.
\]

Strict ordering of the two placements is impossible with these inputs.
The eleven outcome-changing pairs in the five held-out families
therefore impose a lower bound of

\[
\mathrm{BS}_{\rm local}
\geq\frac{22}{111}\frac14
=\frac{5.5}{111}\simeq0.04955
\]

on the equally weighted score over the 111 definite configurations. The
bound uses the reported numerical labels and an information set
constrained to be identical within each pair by the continuum
construction. It does not apply to wider spatial measurements, later
material motion or numerical residuals of the initial velocity match.

The prediction experiment asks how much the circulation measurements add
to two specified sets of inputs. The first uses initial flow
characteristics; the second also includes a single early observation of
material motion.

For vortex \(i\), we determine the radius \(R_i\) of maximum azimuthally
averaged tangential velocity in the \emph{total} initial flow.
Velocities are sampled by bilinear interpolation on the periodic grid,
using 720 azimuths at each radius from 0.50 to 1.30 in increments of
0.025. We interpolate the radius and speed at the interior maximum using
a parabola through three successive radial samples. Let \(\bar R\) be
the two-vortex mean radius and \(\overline V_{\max}\) the two-vortex
mean peak speed.

For \(\boldsymbol V=(V_x,V_y)\) define

\[
s=\frac12\sqrt{
(\partial_xV_x-\partial_yV_y)^2+
(\partial_xV_y+\partial_yV_x)^2},
\]

and let

\[
\mathsf E_0=\frac12[\nabla\boldsymbol V+
              (\nabla\boldsymbol V)^T]
             -\frac12(\nabla\cdot\boldsymbol V)\mathsf I .
\]

The initial baseline \(\mathsf B\) consists of the following nine
quantities.

\textbf{Table 11. Initial baseline measurements.} Subscript \(c\)
denotes the prescribed centre. Overbars denote two-vortex averages. The
unit vector \(\boldsymbol e\) lies along the initial centre line.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Measurement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Definition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Relative separation & \(d/\bar R\) \\
Core radius & \(\bar R\) \\
Peak tangential speed & \(\overline V_{\max}\) \\
Relative deformation radius & \(L_d/\bar R\) \\
Central strain & \(\overline{s_c}\) \\
Near-core strain & Mean of \(s\) at eight azimuths on each radius
\(0.40R_i\), then averaged over the two vortices \\
Antisymmetric gradient combination &
\(\overline{(\partial_yV_x-\partial_xV_y)_c}\) \\
Symmetric gradient combination &
\(\overline{(\partial_yV_x+\partial_xV_y)_c}\) \\
Axial strain &
\(\overline{\boldsymbol e^T\mathsf E_{0,c}\boldsymbol e}\) \\
\end{longtable}

The velocity gradients are centred differences with step \(0.11R_i\) for
vortex \(i\). The near-core strain uses eight equally spaced azimuths at
\(0.40R_i\). The antisymmetric gradient combination has the sign of
minus the relative vorticity. We subtract half the finite-difference
divergence from the axial strain to obtain the stated traceless
projection. A historical transfer calculation used the uncorrected
projection, which we retain as a separate comparison.

The nine baseline quantities are not restricted to the velocity-matched
central disks. In particular, the peak-radius search extends to 1.30
bare-core scales, and the deformation radius is supplied as a known
model parameter. Equality of the initial velocities in the disks does
not imply equality of all nine baseline measurements.

The two additional measurements are

\[
S_\lambda=\frac12\sum_{i=1}^2
\left[1-\frac{\Gamma_i(\lambda R_i)}
                   {\Gamma_i(1.15R_i)}\right],
\qquad
\lambda=1.55,\ 2.30 .
\tag{34}
\]

We write
\(\boldsymbol S_\Gamma=(S_{\rm net},S_{\rm in})=(S_{2.30},S_{1.55})\).
Each circulation is evaluated on a complete circle centred on the
prescribed vortex centre, using the total initial velocity at 720
azimuths. We take the ratio separately for each vortex before averaging.
Neither the companion vortex nor the prescribed background is
subtracted. Consequently these ratios measure the radial distribution of
circulation in the total flow, not the PV of a separately identified
ring source. The measurement radius \(1.55R_i\) need not coincide with
the prescribed inner ring centre \(1.55a\).

The early-motion measurements use the actual marker centroid line at the
observation time as the first coordinate axis and its counterclockwise
perpendicular as the second. From each population covariance
\(\mathsf T\) we compute

\[
Y=\frac12\log\frac{\lambda_{\max}(\mathsf T)}
                         {\lambda_{\min}(\mathsf T)},
\qquad
C=\frac{T_{11}-T_{22}}{\operatorname{tr}\mathsf T},
\qquad
S_T=\frac{2T_{12}}{\operatorname{tr}\mathsf T}.
\tag{35}
\]

The four variables in \(\mathsf M\) are
\(\overline Y,d_m,\overline C,\overline{S_T}\). Here \(Y\) is the log
aspect ratio at the observation time, not its increment from
initialisation. The variables form one snapshot, not a trajectory
history. The coordinates in (35) rotate with the marker line, in
contrast to the fixed initial axes of the short-time interaction in
(14). We denote the combination of the nine initial measurements and
these four early-motion measurements by \(\mathsf{BM}\).

The pre-specified principal comparison was

\[
\mathsf{BM}\quad\text{versus}\quad
\mathsf{BM}+\boldsymbol S_\Gamma
\]

at \(t=12\), using a linear logistic model. The initial-only reference
comparison was \(\mathsf B\) versus \(\mathsf B+\boldsymbol S_\Gamma\).
Full quadratic models, observations at times 4 and 8, training at fixed
ring amplitude and additional early-field measurements were sensitivity
tests. Neither the observation time nor the principal model was selected
by maximising the improvement on the new outcomes.

The circulation variables are functions of the initial velocity field.
The comparison measures their additional value relative to the selected
summaries, not information additional to the complete velocity field.
Moreover, the initial velocity field does not encode every subsequent
dynamical influence. At a fixed initial vortex configuration, the
resting and unsheared \(\beta\) environments have identical initial
velocities. Neither initial velocity feature set can distinguish those
environments through velocity alone.

The prediction models were trained on a ten-family historical collection
(480 configurations; 337 definite) crossing four environments, three
separations and four ring treatments (zero, intermediate and matched
amplitudes; full family list and transfer collection details in Appendix
G.1) and evaluated on the five held-out families of table 1 (160
configurations: 94 \(D\), 17 \(M\), 49 unresolved; table 12). We stored
the prespecified linear and full-quadratic forecasts for all 192
configurations (five held-out families plus reference family \(P_0\))
using measurements through \(t=12\) before continuing the integrations
to \(t=112\) (including the \(t=4\) and \(t=8\) snapshots and the
three-class models of Appendix G.3). For binary prediction, models use
\(L^2\)-regularised logistic regression (inverse penalty 1, L-BFGS)
fitted only on definite outcomes without class reweighting; quadratic
models add all squares and pairwise products of standardised inputs. We
score binary outcomes (\(y=1\) for \(M\), \(y=0\) for \(D\)) by the
Brier improvement

\[
g=\frac1n\sum_{i=1}^n[(p_{0i}-y_i)^2-(p_{1i}-y_i)^2],
\tag{36}
\]

together with AUC, expected calibration error (ECE), 0.5-threshold
classifications, and binary completion bounds over all \(N=160\)
configurations holding the fitted probabilities fixed (Appendix G.1).

\textbf{Table 12. Collections used in prediction.} All counts refer to
configurations.

\begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
Collection & Total & \(D\) & \(M\) & Unresolved \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Historical training, ten families & 480 & 233 & 104 & 143 \\
Historical transfer, two families & 60 & 15 & 35 & 10 \\
Five held-out families & 160 & 94 & 17 & 49 \\
Separate reference family (\(P_0\)) & 32 & 17 & 4 & 11 \\
\end{longtable}

\hypertarget{initial-and-conditional-improvements-in-the-five-held-out-families}{%
\subsubsection{5.2. Initial and conditional improvements in the five
held-out
families}\label{initial-and-conditional-improvements-in-the-five-held-out-families}}

Tables 13 and 14 compare the initial measurements with and without the
early-motion snapshot. Both use the same 111 definite configurations: 94
with two retained cores and 17 mergers. At the \(t=12\) observation
time, although all 17 merging configurations still satisfy the two-core
classification (Appendix G.1), 11 of the 17 already have a shorter net
separation than at initialisation (\(d_m(12)<d_m(0)\)), and 16 of the 17
had already experienced at least one decreasing four-unit separation
interval during \(t\leq12\) (and 15 of 17 had
\(\min_{t\in\{4,8,12\}} d_m(t)<d_m(0)\)); thus the \(\mathsf{BM}\)
comparison tests conditional improvement during early interaction rather
than strictly pre-approach forecasting. Completion bounds use all 160
configurations, including the 49 unresolved ones.

\textbf{Table 13. Probability scores and classifications in the five
held-out families.} Arrows indicate the addition of
\(\boldsymbol S_\Gamma\). The principal comparison is the linear
\(\mathsf{BM}\) row at time 12. Improvements are calculated from the
unrounded probabilities and may differ from the difference of the
displayed scores.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Inputs and model
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Brier score
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Improvement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
False alarms / 94
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Detected mergers / 17
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Completion interval
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathsf B\), linear & 0.13919 \(\to\) 0.09699 & +0.04220 & 9 \(\to\) 2
& 4 \(\to\) 8 & {[}-0.03330, +0.07419{]} \\
\(\mathsf B\), quadratic & 0.12469 \(\to\) 0.07004 & +0.05465 & 7
\(\to\) 6 & 7 \(\to\) 10 & {[}-0.04194, +0.09059{]} \\
\textbf{\(\mathsf{BM}\), linear} & \textbf{0.11187 \(\to\) 0.07990} &
\textbf{+0.03198} & \textbf{8 \(\to\) 3} & \textbf{9 \(\to\) 9} &
\textbf{{[}-0.03642, +0.06084{]}} \\
\(\mathsf{BM}\), quadratic & 0.05890 \(\to\) 0.04650 & +0.01239 & 3
\(\to\) 5 & 11 \(\to\) 14 & {[}-0.03621, +0.05328{]} \\
\end{longtable}

\textbf{Table 14. Ranking, calibration and conditional Brier
improvements.} \(g_D\) and \(g_M\) are the improvements within the two
definite classes. Equal weighting is a retrospective evaluation of the
same fitted probabilities.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1905}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1905}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1905}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Inputs and model
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
AUC
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
ECE
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(g_D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(g_M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Equal-weight improvement
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathsf B\), linear & 0.69681 \(\to\) 0.69931 & 0.09994 \(\to\)
0.10137 & +0.04995 & -0.00064 & +0.02465 \\
\(\mathsf B\), quadratic & 0.80632 \(\to\) 0.94650 & 0.11375 \(\to\)
0.07287 & +0.02569 & +0.21476 & +0.12022 \\
\textbf{\(\mathsf{BM}\), linear} & \textbf{0.80914 \(\to\) 0.81977} &
\textbf{0.09855 \(\to\) 0.07201} & \textbf{+0.05278} & \textbf{-0.08306}
& \textbf{-0.01514} \\
\(\mathsf{BM}\), quadratic & 0.95557 \(\to\) 0.97997 & 0.06266 \(\to\)
0.04452 & -0.00583 & +0.11316 & +0.05367 \\
\end{longtable}

With initial measurements alone, adding circulation improved the
aggregate Brier score for both model forms. For the linear fit the
improvement was accompanied by little change in AUC and a slight
increase in ECE.

Once the early-motion snapshot was supplied, the principal linear
improvement came from the more numerous two-core cases. Their mean
squared probability error fell from 0.07400 to 0.02122, whereas the
error among mergers rose from 0.32128 to 0.40434. At the 0.5 decision
threshold, false alarms fell from eight to three and both fits detected
nine of the seventeen mergers. Thus the improved pooled probability
score did not increase the number of detected mergers.

The quadratic fit showed the opposite class dependence. The probability
loss increased slightly among two-core cases and decreased substantially
among mergers. Adding circulation increased the number of detected
mergers by three and the number of false alarms by two.

The augmented quadratic model attained a pooled Brier score of 0.04650,
below the matched-input lower bound of 0.04955 in §5.1 for the same 111
labels, because its baseline and early-motion inputs extend beyond the
velocity-matched central disks; direct subset evaluation in §5.3 shows
its exact changing-pair score is 0.09143 (well below the 0.25
matched-input pair bound). This score neither isolates the contribution
of circulation alone nor replaces the pre-specified linear comparison.

If a weight \(\pi\) is assigned to the merger class in evaluation,
keeping the conditional distributions and fitted probabilities fixed,
then

\[
g(\pi)=(1-\pi)g_D+\pi g_M.
\tag{37}
\]

For the linear \(\mathsf{BM}\) model, the observed class composition
gives

\[
\frac{94(0.05278)+17(-0.08306)}{111}
\simeq0.03198.
\]

Equal class weights give \(-0.01514\). The corresponding quadratic
result stays positive at \(+0.05367\). The zero-improvement weights are
approximately 38.86\% and 4.90\%, respectively. These reweightings
evaluate the same fitted probabilities with different class weights.
They are neither class-balanced refits nor estimates of environmental
merger frequencies or physical thresholds.

The principal linear completion interval is \([-0.03642,+0.06084]\). By
the interval-width identity (Appendix G.1), the implied mean absolute
difference between the two sets of probabilities on the 49 unresolved
configurations is approximately 0.15879. The quadratic interval also
includes zero. The definite-case improvements therefore do not establish
an improvement over all 160 configurations under every binary assignment
of the unresolved outcomes.

\hypertarget{subset-gain-decomposition-and-pairwise-ordering}{%
\subsubsection{5.3. Subset gain decomposition and pairwise
ordering}\label{subset-gain-decomposition-and-pairwise-ordering}}

The eleven changing pairs in the five-family experiment provide an
additional comparison. We ask whether the fitted merger probability is
greater at the placement that actually merges and, separately, whether
both configurations receive the correct classification.

For a complete pair, let \(\bar p\) and \(\bar y\) denote its mean
predicted probability and mean binary outcome, and retain the \(II-OO\)
convention for \(\Delta\). The pair-mean Brier loss decomposes exactly
as

\[
\begin{aligned}
&\frac{(p_{II}-y_{II})^2+(p_{OO}-y_{OO})^2}{2}\\
&\qquad=(\bar p-\bar y)^2
+\frac14(\Delta p-\Delta y)^2.
\end{aligned}
\]

The first term measures error in the average risk of the two placements.
The second measures error in the predicted change of risk. A changing
pair is correctly ordered only if \(\Delta p\,\Delta y>0\); tied
probabilities receive no ordering credit. Correct classification of both
members additionally requires the probabilities to fall on the
appropriate sides of the 0.5 decision threshold. Ordering is evaluated
only for opposite definite outcomes. Joint classification requires both
outcomes to be definite.

The 31 \(DD\) pairs contribute 62 definite configurations and the eleven
changing pairs contribute 22. The remaining 21 two-core outcomes and six
mergers have unresolved partners. Eleven further pairs are unresolved at
both placements. Thus the aggregate improvement has the decomposition

\[
g_{\rm all}
=\frac{62g_{DD}+22g_{\rm change}+27g_{\rm single}}{111},
\]

where each group improvement is averaged over its definite
configurations (table 15a). Only 22 of the 111 configurations enter the
changing-pair ordering test.

\textbf{Table 15a. Exact subset Brier scores and weighted contributions
to the pooled linear \(\mathsf{BM}\) improvement at \(t=12\)
(\(n=111\)).} Weighted contributions equal
\((n_{\rm sub}/111)\times g_{\rm sub}\) and sum to \(+0.031976\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Subset (\(n\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Linear \(\mathsf{BM} \to \mathsf{BM}+\boldsymbol S_\Gamma\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Share of linear gain
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Quadratic \(\mathsf{BM} \to \mathsf{BM}+\boldsymbol S_\Gamma\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Both retained cores, \(DD\) (62) & \(0.05560 \to 0.01394\) &
\(+0.02327\) (\textbf{72.8\%}) & \(0.03652 \to 0.05033\) \\
Outcome-changing pairs (22) & \(0.26766 \to 0.26388\) & \(+0.00075\)
(\textbf{2.34\%}) & \(0.15934 \to 0.09143\) \\
Single-definite partner (27) & \(0.11415 \to 0.08144\) & \(+0.00796\)
(\textbf{24.9\%}) & \(0.02843 \to 0.00110\) \\
\textbf{All definite (111)} & \textbf{\(0.11187 \to 0.07990\)} &
\textbf{\(+0.03198\) (100\%)} & \textbf{\(0.05890 \to 0.04650\)} \\
\end{longtable}

Table 15a directly explains how the linear model improved its pooled
score while worsening pairwise ordering: \textbf{72.8\%} of its total
improvement came from lowering false-alarm risk on \(DD\) pairs, whereas
the 22 outcome-changing configurations contributed only \textbf{2.34\%}
(reducing their Brier loss by \(0.00378\), from \(0.26766\) to
\(0.26388\), which still exceeds the \(0.25\) local-input lower bound of
§5.1).

\textbf{Table 15. Ordering and classification of matched pairs using
early motion at time 12.} The evaluation subset is defined by the
completed outcome table.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Evaluation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Linear, without
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Linear, with
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Quadratic, without
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Quadratic, with
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Correct ordering of 11 changing pairs & 10 & 7 & 11 & 11 \\
Both members correct in 11 changing pairs & 2 & 4 & 6 & 8 \\
Both members correct in 31 \(DD\) pairs & 28 & 30 & 28 & 26 \\
\end{longtable}

In the principal linear model, adding circulation reduced correct
orderings from ten to seven of eleven, although the number of pairs with
both classifications correct rose from two to four. Stratifying the 17
mergers by ring placement reveals a stark structural blind spot: both
before and after adding circulation, the linear \(\mathsf{BM}\) model
detected \textbf{0 of 7} inner-placement (\(II\)) mergers and \textbf{9
of 10} outer-placement (\(OO\)) mergers, missing the exact same eight
configurations. Adding circulation worsened the mean Brier loss on the
seven inner-placement mergers from \textbf{0.64261} to \textbf{0.85392}
(while slightly improving the ten outer-placement mergers from 0.09635
to 0.08963). The direct circulation contribution to the within-pair
log-odds difference (38) favoured \(OO\) in all 80 pairs. A
retrospective construction using the four known outcomes of Example B
(even with the negative circulation weights of (38) held fixed) shows
that an additive linear model can represent the reversal. Correct
ordering in both backgrounds alone does not guarantee correct
classification at 0.5: shifting the intercept shifts all logits equally
while leaving within-pair differences unchanged (for example, a rank-4
retrospective fit on Example B achieving logits \((+2,-2,-2,+2)\) across
resting \(II,OO\) and negative-shear \(II,OO\) shifts under a \(+3\)
intercept offset to \((+5,+1,+1,+5)\), leaving both within-pair
contrasts \(+4\) and \(-4\) invariant while dropping threshold accuracy
from 4/4 to 2/4). In the fitted 337-case linear
\(\mathsf{BM}+\boldsymbol S_\Gamma\) model, all seven \(II\) mergers had
probabilities below 0.5, including the family E merger in negative shear
at separation 3.40, which ranked above its \(OO\) partner (\(0.1884\)
versus \(0.0103\)).

In the quadratic sensitivity test, all eleven changing pairs remained
correctly ordered, inner-placement merger detections rose from 2/7 to
4/7 (outer-placement 9/10 to 10/10), and the number of changing pairs
with both classifications correct rose from six to eight. However, those
eleven pairs come from only four families (A, B, C and E), and the
quadratic gain depends strongly on both family and environment
composition: holding the fitted probabilities fixed, omitting family A
leaves a pooled gain of \(-0.00021\) (\(n=87\)), and omitting the
negative-shear environment leaves a pooled gain of \textbf{\(-0.00322\)}
(\(n=88\)). As a retrospective diagnostic control fitted after
inspecting the sealed outcomes on the exact same 337-case training set
(not part of the pre-continuation forecast archive), augmenting the
linear \(\mathsf{BM}+\boldsymbol S_\Gamma\) model with the 26 pairwise
interactions between \(\boldsymbol S_\Gamma\) and the 13 \(\mathsf{BM}\)
predictors (41 terms total, versus 135 in the full quadratic model)
achieved a pooled Brier score of 0.06324 (changing-pair Brier 0.18992,
ordering 11/11 changing pairs) and changed inner-placement merger
detections from 0/7 to 3/7 (inner-merger Brier 0.50683, outer-merger
detections 10/10, false alarms 6/94); because all 26 interaction terms
enter simultaneously, this diagnostic confirms that coupling terms can
alter inner-placement sensitivity without isolating separate motion
versus environmental effects. Restricting training to the common ring
amplitude also lowers the conditional linear improvement from
\(+0.03198\) to \(+0.00756\) (Appendix G.3). Additional historical,
network, resolution and parallel-simulation tests are detailed in
Appendix G.

The increase in pooled AUC in table 14 is compatible with the loss of
correct linear orderings. AUC compares each of the seventeen mergers
with each of the 94 two-core outcomes, giving \(17\times94=1598\)
comparisons. Only eleven compare the two placements under the same
conditions. With half credit for ties, the unrounded linear AUC values
correspond to 1293 and 1310 concordance credits; across the 1,587
cross-condition pairs alone, concordance rose from 1,283 to 1,303, while
the eleven matched-pair comparisons fell from 10 to 7. The gain in
pooled AUC therefore came from comparisons across different conditions,
not from improved discrimination between placements within a condition.

For the two quadratic fits, respectively, three and five \(DD\) pairs
contained a classification error. These counts equal the total numbers
of false alarms in table 13. Each such pair must therefore contain
exactly one false alarm, with none on the two-core side of a changing
pair or among configurations with unresolved partners. The six and eight
joint successes in the changing pairs consequently correspond to six and
eight detected mergers in those pairs. The remaining five and six
detected mergers, respectively, had unresolved partners.

Example B (§3.1) illustrates the distinction between the two terms of
the probability loss. For core set B at \(45^\circ\) and \(d=3.825\),
the principal linear models gave the following merger probabilities, in
\(II,OO\) order: \[
\begin{array}{c|c|cc}
\text{Background}&\text{Outcome}&
\mathsf{BM}&\mathsf{BM}+\boldsymbol S_\Gamma\\ \hline
\text{Rest}&MD&(0.34633,0.30693)&(0.07741,0.13020)\\
\sigma=-0.025&DM&(0.93676,0.83495)&(0.67647,0.89078)
\end{array}
\] Without circulation, the linear model ranked \(II\) higher in both
backgrounds. With circulation, it ranked \(OO\) higher in both. Each fit
ordered one pair correctly and neither reproduced the reversal. Neither
classified both members of either pair correctly at 0.5.

The negative-shear pair accounts for the sole failed ordering of the
original linear fit in table 15. Adding circulation corrected this
ordering. It therefore preserved six of the ten previously correct
orderings and lost the other four. The decrease from ten to seven is the
net result of changes in both directions.

Averaged over these two pairs, the squared error in mean risk increased
from 0.08947 to 0.11871, while the squared contrast term decreased from
0.26709 to 0.21571. The four-configuration Brier score thus fell from
0.35656 to 0.33441 despite the failure to reproduce the reversal. These
values use the unrounded probabilities and concern only this example.
Both quadratic fits, in contrast, ordered these two pairs correctly.

For a linear logit, write the original and refitted baseline
coefficients in physical units as \(\boldsymbol w_0\) and
\(\boldsymbol w_1\). For a pair with baseline and motion differences
\(\Delta\boldsymbol x\), the augmented log-odds difference is

\[
\begin{aligned}
\Delta\ell_1={}&\boldsymbol w_0^T\Delta\boldsymbol x
+(\boldsymbol w_1-\boldsymbol w_0)^T\Delta\boldsymbol x\\
&-3.69684\,\Delta S_{\rm net}
 -5.20701\,\Delta S_{\rm in}.
\end{aligned}
\tag{38}
\]

In all 80 pairs, \(\Delta S_{\rm in}>0\), whereas \(\Delta S_{\rm net}\)
has both signs. The sum of the last two terms lies between \(-3.48264\)
and \(-1.21957\). The direct contribution of the new columns to the
fitted log-odds difference therefore favours \(OO\) over \(II\) in every
pair. This does not require the total augmented probability difference
to have the same direction, because refitting also changes the
coefficients of the original columns.

For the resting family A example at \(d=3.825\), the three contributions
to (38) are

\[
0.9133-0.2060-1.6145=-0.9072.
\]

Only \(II\) merged. The original ranking was correct and the augmented
one incorrect. Conversely, for E in negative shear at \(d=3.4\),
refitting the original columns contributed \(+4.1014\) (bringing the
total fitted non-circulation contrast
\(\boldsymbol w_1^T\Delta\boldsymbol x\) to \(+5.0822\)), exceeding the
direct circulation contribution of \(-1.9746\) and yielding a net
log-odds difference of \(+3.1076\), yet both absolute probabilities
remained below 0.5 (\(0.1884\) versus \(0.0103\)).

Equation (38) explains a property of the fitted probability model.
Moving the physical rings also changes the subsequent flow and its
sampling, as the displacement budget demonstrates.

\hypertarget{observational-measurability-limits-in-jupiter-and-the-ocean}{%
\subsubsection{5.4. Observational measurability limits in Jupiter and
the
ocean}\label{observational-measurability-limits-in-jupiter-and-the-ocean}}

To assess how much of the outer circulation signal can be measured in
natural systems, we examined Juno wind retrievals of Jupiter's north
polar region and oceanic sampling geometries (full observational
processing and synthetic sampling operator specifications are given in
Appendix H).

During Juno's fourth perijove (Ingersoll et al.~2022), two nearly
contemporaneous wind retrievals separated by \textasciitilde8 min (n0103
and n0204; each derived from a 16-minute image pair on a 45 km grid with
a 225 km tracking window) both gave negative annular circulation
differences \(\Gamma(3000\ {\rm km})-\Gamma(2000\ {\rm km})\) across
every closed processing variant (81/81 for n0103, 63/81 for n0204; table
18), consistent with negative area-integrated relative vorticity in the
planar annulus while mean tangential winds remained positive. However,
their nominal magnitudes differed by 52\% of their mean
(\(-2.541\times10^8\) versus \(-1.486\times10^8\ {\rm m^2\,s^{-1}}\)),
and these two radii neither replicate the three-radius ratios in (34)
nor separate an individual cyclone's shield from a shared polar band.

\textbf{Table 18. North-polar circulation from two wind retrievals
during the same Juno passage.} Positive tangential velocity is
counterclockwise. The final column gives closed-ring estimates across 81
centring, smoothing and screening variants.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Retrieval
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\overline V_\theta(2000\ {\rm km})\), m s\(^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\overline V_\theta(3000\ {\rm km})\), m s\(^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\Gamma(3000)-\Gamma(2000)\), m\(^2\) s\(^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Closed estimates
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
n0103 & 42.25 & 14.69 & \(-2.541\times10^8\) & 81/81 \\
n0204 & 39.92 & 18.73 & \(-1.486\times10^8\) & 63/81 \\
\end{longtable}

In the ocean, satellite and glider observations of the Lofoten vortex
(Damerell, Bosse \& Fer 2025) and Argo water-mass profiles in the East
Australian Current (Rykova \& Oke 2022) show that outer-circle sampling
gaps and vertical stacking separate apparent contour merger from
confirmed horizontal material merger. A 50 km SWOT swath geometrically
restricts full \(4.6R\) coverage to \(R\leq10.87\) km. In the 2022
CALYPSO Spray glider archive (cutoff 2022-03-29 00:00 UTC, 60 m level,
evaluated on 360 discrete azimuths per circle; Appendix H.2), maximum
simultaneous two-ring (\(1.15R\), \(2.30R\)) coverages for \(R=10\) km
were 37.2\% (134/360) in 24 h (36 profiles) and 75.0\% (270/360) in 72 h
(111 profiles). Appendix H.2 proves that an unsampled arc leaves outer
circulation non-unique even for divergence-free flows and can reverse
the sign of the single-centre adaptive ratio without altering any
station measurement or the peak-speed radius.

Sampling the 480 historical simulated initial velocity fields with the
24-hour 27-station CALYPSO geometry and supplemental glider designs
(scaled by the two-vortex mean core radius \(\bar R\) and peak speed
\(\overline V_{\max}\), independently randomly rotated per vortex core,
with a \(0.05\bar R\) rigid translation applied to the velocity-sampling
coordinates while nearest-station assignment uses the rotated unshifted
nominal station positions, independent \(0.04\overline V_{\max}\)
velocity-component noise, 720-azimuth nearest-station assignment and
dense-field baseline predictors; Appendix H.3) revealed a sharp
decoupling between physical measurement recovery and prediction score
(table 19).

\textbf{Table 19. Recovery of the inner circulation measurement
(\(S_{\rm in}\)) and ten-fold quadratic Brier scores under alternative
sampling designs.} Positive counts and sign agreement use all 480
simulated fields (249 positive, 231 non-positive); Brier scores use the
337 definite outcomes and a single noise/jitter realisation (dense-field
baseline retained; Appendix H.3).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Sampling design
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Additional points per vortex
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Positive \(S_{\rm in}\) estimates
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Correct sign
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Brier score
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Complete velocity field (historical baseline, Appendix G.2) & --- & 249
& 100\% & 0.06150 \\
Complete velocity field (unified sparse-test baseline) & --- & 249 &
100\% & 0.06343 \\
Original 27-station geometry & 0 & 2 & 48.54\% & 0.09020 \\
Two circles & 48 & 0 & 48.13\% & 0.08723 \\
Three-circle glider route & 48 & 62 & 61.04\% & 0.06255 \\
Three uniformly sampled circles & 48 & 248 & 99.38\% & 0.06601 \\
Two circles, shared budget & 24 & 0 & 48.13\% & 0.08985 \\
Three circles, ten gliders shared & 24 & 46 & 57.71\% & 0.08628 \\
Three circles, twelve gliders shared & 24 & 8 & 49.79\% & 0.07945 \\
Three uniform circles, shared budget & 24 & 193 & 88.33\% & 0.06539 \\
\end{longtable}

The 48-point three-circle glider route achieved a Brier score
(\(0.06255\)) close to the complete-field reference (\(0.06150\)), yet
recovered only \(62/249=24.9\%\) of positive \(S_{\rm in}\) values
(overall sign agreement \(61.04\%\), with \(51.1\%\) station sharing
between \(1.15\bar R\) and \(1.55\bar R\) across all
\(480\times2\times720\) azimuth evaluations). Conversely, uniform
three-circle sampling recovered \(99.38\%\) of signs (\(477/480\)) with
zero sharing but scored \(0.06601\). Moreover, the sparse-sampling
quadratic baseline without circulation (\(0.16490\)) differed from the
historical complete-field baseline (\(0.17326\)); when evaluated on the
unified baseline (combining the nine sparse-suite dense-field baseline
predictors with the two complete-field circulation ratios; Appendix
H.3), the complete-field leave-family-out quadratic score is
\(0.06343\), reversing the apparent numerical ordering against the
single-realisation glider route (\(0.06255\)). Thus the current
single-realisation comparison cannot establish which sampling design is
superior; measurement fidelity and predictive score must be evaluated
under common spatial masks, unified baselines and repeated noise
realisations.

\hypertarget{discussion-and-conclusions}{%
\subsection{6. Discussion and
conclusions}\label{discussion-and-conclusions}}

\hypertarget{physical-synthesis-and-boundaries}{%
\subsubsection{6.1. Physical synthesis and
boundaries}\label{physical-synthesis-and-boundaries}}

Taken together, the controlled numerical experiments and short-time
analysis establish four results with distinct scopes:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Local initial velocity matching does not fix late material
  merger, and the ring-placement ordering is reversible.} Across 215
  complete matched pairs in the expanded design, 78 changed outcome
  (\(40\) \(MD\), \(38\) \(DM\)); the small marginal difference of two
  mergers conceals substantial opposing effects that reverse sign across
  bearings and backgrounds. Eleven bearing comparisons (11/170
  four-definite) and six background comparisons (6/114 four-definite)
  produced strict reversals, all involving negative shear, with initial
  continuum velocities matched beyond \(R=1.05\) in all 27 pairs
  involved. Sixteen persisted on refinement under individual anomaly-PV
  peak normalisation and all seventeen under common-peak normalisation;
  five survived simultaneous tightening to \(d_m<0.88\) and \(\geq76\%\)
  retention, and two background reversals sharing the same
  negative-shear pair in Example C (\(90^\circ\), \(d=3.40\)) survived
  \(d_m<0.85\) and \(\geq80\%\) retention across both grids and both
  normalisations (with wider margins than Example B under the principal
  rule, though clearing the 80\% floor itself by one marker on
  \(176^2\); table 3a, figure 3a). Because non-zero finite Fourier
  fields leave discrete residuals (table 1a) and moving the rings alters
  the constant core PV offset and energy, the late outcomes are
  established for the specified discrete QG model, finite window and
  material thresholds rather than as a continuum theorem.
\item
  \textbf{Reversals depend on evolving nonlocal transport and forcing
  history, not merely initial direct stretching.} Opposite orderings
  occurred at identical vanishing initial direct radial stretching (core
  set C at \(0^\circ\) versus \(90^\circ\) in negative shear) and at
  equal durations of exposure with identical terminal backgrounds
  (Example B and \(P_4\) timing switches, §4.2). Along the realised
  trajectories of all 20 selected reversals (Appendix C), the induced
  radial displacement contrast exceeded the direct background contrast
  in magnitude at \(t=112\)
  (\(\mathcal D\Delta Q^*>|\mathcal D\Delta U^*|\)) and preserved both
  separation orderings in all five primary comparisons where \(u>0.45\)
  prevented automatic satisfaction by the outcome thresholds. In Example
  B, after a brief positive \(\Delta d_m\) at \(t=4\) and negative
  values at \(t=8,12,16\), \(\Delta Q^*\) returned the negative-shear
  separation ordering to positive values between \(t=16\) and \(t=20\),
  remaining positive at every subsequent four-unit observation through
  \(t=112\) (figure 1b,c). Across all 78 outcome-changing pairs,
  however, \(\Delta Q^*(24)\) matched the late ordering in 77/78, with
  core set D at \(135^\circ\), \(d=3.125\) in negative shear providing a
  direct-background counterexample where \(\Delta U^*(24)=+0.16061\)
  overrode \(\Delta Q^*(24)=-0.07486\) (figure 3c). Because piecewise PV
  budgets depend on the partition (Egger 2009), can involve large
  cancelling terms (Schecter 2017), and do not equal counterfactual
  source removal, the trajectory budget and the equation-level timing
  interventions serve complementary roles.
\item
  \textbf{Outer structure drives calculable nonlocal short-time
  deformation and finite-time source switching, distinct from a late
  merger criterion.} Holding the receiving ring fixed at \(O\) matched
  the initial streamfunction, PV and velocity throughout the receiving
  disk yet still produced 30.7--57.4\% aspect-ratio differences at
  \(t=12\) (§4.3). Independently displacing both rings yields the
  ordered plane integral (16), which predicts opposite-signed
  second-moment interactions on equal-radius central disks
  (\(R_s=0.42\)) with unequal shield transition widths and falsifies
  companion-insensitive local rules (matching the three fixed-receiver
  shift differences to within \(0.085\times10^{-6}\), with
  individual-case discrepancies up to \(0.24011\times10^{-6}\), table
  7). Separately, in the two-radius diagnostic (§4.4), the largest
  absolute accumulated angular contributor switched from the companion
  ring at \(t=1.60\) to the receiving positive core at \(t=24\) on both
  grids in exactly 363/484 pairs (304/364 non-contact, 59/78
  outcome-changing; 259/484 using instantaneous rates), with 247 of
  those 363 pairs exhibiting multiple changes of leader (114 following
  the four-stage \texttt{companion\ ring} \(\to\) \texttt{own\ core}
  \(\to\) \texttt{companion\ ring} \(\to\) \texttt{own\ core} sequence
  on both grids; figure 3b); yet the binary sign of \(\Phi(24)\)
  achieved at most 40/78 retrospective accuracy on both grids, matching
  the majority rule.
\item
  \textbf{Predictive value of outer circulation depends on model form,
  target class and observational coverage.} Under exact continuum
  velocity matching and the given numerical labels, any deterministic
  predictor restricted to those matched initial disk velocities incurs a
  Brier loss of at least \(5.5/111\simeq0.04955\) on the 111 held-out
  definite outcomes (not applicable to predictors that access discrete
  residuals or wider fields). Adding \(\boldsymbol S_\Gamma\) lowered
  the linear \(\mathsf{BM}\) Brier score from \(0.11187\) to
  \(0.07990\), but 72.8\% of that gain came from \(DD\) pairs and only
  2.34\% from outcome-changing pairs (table 15a); merger-class error
  increased, equal class weighting in evaluation reversed the gain
  (\(-0.01514\)), the linear model missed all 7/7 inner-placement
  mergers (worsening their Brier error from 0.64261 to 0.85392), and
  correct changing-pair rankings fell from 10/11 to 7/11 through the
  combined effect of direct linear circulation weights favouring \(OO\)
  and refitted baseline/motion coefficients in (38). The quadratic model
  reduced changing-pair loss from \(0.15934\) to \(0.09143\) (11/11
  ordered), yet omitted-family sensitivity (leave-A-out gain
  \(-0.00021\)), omitted-environment sensitivity (excluding negative
  shear, \(-0.00322\) over \(n=88\)), amplitude-restricted training
  (\(+0.00756\) linear gain) and zero-straddling completion intervals
  delimit generality. Moreover, 16 of the 17 had already experienced a
  decreasing four-unit interval during \(t\leq12\) (with 11 of 17 net
  shorter at \(t=12\)), and cross-system event-level validation in
  Jupiter and the ocean remains an open objective. Finally, Juno PJ4
  retrievals and CALYPSO/SWOT sampling analyses (§5.4, Appendix H)
  demonstrate that verifying outer-circulation skill in natural vortices
  requires common observational masks on all competing predictors
  alongside independent confirmation of horizontal material merger.
\end{enumerate}

\hypertarget{reporting-recommendations-for-vortex-merger-studies}{%
\subsubsection{6.2. Reporting recommendations for vortex-merger
studies}\label{reporting-recommendations-for-vortex-merger-studies}}

For dynamical and predictive studies of binary vortex encounters,
reporting pooled probability accuracy alone can mask failures on the
physically decisive cases. Alongside pooled Brier and AUC scores,
studies should report class-conditional losses, false-alarm and
detection counts, matched-pair ordering and joint-classification
accuracy, subset gain contributions (table 15a), threshold-sensitivity
tables (table 3a) and completion bounds for unresolved outcomes.
Extending the present work to natural systems requires three-dimensional
stratification, ambient multi-vortex arrays (as in Jupiter's polar
polygons) and event-level observational validation.

\textbf{Data and code availability.} The quasi-geostrophic simulation
code, archived trajectory tables, frame-level classification records and
verification scripts supporting the findings of this study will be
archived openly upon public preprint release. Observational inputs
derive from the published Juno fourth-perijove wind retrievals
(Ingersoll et al.~2022) and quality-controlled CALYPSO Spray glider
profiles.

\hypertarget{references}{%
\subsection{References}\label{references}}

Adriani, A., Mura, A., Orton, G., Hansen, C., Altieri, F., Moriconi, M.
L., Rogers, J., Eichstädt, G., Momary, T., Ingersoll, A. P.,
Filacchione, G., Sindoni, G., Tabataba-Vakili, F., Dinelli, B. M.,
Fabiano, F., Bolton, S. J., Connerney, J. E. P., Atreya, S. K., Lunine,
J. I., Tosi, F., Migliorini, A. et al.~(2018). Clusters of cyclones
encircling Jupiter's poles. \emph{Nature} \textbf{555}, 216--219.
\href{https://doi.org/10.1038/nature25491}{10.1038/nature25491}.

Carton, X. J. (1992). On the merger of shielded vortices.
\emph{Europhysics Letters} \textbf{18}(8), 697--703.
\href{https://doi.org/10.1209/0295-5075/18/8/006}{10.1209/0295-5075/18/8/006}.

Carton, X., Maze, G. \& Legras, B. (2002). A two-dimensional vortex
merger in an external strain field. \emph{Journal of Turbulence}
\textbf{3}, N45, 1--7.
\href{https://doi.org/10.1088/1468-5248/3/1/045}{10.1088/1468-5248/3/1/045}.

Crowdy, D. (2002). The construction of exact multipolar equilibria of
the two-dimensional Euler equations. \emph{Physics of Fluids}
\textbf{14}(1), 257--267.
\href{https://doi.org/10.1063/1.1420746}{10.1063/1.1420746}.

Damerell, G. M., Bosse, A. \& Fer, I. (2025). Merging of a mesoscale
eddy into the Lofoten Vortex in the Norwegian Sea captured by an ocean
glider and SWOT observations. \emph{Ocean Science} \textbf{21},
2763--2785.
\href{https://doi.org/10.5194/os-21-2763-2025}{10.5194/os-21-2763-2025}.

De, S. et al.~(2023). Study of interaction and complete merging of
binary cyclones using complex networks. \emph{Chaos} \textbf{33}(1),
013129. \href{https://doi.org/10.1063/5.0101714}{10.1063/5.0101714}.

de Marez, C., Carton, X., Morvan, M. \& Reinaud, J. N. (2017). The
interaction of two surface vortices near a topographic slope in a
stratified ocean. \emph{Fluids} \textbf{2}(4), 57.
\href{https://doi.org/10.3390/fluids2040057}{10.3390/fluids2040057}.

de Marez, C., Carton, X., L'Hégaret, P., Meunier, T., Stegner, A., Le
Vu, B. \& Morvan, M. (2020). Oceanic vortex mergers are not isolated but
influenced by the \(\beta\)-effect and surrounding eddies.
\emph{Scientific Reports} \textbf{10}, 2897.
\href{https://doi.org/10.1038/s41598-020-59800-y}{10.1038/s41598-020-59800-y}.

Egger, J. (2009). Piecewise potential vorticity inversion and vortex
interaction. \emph{Journal of the Atmospheric Sciences} \textbf{66}(10),
3208--3216.
\href{https://doi.org/10.1175/2009JAS3079.1}{10.1175/2009JAS3079.1}.

Folz, P. J. R. \& Nomura, K. K. (2023). On asymmetric vortex pair
interactions in shear. \emph{Journal of Fluid Mechanics} \textbf{969},
A21. \href{https://doi.org/10.1017/jfm.2023.525}{10.1017/jfm.2023.525}.

Gavriel, N. \& Kaspi, Y. (2021). The number and location of Jupiter's
circumpolar cyclones explained by vorticity dynamics. \emph{Nature
Geoscience} \textbf{14}, 559--563.
\href{https://doi.org/10.1038/s41561-021-00781-6}{10.1038/s41561-021-00781-6}.

Holland, G. J. \& Dietachmayer, G. S. (1993). On the interaction of
tropical-cyclone-scale vortices. III: Continuous barotropic vortices.
\emph{Quarterly Journal of the Royal Meteorological Society}
\textbf{119}(514), 1381--1398.
\href{https://doi.org/10.1002/qj.49711951408}{10.1002/qj.49711951408}.

Ingersoll, A. P. et al.~(2022). Vorticity and divergence at scales down
to 200 km within and around the polar cyclones of Jupiter. \emph{Nature
Astronomy} \textbf{6}, 1280--1286.
\href{https://doi.org/10.1038/s41550-022-01774-0}{10.1038/s41550-022-01774-0}.

Kida, S. (1981). Motion of an elliptic vortex in a uniform shear flow.
\emph{Journal of the Physical Society of Japan} \textbf{50}(10),
3517--3520.
\href{https://doi.org/10.1143/JPSJ.50.3517}{10.1143/JPSJ.50.3517}.

Kuznetsov, N. (2021). Characterization of balls via solutions of the
modified Helmholtz equation. \emph{Comptes Rendus Mathématique}
\textbf{359}(8), 945--948.
\href{https://doi.org/10.5802/crmath.250}{10.5802/crmath.250}.

Li, C., Ingersoll, A. P., Klipfel, A. P. \& Brettle, H. (2020). Modeling
the stability of polygonal patterns of vortices at the poles of Jupiter
as revealed by the Juno spacecraft. \emph{Proceedings of the National
Academy of Sciences} \textbf{117}(39), 24082--24087.
\href{https://doi.org/10.1073/pnas.2008440117}{10.1073/pnas.2008440117}.

Lilly, J. M. (2018). Kinematics of a fluid ellipse in a linear flow.
\emph{Fluids} \textbf{3}(1), 16.
\href{https://doi.org/10.3390/fluids3010016}{10.3390/fluids3010016}.

Maze, G., Carton, X. \& Lapeyre, G. (2004). Dynamics of a 2D vortex
doublet under external deformation. \emph{Regular and Chaotic Dynamics}
\textbf{9}(4), 477--497.
\href{https://doi.org/10.1070/RD2004v009n04ABEH000291}{10.1070/RD2004v009n04ABEH000291}.

Melander, M. V., Zabusky, N. J. \& Styczek, A. S. (1986). A moment model
for vortex interactions of the two-dimensional Euler equations. Part 1.
Computational validation of a Hamiltonian elliptical representation.
\emph{Journal of Fluid Mechanics} \textbf{167}, 95--115.
\href{https://doi.org/10.1017/S0022112086002744}{10.1017/S0022112086002744}.

Nguyen, L. T., Molinari, J. \& Thomas, D. (2014). Evaluation of tropical
cyclone center identification methods in numerical models. \emph{Monthly
Weather Review} \textbf{142}(11), 4326--4339.
\href{https://doi.org/10.1175/MWR-D-14-00044.1}{10.1175/MWR-D-14-00044.1}.

Perrot, X., Reinaud, J. N., Carton, X. \& Dritschel, D. G. (2010).
Homostrophic vortex interaction under external strain, in a coupled
QG--SQG model. \emph{Regular and Chaotic Dynamics} \textbf{15}(1),
66--83.
\href{https://doi.org/10.1134/S1560354710010041}{10.1134/S1560354710010041}.

Ritchie, E. A. \& Holland, G. J. (1993). On the interaction of
tropical-cyclone-scale vortices. II: Discrete vortex patches.
\emph{Quarterly Journal of the Royal Meteorological Society}
\textbf{119}(514), 1363--1379.
\href{https://doi.org/10.1002/qj.49711951407}{10.1002/qj.49711951407}.

Rykova, T. \& Oke, P. R. (2022). Stacking of EAC eddies observed from
Argo. \emph{Journal of Geophysical Research: Oceans} \textbf{127}(8),
e2022JC018679.
\href{https://doi.org/10.1029/2022JC018679}{10.1029/2022JC018679}.

Schecter, D. A. (2017). A computational study on the nature of
meso-\(\beta\) scale vortex coalescence in a tropical atmosphere.
\emph{Journal of Advances in Modeling Earth Systems} \textbf{9}(2),
1366--1398.
\href{https://doi.org/10.1002/2016MS000777}{10.1002/2016MS000777}.

Shin, S.-E., Han, J.-Y. \& Baik, J.-J. (2006). On the critical
separation distance of binary vortices in a nondivergent barotropic
atmosphere. \emph{Journal of the Meteorological Society of Japan}
\textbf{84}(5), 853--869.
\href{https://doi.org/10.2151/jmsj.84.853}{10.2151/jmsj.84.853}.

Trieling, R. R., Velasco Fuentes, O. U. \& van Heijst, G. J. F. (2005).
Interaction of two unequal corotating vortices. \emph{Physics of Fluids}
\textbf{17}(8), 087103.
\href{https://doi.org/10.1063/1.1993887}{10.1063/1.1993887}.

Trieling, R. R., Dam, C. E. C. \& van Heijst, G. J. F. (2010). Dynamics
of two identical vortices in linear shear. \emph{Physics of Fluids}
\textbf{22}(11), 117104.
\href{https://doi.org/10.1063/1.3489358}{10.1063/1.3489358}.

Valcke, S. \& Verron, J. (1997). Interactions of baroclinic isolated
vortices: the dominant effect of shielding. \emph{Journal of Physical
Oceanography} \textbf{27}(4), 524--541.
\href{https://doi.org/10.1175/1520-0485\%281997\%29027\%3C0524\%3AIOBIVT\%3E2.0.CO\%3B2}{10.1175/1520-0485(1997)027\textless0524:IOBIVT\textgreater2.0.CO;2}.

von Hardenberg, J., McWilliams, J. C., Provenzale, A., Shchepetkin, A.
\& Weiss, J. B. (2000). Vortex merging in quasi-geostrophic flows.
\emph{Journal of Fluid Mechanics} \textbf{412}, 331--353.
\href{https://doi.org/10.1017/S0022112000008442}{10.1017/S0022112000008442}.

Wu, C.-C., Huang, T.-S., Huang, W.-P. \& Chou, K.-H. (2003). A new look
at the binary interaction: potential vorticity diagnosis of the unusual
southward movement of Tropical Storm Bopha (2000) and its interaction
with Supertyphoon Saomai (2000). \emph{Monthly Weather Review}
\textbf{131}(7), 1289--1300.
\href{https://doi.org/10.1175/1520-0493\%282003\%29131\%3C1289\%3AANLATB\%3E2.0.CO\%3B2}{10.1175/1520-0493(2003)131\textless1289:ANLATB\textgreater2.0.CO;2}.

Zoeller, V. C., Reinaud, J. N., Viúdez, Á. \& Dritschel, D. G. (2026).
An interaction mechanism sustaining near-equilibrium shielded
geophysical vortices. \emph{Journal of Fluid Mechanics} \textbf{1029},
A55.
\href{https://doi.org/10.1017/jfm.2026.11237}{10.1017/jfm.2026.11237}.

\hypertarget{mathematical-sources}{%
\subsubsection{Mathematical sources}\label{mathematical-sources}}

Kelliher, J. P. A characterization at infinity of bounded vorticity,
bounded velocity solutions to the 2D Euler equations. Author manuscript,
\href{https://arxiv.org/abs/1404.3404v2}{arXiv:1404.3404v2}, proposition
6.1, equation (6.1).

Roulley, E. (2022). Vortex rigid motion in quasi-geostrophic
shallow-water equations. Author manuscript,
\href{https://arxiv.org/abs/2202.00404v1}{arXiv:2202.00404v1}, equation
(3.6).

Sultan, S. \& Topalov, P. (2020). On the asymptotic behavior of
solutions of the 2d Euler equation. Author manuscript,
\href{https://arxiv.org/abs/1911.03023v3}{arXiv:1911.03023v3}, lemma
4.3, equation (79).

NIST Digital Library of Mathematical Functions.
\href{https://dlmf.nist.gov/10.32.E9}{Modified Bessel functions,
integral representations, equation 10.32.9}.

\clearpage

\hypertarget{appendices-and-supplementary-material}{%
\subsection{Appendices and Supplementary
Material}\label{appendices-and-supplementary-material}}

\hypertarget{appendix-a.-the-ordered-deformation-kernel-and-its-local-zeros}{%
\subsection{Appendix A. The ordered deformation kernel and its local
zeros}\label{appendix-a.-the-ordered-deformation-kernel-and-its-local-zeros}}

\hypertarget{a.1.-from-a-uniform-disk-to-the-source-integral}{%
\subsubsection{A.1. From a uniform disk to the source
integral}\label{a.1.-from-a-uniform-disk-to-the-source-integral}}

Write \(L=\nabla^2-\kappa^2\) and let
\(\partial_+=\partial_x+i\partial_y\). The decaying Green function of
\(L\) is

\[
G_\kappa(u)=-\frac{K_0(\kappa u)}{2\pi}.
\]

For a uniform initial disk, take the complex position relative to its
centroid and use fixed coordinates parallel and perpendicular to the
initial centre line. In the second derivative of the normalised complex
moment, the initial positions, velocities, first moment derivatives and
normalisation terms are common to all four placements. The changes of
the velocity fields and their spatial gradients vanish on the disk, so
the initial advective acceleration products also cancel. The mixed
Eulerian acceleration is \(i\partial_+\Psi_{\rm mix}\). After accounting
for the factor \(1/2\) in the second-order Taylor coefficient, the
remaining term is

\[
C_i^{(2)}
=\frac{\langle z\,i\partial_+\Psi_{\rm mix}\rangle_i}
        {\langle |z|^2\rangle_i}.
\]

Within the disk, \(L\Psi_{\rm mix}=0\). For a disk of radius \(R_s\),
integration by parts, using \(\partial_+z=0\), gives

\[
\left\langle z\,i\partial_+\Psi_{\rm mix}\right\rangle_i
=\frac{i}{\pi}\int_0^{2\pi}
\Psi_{\rm mix}(R_s,\phi)e^{2i\phi}\,\mathrm d\phi.
\]

Only the second angular harmonic contributes. The source is odd under
reflection about the centre line, so the relevant regular harmonic in
the disk has the form

\[
B I_2(\kappa r)\sin2\phi.
\]

Consequently,

\[
\left\langle z\,i\partial_+\Psi_{\rm mix}\right\rangle_i
=-B I_2(\kappa R_s),
\qquad
\partial_{xy}\Psi_{\rm mix}(x_i,0)=\frac{B\kappa^2}{4}.
\]

The second equality follows from \(I_2(\kappa r)=\kappa^2r^2/8+O(r^4)\)
at the centre. Since \(\langle|z|^2\rangle_i=R_s^2/2\), these
expressions give (14), including its sign and radius factor. That factor
approaches unity as \(\kappa R_s\) tends to zero.

For the left disk, let \(h=\partial_{xy}G_\kappa(u)\). Integrating (13)
by parts twice gives

\[
\begin{aligned}
\int hS_{\rm mix}\,\mathrm dA
=\int\big[&(a_xb_y+a_yb_x)(h_{xx}-h_{yy})\\
&-2(a_xb_x-a_yb_y)h_{xy}\big]\,\mathrm dA .
\end{aligned}
\tag{A1}
\]

The products of the velocity changes vanish near the centre, so the
integrations introduce no singular contribution there. The complex
derivative satisfies

\[
(\partial_x+i\partial_y)^2h
=\frac{i\kappa^4}{8\pi}
\left[K_4(\kappa u)e^{4i\phi}-K_0(\kappa u)\right].
\]

At the upper intersection of the two circles,

\[
\cos\phi=\frac{d^2+u^2-v^2}{2du},
\qquad
\cos\chi=\frac{d^2+v^2-u^2}{2dv}.
\]

At this intersection the two radial gradient products in (A1) are

\[
\begin{aligned}
a_xb_y+a_yb_x&=-a'(u)b'(v)\sin(\phi-\chi),\\
a_xb_x-a_yb_y&=-a'(u)b'(v)\cos(\phi-\chi).
\end{aligned}
\]

Combining them with the fourth harmonic of the Green-function derivative
gives the angular factor

\[
K_4(\kappa u)\cos(3\phi+\chi)
-K_0(\kappa u)\cos(\phi-\chi)
\]

in \(\int hS_{\rm mix}\,\mathrm dA\). The area element in either
half-plane is \(uv\,\mathrm du\,\mathrm dv/(d\,y)\). Multiplication by
the negative disk factor in (14) and addition of the two half-planes
give the left kernel in (15). A half-turn exchanges \(u\) and \(v\) and
leaves a second moment invariant, yielding (16).

Related quadratic nonlocal constructions for the Euler equations include
the pressure inversion of Kelliher (proposition 6.1, equation 6.1) and
the initial far-field coefficients of Sultan \& Topalov (lemma 4.3,
equation 79). Polarising a quadratic velocity product produces
cross-products supported on the intersection of the two changes. For the
modified Helmholtz inversion, the angular integral of Roulley (equation
3.6) gives the corresponding \(I_nK_n\) harmonic representation.
Equations (14)--(16) use these constructions to obtain the ordered
\(K_0\) and \(K_4\) weights for the finite receiving disks. The
manuscript versions used for these mathematical comparisons are listed
in the references.

\hypertarget{a.2.-the-diagonal-zero}{%
\subsubsection{A.2. The diagonal zero}\label{a.2.-the-diagonal-zero}}

At \(u=v=r\), let

\[
\phi=\chi=\arccos\frac{d}{2r},
\qquad
x=\kappa r,\qquad
\rho(x)=\frac{K_0(x)}{K_4(x)},
\qquad
D_*=\frac{2P}{d\,y}.
\]

Then

\[
T(r,r)=D_*K_4(x)[\rho(x)-\cos4\phi].
\]

For \(x>0\), the integral representation of the modified Bessel function
(\href{https://dlmf.nist.gov/10.32.E9}{NIST Digital Library of
Mathematical Functions, equation 10.32.9}) is

\[
K_n(x)=\int_0^\infty
e^{-x\cosh s}\cosh(ns)\,\mathrm ds.
\]

Thus \(1/\rho\) is the expectation of \(\cosh4s\) under a density
proportional to \(\exp(-x\cosh s)\) on \(s>0\). Its derivative is

\[
\frac{\mathrm d}{\mathrm dx}\frac1{\rho}
=-\operatorname{Cov}(\cosh4s,\cosh s)<0.
\]

Hence \(\rho\) is strictly increasing and lies between zero and one. As
\(r\) increases from \(d/2\) to \(d/\sqrt2\), \(\cos4\phi\) decreases
from 1 to \(-1\). The unique root is simple and satisfies
\(\phi_*<\pi/8\).

\hypertarget{a.3.-curvature-and-the-two-zero-locations}{%
\subsubsection{A.3. Curvature and the two zero
locations}\label{a.3.-curvature-and-the-two-zero-locations}}

Evaluate all derivatives at \((r_*,r_*)\). Set

\[
\tau=\tan\phi_*,
\quad c_4=\cos4\phi_*,
\quad s_4=\sin4\phi_*,
\quad E=x\rho'(x),
\]

\[
B_4=K_4(x),
\qquad
H_4=-\frac{xK_4'(x)}{B_4}
=4+\frac{xK_3(x)}{B_4}.
\]

Differentiation of (15) gives

\[
G_*=\frac{D_*B_4}{r_*}
                  (E+4s_4/\tau)>0,
\tag{A2}
\]

\[
\frac{r_*^2T_{vv}}{D_*B_4}
=4(1+\tau^{-2})c_4-(4/\tau+3/\tau^3)s_4,
\tag{A3}
\]

and

\[
\begin{aligned}
\frac{r_*^2(T_{uu}-T_{vv})}{D_*B_4}
={}&-(2+\tau^{-2})E-24c_4\\
&+[2\tau+H_4(2\tau-4/\tau)]s_4 .
\end{aligned}
\tag{A4}
\]

For (A3), at fixed \(u\), let \(\gamma=3\phi+\chi\) and
\(\delta=\phi-\chi\). At the diagonal,

\[
r\gamma_v=2/\tau+\tau,\quad
r\delta_v=\tau,\quad
r^2\gamma_{vv}=\tau-1/\tau-1/\tau^3,
\quad
2ry_v/y=1+\tau^{-2}.
\]

For (A4), put \(u=r+h\), \(v=r-h\). Then \(T_{rh}=T_{uu}-T_{vv}\),
\(y_h=0\) and \(\phi_h=-\chi_h=-\tau/r\) at \(h=0\). Differentiating

\[
T_h=D_*[\partial_r K_0(\kappa r)
 -(\partial_rB_4)\cos4\phi
 -2B_4\tau\sin4\phi/r]
\]

along the diagonal uses \(r\phi_r=1/\tau\),
\(rD_{*,r}/D_*=-(1+\tau^{-2})\) and

\[
x^2K_n''=(x^2+n^2)K_n-xK_n'.
\]

The root relation \(\rho=c_4\) is substituted after differentiation.
Since \(0<\phi_*<\pi/8\), we have \(c_4,s_4>0\), \(0<\tau<\sqrt2-1\) and
\(s_4\geq4\tau c_4\). Substitution of the last inequality into (A3)
gives an upper bound of \(-(12+8\tau^{-2})c_4<0\). In (A4), \(E>0\) and
\(H_4>4\), while \(2\tau-4/\tau<0\) and \(2\tau+H_4(2\tau-4/\tau)<0\).
Hence (A4) is also negative, establishing \(T_{uu}<T_{vv}<0\).

Normalise the nonnegative \(f_i\) by their positive integrals and
represent the two independent radii as \(r+\lambda X_i\) with bounded
centred symmetric \(X_i\). On a compact neighbourhood inside the
triangle domain,

\[
\begin{aligned}
\mathbb E T(r+\lambda X_L,r+\lambda X_R)
={}&T(r,r)\\
&+\frac{\lambda^2}{2}
 (v_LT_{uu}+v_RT_{vv})+O(\lambda^4).
\end{aligned}
\]

The odd terms vanish by symmetry. The implicit function theorem gives

\[
r_L=r_*-\frac{v_LT_{uu}+v_RT_{vv}}{2G_*}
                 \lambda^2+O(\lambda^4).
\]

Exchanging the radial arguments gives \(r_R\) and (17). Both roots move
to larger radii. The receiving-side variance produces the larger shift
for every finite positive \(L_d\) under these assumptions.

The proof is local in width and radius. It requires a gap between the
supports and the observed disks and a neighbourhood that avoids circle
tangency. The finite-width results in table 7 use the full integral.

\hypertarget{appendix-b.-higher-order-deflection-and-numerical-closure}{%
\subsection{Appendix B. Higher-order deflection and numerical
closure}\label{appendix-b.-higher-order-deflection-and-numerical-closure}}

\hypertarget{b.1.-the-third-order-expression-in-non-intersecting-disks}{%
\subsubsection{B.1. The third-order expression in non-intersecting
disks}\label{b.1.-the-third-order-expression-in-non-intersecting-disks}}

We first derive the expression for solutions possessing the required
right time derivatives at initialisation and permitting differentiation
of the material averages. The distinction between these assumptions and
the regularity of the actual initial profiles is addressed below.

For either uniform receiving disk, let the initial complex centre line
be \(A=d e^{i\alpha}\) and let \(W_k\) be its initial relative velocity
from source \(k\). Put

\[
H_k=\delta\langle a_k\rangle,\qquad
z_k=\Delta\partial_{tt}u_k,
\]

where \(a_k=\Delta\partial_t u_k\) and \(u_k\) is written as a complex
velocity. Let \(W,H,\boldsymbol a\) denote the corresponding sums and
\(\boldsymbol V\) the common initial total velocity.

In the non-intersecting case, the initial velocity change of each source
and all spatial derivatives of that change vanish on the disks. In the
second material derivative of the sampled source velocity, the terms
depending solely on the common initial velocities and their spatial
derivatives cancel. The differences that survive are the Eulerian second
derivative, two derivatives involving advection of the Eulerian
tendency, and the displacement of sampling points due to the changed
acceleration. Their relative disk average is

\[
J_k=\delta\left\langle
z_k+2(\boldsymbol V\cdot\nabla)a_k+
           (\boldsymbol a\cdot\nabla)u_k
\right\rangle .
\]

Twice differentiating \(W_k/A\) in (27) then gives

\[
\Phi'''_k(0)=
\left[
\operatorname{Im}\left\{
\frac{J_k}{A}
-\frac{2WH_k+W_kH}{A^2}
\right\}
\right]_{R_b-R_s}.
\tag{B1}
\]

The bracket means evaluation at the large radius minus evaluation at the
small radius. In differentiating the denominator, \(A'=W\) initially and
the placement difference of \(A''\) is \(H\). These give the terms
\(-2WH_k/A^2\) and \(-W_kH/A^2\) in (B1). The direct background has zero
Eulerian time derivatives, but its gradient still enters the
moving-point contribution in \(J_k\).

Of the 240 pairs carried to the third-order calculation, 84 were
resting, 84 were on the \(\beta\)-plane and 72 had axial bearings in
shear. Midpoint inversion exchanges the cores and changes the sign of
\(\beta\) while preserving the relative angle of the two centre lines.
The odd powers of \(\beta\) cancel. The additional formal third-order
\(\beta^2\) contribution comes from two applications of the
background-gradient operator and belongs to the response field.

For the reflection-symmetric part of the initial expansion, reflection
in the centre line reverses the sense of the angular measurement.
Combining this reflection with formal reversal of time reverses the sign
of the dissipative coefficient relative to the inviscid transport. Terms
containing one power of hyperviscosity cancel at this angular derivative
order. The term containing two powers reduces to a local eighth spatial
derivative of the initial velocity difference, which vanishes on the
disks. These are parity and support arguments for the initial
coefficients, not a backward integration of the dissipative equation.
Hyperviscosity remains in the time integrations.

The actual initial PV is not arbitrarily differentiable. For example,
for \(r>0\),

\[
\nabla^2 e^{-r^p}
=p^2(r^{2p-2}-r^{p-2})e^{-r^p}.
\]

For \(p=1.75\) and \(1.8\) this expression is singular at the origin.
The truncated quintic transition in (3) also has only finitely many
continuous derivatives. A weak initial tendency can be expressed without
evaluating fourth derivatives of the PV pointwise: for a smooth periodic
test function \(\varphi\) and source forcing \(s_k\),

\[
\left\langle\partial_t q_k,\varphi\right\rangle
=\int q_k\boldsymbol V\cdot\nabla\varphi\,\mathrm dA
-\nu_4\int q_k\nabla^4\varphi\,\mathrm dA
+\int s_k\varphi\,\mathrm dA.
\]

Likewise the two advective terms in \(J_k\) can be evaluated as boundary
fluxes. For example, incompressibility gives

\[
\left\langle(\boldsymbol V\cdot\nabla)a_k\right\rangle_R
=\frac{1}{\pi R^2}
\int_{\partial B_R} a_k\boldsymbol V\cdot\boldsymbol n\,
\mathrm d\ell.
\]

These representations and the symmetry cancellations avoid attributing a
pointwise high derivative to a non-smooth profile. They do not by
themselves prove that all time-differentiation and limiting operations
in (B1) commute for the entire initial-value family.

The static spectral calculations of (B1) used \(448^2\) and \(672^2\).
Five near-cancellation or near-tie cases were checked at \(896^2\) and
\(1152^2\). The Fourier multiplier for a uniform disk average was
\(2J_1(|\boldsymbol k|R)/(|\boldsymbol k|R)\), with its continuous value
at zero. The two advective derivative terms were evaluated as boundary
fluxes.

Table 9 combines continuum support and symmetry cancellations with
static evaluations of the remaining coefficients. Where the required
right derivatives exist, the coefficient of \(t^m\) is
\(\Phi^{(m)}(0)/m!\). The calculations do not establish classical
third-order time regularity for all the non-integer and truncated
initial profiles. Moreover, a lower-order coefficient that vanishes by
continuum support need not vanish exactly after Fourier truncation and
finite marker sampling (§2.2). The assigned order is therefore not
necessarily the first non-zero numerical coefficient of a discretised
trajectory. The high-resolution calculations concern initial
coefficients, not complete trajectory integrations.

\hypertarget{b.2.-closure-of-the-angular-and-radial-contributions}{%
\subsubsection{B.2. Closure of the angular and radial
contributions}\label{b.2.-closure-of-the-angular-and-radial-contributions}}

Over the two principal grids, the maximum difference between the
measured angle change and the six-source trapezoidal sum was
approximately \(2.252\times10^{-4}\) radians. Simpson integration
reduced the maximum to approximately \(5.389\times10^{-5}\) radians. In
the twenty retrospective recovery windows the maximum discrepancy was
approximately \(4.98\times10^{-6}\) radians, and Simpson integration
preserved the leading positive contribution in each comparison.

For a particular pair and time, a sufficient condition for agreement of
the measured and reconstructed signs is

\[
|\Phi(t)|>|\Phi(t)-\widehat\Phi(t)|.
\]

A maximum reconstruction error without the corresponding distances of
the individual angles from zero does not establish sign agreement.
Likewise, closure of the sum does not establish the numerical separation
of the two largest individual contributions.

An additional ten-pair check explicitly transported both sides and an
independently forced background response. For stage-weighted source
displacements \(w_k\), let \(a,b\) be the complex centre lines at the
beginning and end of a step. One finite-step allocation of the angle
change is

\[
\delta\phi_k=
\operatorname{Im}\left[
w_k\frac{\log(b/a)}{b-a}
\right],
\tag{B2}
\]

for non-zero centre lines and a continuous phase branch, with the limit
\(1/a\) for the quotient as \(b\to a\) on the branch with vanishing
angular increment. Since \(\sum_k w_k=b-a\), the sum gives the angular
increment of that step. The corresponding radial allocation is

\[
\delta d_k=
\operatorname{Re}\left[
w_k\frac{(b+a)^*}{|b|+|a|}
\right].
\]

The maximum discrepancies between the sums and the trajectory increments
in these checks were below \(6.53\times10^{-16}\) for angle and
\(5.56\times10^{-15}\) for distance.

These identities test the numerical consistency of the specified source
partition. Spatial discretisation error, the choice of source labels and
the response of a flow to an actual intervention require separate
assessments.

\hypertarget{appendix-c.-conditions-and-displacement-margins-of-the-selected-reversals}{%
\subsection{Appendix C. Conditions and displacement margins of the
selected
reversals}\label{appendix-c.-conditions-and-displacement-margins-of-the-selected-reversals}}

Table C.1 brings together the twenty comparisons used in §4.1 and
Appendix F.3. The first three are the additional comparisons from the
crossed core sets and \(P_4\); the remaining seventeen belong to the
principal orientation experiment. Core sets A--E and \(P_0\) are defined
in table 1. The additional sets are \(BC=(2.73,3.45)\),
\(CB=(2.05,3.24)\) and \(P_4=(2.60,3.00)\), in \((p,L_d)\) order.

Each condition is specified by its bearing in degrees and its
background: \(f\) denotes rest and \(+,-\) denote
\(\sigma=+0.025,-0.025\), respectively. The left condition is the
original \(MD\) pair and the right condition the original \(DM\) pair.
The triples \((k_{MD},k_{DM};k_{\mathcal D})\) give the assigned leading
orders of the two individual deflections and of their difference (33).
Order three refers to the formal calculation in appendix B.

The primary-grid columns \(u\) and \(q_*\) are \(\mathcal D\Delta U^*\)
and \(\mathcal D\Delta Q^*\) at time 112. The last two columns give the
exchange margin \(m_{\rm swap}\) of §4.1 on each grid using the original
subtraction order. Values are rounded after calculating the contrasts
and margins.

\textbf{Table C.1. Reversal conditions, initial deflection orders and
terminal displacement contrasts.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0938}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1250}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0938}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0938}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0938}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Core set
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(MD\) condition
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(DM\) condition
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Orders
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(u\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(q_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(m_{176}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(m_{224}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(BC\) & 3.625 & \((135,-)\) & \((45,-)\) & \((2,2;2)\) & -1.640 & 9.457
& 4.959 & 4.958 \\
\(CB\) & 3.825 & \((135,-)\) & \((45,-)\) & \((2,2;2)\) & -0.712 & 8.062
& 3.676 & 3.683 \\
\(P_4\) & 3.450 & \((100,-)\) & \((100,+)\) & \((2,2;2)\) & -1.914 &
11.452 & 5.566 & 5.526 \\
A & 3.825 & \((45,f)\) & \((45,-)\) & \((3,2;2)\) & -1.268 & 10.007 &
4.919 & 4.914 \\
B & 3.825 & \((45,f)\) & \((45,-)\) & \((3,2;2)\) & -1.258 & 9.973 &
4.422 & 4.431 \\
C & 3.400 & \((90,-)\) & \((90,f)\) & \((3,3;3)\) & +0.212 & 8.771 &
3.642 & 3.631 \\
C & 3.400 & \((90,-)\) & \((90,+)\) & \((3,3;3)\) & +1.691 & 10.179 &
2.162 & 2.150 \\
C & 3.625 & \((90,-)\) & \((90,+)\) & \((3,3;3)\) & +0.950 & 9.414 &
3.701 & 3.687 \\
E & 3.825 & \((45,f)\) & \((45,-)\) & \((3,2;2)\) & -1.258 & 10.089 &
4.616 & 4.638 \\
B & 3.625 & \((90,-)\) & \((45,-)\) & \((3,2;2)\) & -1.847 & 9.007 &
5.274 & 5.248 \\
B & 3.625 & \((135,-)\) & \((45,-)\) & \((2,2;2)\) & -2.288 & 9.450 &
5.715 & 5.689 \\
C & 3.400 & \((90,-)\) & \((0,-)\) & \((3,3;3)\) & +0.034 & 10.026 &
3.820 & 3.809 \\
C & 3.625 & \((90,-)\) & \((0,-)\) & \((3,3;3)\) & +0.423 & 10.838 &
4.227 & 4.218 \\
C & 3.625 & \((135,-)\) & \((0,-)\) & \((2,3;2)\) & +0.720 & 11.304 &
4.694 & 4.685 \\
C & 3.825 & \((90,-)\) & \((45,-)\) & \((3,2;2)\) & -0.559 & 6.787 &
3.672 & \(3.660^\dagger\) \\
C & 3.825 & \((135,-)\) & \((45,-)\) & \((2,2;2)\) & -0.045 & 8.288 &
3.160 & 3.169 \\
D & 3.625 & \((135,-)\) & \((0,-)\) & \((2,3;2)\) & +1.040 & 9.055 &
2.145 & 2.131 \\
E & 3.625 & \((90,-)\) & \((45,-)\) & \((3,2;2)\) & -1.857 & 8.909 &
5.320 & 5.315 \\
E & 3.625 & \((135,-)\) & \((45,-)\) & \((2,2;2)\) & -2.412 & 9.358 &
5.875 & 5.870 \\
\(P_0\) & 3.625 & \((135,-)\) & \((0,-)\) & \((2,3;2)\) & +1.969 & 9.174
& 1.377 & 1.376 \\
\end{longtable}

All twenty primary-grid comparisons retained their reversal under the
common initial-peak threshold. The common-peak rule also retained all
twenty on refinement.

\(^\dagger\) In core set C at \(d=3.825\), \(90^\circ\) in negative
shear, the refined \(MD\) condition became \(M?\) under the individual
anomaly-PV peak rule because \(OO\) was unresolved at \(t=100\) on the
\(0.45\) level (§3.2). The refined displacement margin is reported for
the original pair of conditions, not as evidence that the refined
material classification remained definite.

The five third-order differences all involve core set C at separation
3.40 or 3.625. In every row \(d-R_b>2.32\) and \(R_b<1.29\), so neither
receiving disk samples the initial change of velocity. The contact
calculation (30) is not used to assign a higher order to any row of this
table.

\hypertarget{appendix-d.-auxiliary-local-transition-mixed-retention-and-mean-pv-controls}{%
\subsection{Appendix D. Auxiliary local-transition, mixed-retention and
mean-PV
controls}\label{appendix-d.-auxiliary-local-transition-mixed-retention-and-mean-pv-controls}}

\hypertarget{d.1.-local-reference-profile-transition-and-its-limits}{%
\subsubsection{D.1. Local reference-profile transition and its
limits}\label{d.1.-local-reference-profile-transition-and-its-limits}}

An earlier resting experiment with the reference profile and equal ring
half-widths of 0.26 gave \(II\) retention and \(OO\) merger at
\(d=3.45\) and at the subsequently tested separation 3.425. Both changes
persisted under the alternative marker assignments in Appendix D.4. The
experiment used \(176^2\) and \(256^2\) grids with time steps 0.08 and
0.04 and the earlier outcome rule described in §2.5.

At \(d=4.05\), \(OO\) retained two cores. At \(d=3.475\), its marker
separations at \(t=100\) were 0.9028 and 0.9046 on the two grids. Both
evolutions met the merger requirements at the next three observations
but remained unresolved under the four-observation rule.

Using the known transition at 3.45 as a reference, we compared a rule
assigning merger only to \(OO\) with two rules based on the time-12
centroid separation or mean log aspect ratio. Each test separation
contributed seven configurations (Appendix D.4).

\textbf{Table 2. Local reference-profile tests.} Only matching definite
classifications on the two grids enter the scores. The second group was
added after examining the first.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.0968}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1290}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Test separations
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Configurations
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Definite \(D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Definite \(M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Always \(D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Placement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Distance
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Shape
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3.35, 3.55 & 14 & 5 & 0 & 5/5 & 5/5 & 5/5 & 5/5 \\
3.425, 3.475 & 14 & 7 & 1 & 7/8 & 8/8 & 8/8 & 8/8 \\
\end{longtable}

The three rules gave identical scores in these two groups, which
contained only one confirmed merger. At the previously examined
separation of 4.05, however, the placement rule failed for \(OO\), the
distance rule misclassified both definite configurations (\(IO\) and
\(OO\)), and the shape rule identified both correctly. These cases lie
outside table 2. Agreement near the known transition did not establish
equivalence of the three predictors.

\hypertarget{d.2.-mixed-placement-material-retention}{%
\subsubsection{D.2. Mixed-placement material
retention}\label{d.2.-mixed-placement-material-retention}}

The \(II\) and \(OO\) comparisons move both rings together. A mixed
placement permits a different measurement within a single flow.

For the reference-profile experiment, let \(W_j(C,t)\) be the initial
marker weight of population \(j\) found in qualifying component \(C\) at
the highest PV level, and let \(W_j(0)\) be the total initial weight of
that population. At each of the four late observations we require
distinct, unique maximisers with positive occupancy for the two
populations. Define

\[
r_j=\min_{t\in\{100,104,108,112\}}
       \max_C\frac{W_j(C,t)}{W_j(0)}.
\tag{6}
\]

The two minima need not occur at the same time. We denote them by
\(r_I\) and \(r_O\) according to the ring initially surrounding each
population. This statistic compares retention on the two sides of a
mixed flow. It is distinct from the paired outcome change between \(II\)
and \(OO\).

The reference-profile experiment used five separations, 3.35, 3.425,
3.45, 3.475 and 3.55. Each contributed three distinct mixed
configurations: \(IO\) with equal half-widths of 0.26 and \(IO\), \(OI\)
with half-widths \((0.14,0.34)\). For unequal widths, the first factor
in (3) becomes \(H((r-c+w)/(2w))\). At \(c=2.06\) and \(w=0.34\) the
transition overlaps the outer taper by 0.04.

In all 15 mixed configurations,

\[
r_O-r_I>0.
\]

The inequality persisted on both grids, with 128 equal-weight markers
and with a 640-point area quadrature, under three marker-assignment
rules. The smallest difference across the
\(15\times2\times2\times3=180\) numerical comparisons was 4.69
percentage points. The quadrature and assignment checks are described in
Appendix D.4.

Seven of the 15 physical configurations retained two cores on both
grids, five were unresolved on both and three differed between grids.
None gave a definite merger. With the narrow transition held on the
left, exchanging \(IO\) and \(OI\) exchanged the side with lower minimum
retention. The lower retention followed the inner ring rather than a
fixed side of the domain or the narrower transition.

A separate three-profile experiment using the ring construction in §4.3
also gave larger outer-side than inner-side retention minima in its six
mixed configurations. Table 4 reports the minima from that experiment
separately.

\textbf{Table 4. Late retention minima in the unequal-width experiment
of §4.3 at \(d=3.45\).} The candidate ring centres were 1.705 and 2.215.
Values use the \(256^2\) grid, 640 markers per disk and the original
floor-based assignment with periodic connectivity. Differences in the
third numerical column were calculated before rounding. The last column
gives the range over the four late observations of the PV diagnostic
defined in Appendix D.3.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Profile
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Placement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(100r_I\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(100r_O\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(100(r_O-r_I)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Range of \(D_q(t)-D_q(0)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & \(IO\) & 83.81 & 100.00 & 16.19 & 0.04038--0.04524 \\
A & \(OI\) & 88.41 & 99.95 & 11.53 & 0.03436--0.03907 \\
B & \(IO\) & 57.32 & 84.01 & 26.69 & 0.05124--0.05525 \\
B & \(OI\) & 58.81 & 83.27 & 24.46 & 0.05443--0.05820 \\
C & \(IO\) & 58.65 & 86.31 & 27.66 & 0.05593--0.05887 \\
C & \(OI\) & 59.31 & 87.76 & 28.44 & 0.05375--0.05648 \\
\end{longtable}

The smallest difference between retention minima across resolutions,
quadratures and assignments in this second experiment was 2.35
percentage points. One of the 288 individual high-level frame
comparisons reversed the ordering, with outer and inner retention of
99.54\% and 99.73\%. The ordering therefore concerns the separate late
minima, not every instantaneous measurement. It was also more robust
than the outcome classifications, two of which changed under alternative
marker assignments on the coarser grid (Appendix D.4).

\hypertarget{d.3.-retention-and-mean-sampled-pv}{%
\subsubsection{D.3. Retention and mean sampled
PV}\label{d.3.-retention-and-mean-sampled-pv}}

For the smoothed PV \(\widetilde q\), sampled bilinearly using the
640-point quadrature, define

\[
D_q(t)=\langle\widetilde q(t)\rangle_O
          -\langle\widetilde q(t)\rangle_I.
\]

In the six mixed configurations of table 4, \(D_q(0)\) ranged from
0.00587 to 0.00812 across the two grids. The late values ranged from
0.04247 to 0.06688. All 48 late readings gave \(D_q(t)-D_q(0)>0\).

The equal-width reference experiment gives a counterexample to
extrapolating this sign. At all four late observations on both grids,
\(D_q-D_q(0)\) was positive at \(d=3.65\) and negative at 3.75. The raw
difference \(D_q\) remained positive at 3.75 and became negative at
3.85. Both populations retained every marker under bilinear assignment
at all tested separations from 3.75 to 4.05.

For a marker drawn with its quadrature weight, let \(P_j(s)\) be the
fraction on side \(j\) with \(\widetilde q>s\). Integrating the
difference of the two indicator functions gives

\[
D_q=\int_{\mathbb R}[P_O(s)-P_I(s)]\,\mathrm ds .
\tag{7}
\]

A threshold count samples one level of these distributions, whereas (7)
uses all levels. Connected-component assignment imposes an additional
spatial condition. The example with unit retention and a reversal of
\(D_q\) shows that retaining all markers above a specified level does
not determine which population samples the higher mean PV.

\hypertarget{d.4.-local-classification-rules-and-marker-assignment-sensitivity}{%
\subsubsection{D.4. Local classification rules and marker-assignment
sensitivity}\label{d.4.-local-classification-rules-and-marker-assignment-sensitivity}}

Each separation in table 2 contributed seven distinct configurations.
For equal ring half-widths of 0.26, the three independent placements
were \(II\), \(IO\) and \(OO\); the half-turn of \(IO\) supplied a
symmetry check. For left and right half-widths of 0.14 and 0.34,
respectively, all four placements were included.

The placement rule assigned merger only to \(OO\). The two motion rules
used, separately, the separation and the mean log aspect ratio of 640
markers per disk at \(t=12\). Each scalar inherited the outcome of the
nearest of the three historical reference values for \(II\), \(IO\) and
\(OO\) at \(d=3.45\) on its own grid. Ties were assigned to two cores.

For the initially selected separations 3.35 and 3.55, eight
configurations were unresolved on both grids and one differed between
grids. For the subsequently added separations 3.425 and 3.475, four were
unresolved on both grids and two differed between grids. These
configurations do not contribute to the definite-case scores in table 2.

The reference-profile checks in Appendix D.2 used 128 equal-weight
markers or a 640-point quadrature with ten Gauss nodes in squared radius
and 64 azimuths. The three assignment methods were flooring the grid
coordinates, assigning the nearest grid node, and bilinear interpolation
of PV with the highest-PV corner identifying the component. The primary
analysis used flooring and periodic component connectivity.

The assignment itself can break rotational symmetry. At \(d=3.45\) with
equal widths, half-turn-related configurations on \(176^2\) with 640
markers gave inner retentions of 69.80\% and 74.16\% by flooring.
Bilinear assignment gave 77.61\% for both.

In the separate unequal-width experiment of table 4, the primary
late-window rule gave seven two-core outcomes, five unresolved outcomes
and no mergers. On \(192^2\), nearest-node assignment changed B at
\(II\) to two retained cores, and bilinear assignment additionally
changed C at \(OI\) to two retained cores. Alternative assignments did
not change the classifications on \(256^2\). These checks concern the
late classifications, not the sign of every instantaneous retention
difference.

\hypertarget{appendix-e.-auxiliary-deformation-controls-complete-core-response-and-moment-interventions}{%
\subsection{Appendix E. Auxiliary deformation controls, complete-core
response and moment
interventions}\label{appendix-e.-auxiliary-deformation-controls-complete-core-response-and-moment-interventions}}

\hypertarget{e.1.-covariance-evolution-and-mean-single-ring-effects}{%
\subsubsection{E.1. Covariance evolution and mean single-ring
effects}\label{e.1.-covariance-evolution-and-mean-single-ring-effects}}

For a material population with constant marker weights, let
\(\boldsymbol r\) and \(\boldsymbol v\) be positions and velocities
relative to their respective means. For nonsingular position covariance
define

\[
G=\langle\boldsymbol r\boldsymbol r^T\rangle,
\qquad
M_c=\langle\boldsymbol v\boldsymbol r^T\rangle G^{-1}.
\]

Constant marker weights give the exact covariance evolution

\[
\dot G=M_cG+GM_c^T.
\]

In complex coordinates \(z=x+iy\) relative to the centroid, put

\[
Z=\frac{\langle z^2\rangle}{\langle |z|^2\rangle},
\quad
\mathcal S=M_{c,11}-M_{c,22}
             +i(M_{c,21}+M_{c,12}),
\quad
\omega=\frac{M_{c,21}-M_{c,12}}{2}.
\]

Differentiating the normalised covariance gives

\[
\dot Z=\mathcal S+2i\omega Z
       -Z\operatorname{Re}(\overline{\mathcal S}Z).
\tag{8}
\]

For \(0<|Z|<1\), the log aspect ratio of the covariance ellipse is
\(Y=\operatorname{atanh}|Z|\) and its axial angle is
\(\theta=\arg Z/2\). Thus

\[
\dot Y=\operatorname{Re}(\mathcal S e^{-2i\theta}),
\qquad
\dot\theta=\omega+
       \frac{\operatorname{Im}(\mathcal S e^{-2i\theta})}{2|Z|}.
\tag{9}
\]

The fitted gradient \(M_c\) describes the finite material population and
need not equal the local velocity gradient at its centroid. Equations
(8)--(9) do not assume that the population remains elliptical. At
circularity the major axis is undefined, and we use (8).

The double-angle representation and the distinction between strain and
rotation have precedents in elliptical vortex and moment models (Kida
1981, equations 3.2--3.3; Melander, Zabusky \& Styczek 1986, equations
3.19--3.21; Maze, Carton \& Lapeyre 2004, equations 4.4--4.5; Lilly
2018). For a uniform Euler ellipse under imposed strain \(e\), measuring
\(\theta\) from the stretching axis and including the self-induced
gradient in the total fit recovers Kida's \(\dot Y=2e\cos2\theta\). The
rotation of the fitted velocity field and that of the ellipse axes are
distinct. For identically seeded disks, the matched initial velocities
give the same \(G\) and \(M_c\) in all four placements. The question is
how the subsequent strain comes to differ.

An earlier experiment used four quintic-ring profiles under three
imposed-flow conditions: rest and two senses of rotation with fixed
strain axes. These backgrounds differ from the sinusoidal shear
experiments of §3. We express each response below as that of the
left-hand receiver. For identical bare cores and equal transition
widths, a half-turn maps \(IO\) to \(OI\) when the prescribed flow and
initial marker patterns have the corresponding symmetry. The right-hand
population of the \(IO\) evolution then supplies the left-hand response
for \(OI\). The two mixed entries in (10) are consequently observations
of two receiving populations, not independent realisations.

For this comparison let \(Y\) denote the change of log aspect ratio from
its initial value and put

\[
D_Y=Y_{II}-Y_{OO},\qquad H_Y=Y_{IO}-Y_{OI}.
\]

The mean effects of moving the receiving and companion rings inward are

\[
E_{\rm own}=\frac{D_Y+H_Y}{2},
\qquad
E_{\rm comp}=\frac{D_Y-H_Y}{2}.
\tag{10}
\]

These contrasts identify which ring is moved. The projection in (9)
identifies which part of the evolving flow supplies the resulting
stretch.

\textbf{Table 5. Log aspect-ratio increments and inward-placement
effects at \(t=12\).} The example uses \((p,L_d)=(2.6,3.0)\), initial
bearing \(45^\circ\), fixed strain axes and counterclockwise background
rotation on \(256^2\).

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(Y_{II}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(Y_{IO}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(Y_{OI}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(Y_{OO}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(E_{\rm own}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(E_{\rm comp}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3.45 & 0.49017 & 0.62009 & 0.40845 & 0.80127 & -0.04973 & -0.26137 \\
3.90 & 0.41361 & 0.39384 & 0.12747 & 0.05160 & +0.31419 & +0.04782 \\
\end{longtable}

\hypertarget{e.2.-strain-alignment-gaussian-counterexamples-and-crossover-prediction}{%
\subsubsection{E.2. Strain alignment, Gaussian counterexamples and
crossover
prediction}\label{e.2.-strain-alignment-gaussian-counterexamples-and-crossover-prediction}}

To distinguish the ring that was moved from the velocity source that
supplied the stretch, we fit each velocity contribution on the same
evolving marker population. For the induced core and ring velocities we
use the initial-source labelling and separate inversion described in
Appendix E.3. For contribution \(k\), write the projected elongation
rate as \(2s_k C_k\), where \(s_k\) is half the difference between the
eigenvalues of the symmetric fitted gradient and
\(C_k=\cos 2(\theta-\phi_k)\) measures alignment with its stretching
axis. For a difference between two configurations,

\[
\delta\dot Y_k
=2\delta s_k\,\overline C_k
 +2\overline s_k\,\delta C_k ,
\tag{11}
\]

The bars denote arithmetic means of the two values. The strength and
alignment contributions are the time integrals of the first and second
terms in (11). The split requires identifiable axes: a vanishing strain
has zero projection, but no unique stretching direction. The unweighted
diagnostic \(\int\delta s_k\,\mathrm dt\) contains neither the factor of
two nor the alignment weight and is not the strength contribution in
(11).

In 26 near-separation comparisons on each of two grids, integrated over
\(0\leq t\leq12\), the companion-core strength contribution was negative
and the alignment contribution positive and larger in magnitude. This
held for the simultaneous \(OO-II\) contrast (\(-\Delta Y\)) and for the
outward companion-ring effect averaged over both receiving-ring
placements. In the near-separation example of table 5, the
companion-core contribution to the latter effect was \(+0.14920\),
comprising \(+0.15930\) from alignment and \(-0.01010\) from strength.
The increased projected stretch therefore arose despite an opposing
strength contribution.

Improved alignment did not require slower rotation of the receiving
core. Five resting, purely negative Gaussian-ring cases exhibited
additional axis rotation of 0.76°--10.03°. Other Gaussian profiles gave
the largest near-separation contribution to the companion ring rather
than the companion core. Neither the dominant source nor the balance of
the two placement effects was universal.

The accuracy of the integrated budgets also varied with profile. The
absolute elongation-budget residual reached 0.03842 over
\(0\leq t\leq12\) in a compact double-Gaussian case. The finer output
used to resolve the small quintic-ring contrast in §4.3 does not bound
this error. Appendix E.5 gives the Gaussian-profile controls and their
numerical limitations.

The 12 principal quintic comparisons satisfied \(D_Y<0\) at \(d=3.45\),
\(D_Y>0\) at the wider separation of 3.90 in the imposed flows or 4.05
at rest, and \(H_Y>0\) at both separations at time 12. Thus \(OO\) was
more elongated at the smaller separation and \(II\) at the larger one.
The identity

\[
E_{\rm own}^2-E_{\rm comp}^2=D_YH_Y
\]

relates the reversal of elongation ordering to the change in the larger
mean placement effect. These two observations are algebraically
dependent.

The pre-specified requirement that all 12 comparisons satisfy these
inequalities from 9.2 through 14.4 failed. The two grids shared eleven
successful samples between 9.2 and 13.2 at intervals of 0.4. In the
clockwise counterexample on \(256^2\), the near-separation \(D_Y\)
changed from \(-0.012005\) at 13.2 to \(+0.037401\) at 13.6 and
\(+0.134524\) at 14.4. The shorter common interval was identified
retrospectively.

An additional three-profile test using the original ring centres, 1.55
and 2.06, also failed its prescribed common direction and minimum
contrast. In profile B, \(Y_{OO}-Y_{OI}\) was \(-0.05042\) at time 12 on
\(256^2\), with a change of ordering between 11.64 and 11.66 on
\(384^2\). This test is distinct from the unequal-width construction in
§4.3.

Could the separation at which the elongation ordering changes be
predicted before integrating the pair? An earlier estimate combined two
weighted radial moments with the responses of isolated vortices forced
through time 12. It was available before the paired integration, but not
from the initial field alone. Appendix E.5 gives the scaling, its
calibration and the definition of the PV second angular mode.

Five new profiles were tested in two backgrounds. For each measured
difference we distinguish the first zero encountered as separation
increases from a zero at which the difference changes from negative to
positive. These need not be the same. Table 6 evaluates both definitions
for the PV mode and the first crossing for material elongation. The
comparator transfers the corresponding crossover of \(P_4\) in the same
background without adjustment for the new profile.

\textbf{Table 6. Mean absolute errors in predicting the separation at a
change of ordering.} Errors are in units of the bare-core scale. The
transferred reference value is a retrospective comparator.

\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Predicted crossover & Two-moment estimate & Transferred reference \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
First root of the PV second-mode difference & 0.303 & 0.116 \\
Negative-to-positive root of that difference & 0.108 & 0.116 \\
First root of the material elongation difference & 0.246 & 0.210 \\
\end{longtable}

Five of ten purely negative Gaussian-ring scans had two PV-mode roots.
The distinction between targets is physical as well as numerical. The PV
mode samples total PV over radii 0.35--1.25, whereas the initial
material disk has radius 0.42. At \(d=3.45\) the outermost PV sampling
circle reaches within 2.20 of the companion centre and can already
include companion-ring PV. In the 24 fixed-receiver comparisons on
\(256^2\), the initial PV-mode differences were 0.00060--0.00096 despite
the identical initial material shapes. Appendix E.5 gives a
multiple-root example. Perrot et al.~(2010, §3.4) also distinguished
moment-based and contour-based deformation measures in a coupled QG--SQG
interaction involving different vertical levels.

The two-moment estimate slightly reduced the mean error for the
negative-to-positive PV-mode root but increased it for the first
material-elongation root. Its performance on the former target does not
establish a predictive advantage on the latter.

Nor did large elongation differences imply frequent changes of material
outcome. Of 78 longer integrations in this earlier series, two merged,
56 retained two cores and 20 were unresolved. Only twelve of the 26
grouped comparisons had definite outcomes at both pure placements, with
one change of material outcome.

\hypertarget{e.3.-initial-response-of-the-complete-positive-core}{%
\subsubsection{E.3. Initial response of the complete positive
core}\label{e.3.-initial-response-of-the-complete-positive-core}}

The central material disks avoid the changed-velocity region in (4), but
the positive bare-core PV profile has a non-zero tail extending through
it. We first examine the response of this complete profile, rather than
the response of the central markers alone.

Decompose the anomaly into fields initialised from the two positive
cores, the two rings and a background-gradient response initially equal
to zero. Each field is transported by the complete velocity and
subjected to the same hyperviscosity. Only the response receives the
source \(-v[\beta+(K^2+\kappa^2)U]\). Linear inversion then gives the
velocity associated with each transported source. A core or ring label
refers to its initial PV distribution, not to the sign or position of
that PV at a later time.

This partition follows the distinction between sources and receiving
regions used in piecewise PV inversion (Wu et al.~2003, §3b). An
instantaneous spatial cut along the bisector would assign part of an
overlapping ring to the opposite vortex even at initialisation.
Reconstruction of the total field alone cannot distinguish such a
spatial partition from one retaining the original source identities.

On the unbounded plane, place the left core at zero and the right one at
\(d\). Write \(z=x+iy=d+s e^{i\phi}\), \(r=|z|\), and let
\(\Delta V(s)\leq0\) be the azimuthal velocity difference of the right
ring. The initial tendency difference of the left positive-core label
\(T_L\) is

\[
g_L=\Delta\partial_t T_L(0)
=-\Delta\boldsymbol u_{\rm right\,ring}\cdot\nabla f
=\frac{d\,\Delta V(s)f'(r)y}{sr}.
\tag{20}
\]

The left ring has zero initial advection of its own radial positive-core
profile. Since \(f'<0\), the weight \(w=yg_L\) is nonnegative. The core
mass is

\[
M_f=2\pi\int_0^\infty f(r)r\,\mathrm dr
=\frac{2\pi}{p}\Gamma(2/p),
\]

where \(\Gamma\) in this expression is the gamma function.

Let \(C_c\) be the complex line joining the two complete positive-core
centroids. For the following unbounded-plane calculation, \(A_R\) joins
the material centroids of two initially uniform continuous disks of
radius \(R\); the averages in (22) are area averages at initialisation.
For

\[
R<\min(1.29,d-2.32),
\]

the initial marker velocity difference is zero. The complete-core
centroids, weighted by their respective transported positive-core
labels, have opposite transverse tendency differences. Thus, with
\(\eta_R=\arg(A_R/C_c)\) and with the initial centre line directed from
left to right,

\[
\Delta\arg(A_R)'(0)=0,\qquad
\Delta\eta_R'(0)
=\frac{2}{M_fd}\int w\,\mathrm dA>0.
\tag{21}
\]

The complete-core second moment can also change at first order. For
example, the change of the derivative of the left normalised complex
moment in the initial centre-line coordinates is
\(2i\int xw\,\mathrm dA/\int r^2f\,\mathrm dA\).

Equation (21) is independent of the background, initial bearing and
deformation radius in this unbounded-plane calculation. The
positive-core tail responds immediately while the central markers have
identical initial velocities. Both the complete-core centroid line and
its second moments can respond at first order; their derivative orders
do not establish that a change in shape precedes a change in the
centroid line.

To obtain the radial response, define

\[
\mathcal H(r)=\frac{\kappa K_1(\kappa r)}{2\pi r},
\qquad
b(R)=\frac{2I_1(\kappa R)}{\kappa R}.
\]

Inverting (20) and averaging the source-free velocity difference over
the receiving disks gives

\[
\begin{aligned}
\Delta V'_{\rm own}(0)
&=-2b(R)\int w\mathcal H(r)\,\mathrm dA<0,\\
\Delta V'_{\rm comp}(0)
&=+2b(R)\int w\mathcal H(s)\,\mathrm dA>0,\\
\Delta V'_{\rm core}(0)
&=2b(R)\int w[\mathcal H(s)-\mathcal H(r)]\,\mathrm dA .
\end{aligned}
\tag{22}
\]

These are the positive-core source contributions to the derivative of
the marker radial velocity difference. The two contributions have
opposite signs. Since \(\mathcal H\) decreases, redistributed PV with
\(x>d/2\) contributes positively to their sum and that with \(x<d/2\)
contributes negatively.

A sufficient geometric condition for a positive sum is

\[
d\geq2(2.32)=4.64.
\]

Indeed, throughout the changed-velocity region of the right ring,
\(x\geq d-2.32\geq d/2\), with strict inequality on a set of positive
weight. Equation (22) then gives \(\Delta V'_{\rm core}(0)>0\). This is
a sign condition for the initial positive-core contribution on the
unbounded plane, not a merger threshold. The separations in the 484-pair
experiment lie below this sufficient bound.

The initial complete-core versus small-disk angle difference in (21) had
a positive growth rate throughout the 484-pair calculation. The
corresponding positive-core radial derivative was negative in 312 pairs
and positive in 172. A common sign of the initial angular response
permits either sign of this radial contribution.

\hypertarget{e.4.-non-uniqueness-of-moment-only-radial-velocity-closures}{%
\subsubsection{E.4. Non-uniqueness of moment-only radial-velocity
closures}\label{e.4.-non-uniqueness-of-moment-only-radial-velocity-closures}}

The distinction between the two measurements can also be established by
construction.

Use coordinates along the initial line of centres. Choose a smooth
radial \(\chi\) equal to one for \(r\leq0.42\), zero for \(r\geq1.2\),
and with an intermediate negative lobe such that
\(\int r^3\chi(r)\,\mathrm dr=0\). Add the local streamfunction
perturbations

\[
\delta\psi_L=\epsilon y\chi(r),
\qquad
\delta\psi_R=-\epsilon y\chi(r).
\]

Odd symmetry and the integral constraint set all moments of either
streamfunction perturbation through degree two to zero. For any
polynomial \(P\) of degree at most two, integration by parts gives

\[
\int P\,\delta q\,\mathrm dA
=\int\delta\psi\,(\nabla^2-\kappa^2)P\,\mathrm dA=0.
\]

On the two central disks, however, the perturbation velocities are
\((-\epsilon,0)\) and \((+\epsilon,0)\). The relative radial velocity
changes by \(2\epsilon\), whose sign can be reversed without changing
any of these moments. The perturbation changes the velocity inside the
disks. It proves non-uniqueness of a moment-only radial-velocity closure
for general smooth fields; it is not another member of the
velocity-matched family in (3).

We also compared interventions on the simulated fields. Let \(\Sigma_H\)
and \(\Sigma_D\) be the host and donor positive-core covariances in
their respective centre-line frames. Define their unit-determinant shape
tensors by

\[
H=\frac{\Sigma_H}{\sqrt{\det\Sigma_H}},
\qquad
D=\frac{\Sigma_D}{\sqrt{\det\Sigma_D}}.
\]

For positive-definite covariances the map

\[
A_{\rm sh}
=H^{-1/2}
 \left(H^{1/2}DH^{1/2}\right)^{1/2}
 H^{-1/2}
\]

satisfies \(A_{\rm sh}HA_{\rm sh}^T=D\) and \(\det A_{\rm sh}=1\).
Consequently,

\[
A_{\rm sh}\Sigma_H A_{\rm sh}^T
=\sqrt{\frac{\det\Sigma_H}{\det\Sigma_D}}\,\Sigma_D .
\]

The ideal affine transformation transfers the donor's aspect ratio and,
when defined, its orientation relative to the centre line, while
preserving the host covariance determinant. It transfers the complete
covariance only if the two determinants agree.

We applied the map about the host label centroid, subtracted the
original label from the total anomaly and added the transformed label.
The basic implementation left marker positions unchanged. Alternatives
moved the markers with the transformed label or used a signed moment
correction. A separate intervention rotated the complete anomaly and
markers about the core midpoint while retaining the imposed background.

Among 242 pairs with shear, the shape intervention at time 0.16 gave a
larger radial-velocity change than the rotation in 233 cases with
symmetric marker sampling and 241 with the original spiral sampling.
Only 90 pairs moved closer to the donor velocity in both exchange
directions. Different implementations of the same second-moment target
could produce opposite radial responses at time 8.

The moment-preserving construction above establishes non-uniqueness of
the \textbf{instantaneous} radial velocity for general fields. The
continuation experiments give a separate numerical result: after a
single shape exchange, rotation or their combination, none of the twenty
selected reversal comparisons exhibited a definite interchange of merger
and retained-core outcomes on either grid. This does not exclude changes
involving unresolved configurations.

For the initial material covariances, §3 supplies a more direct
comparison. The two placements start with identical marker positions and
hence identical position covariances, yet their simulated late material
classifications can differ.

\hypertarget{e.5.-two-moment-crossover-scaling-and-gaussian-ring-residuals}{%
\subsubsection{E.5. Two-moment crossover scaling and Gaussian-ring
residuals}\label{e.5.-two-moment-crossover-scaling-and-gaussian-ring-residuals}}

The two-moment scaling associated with table 6 was

\[
\Pi(d)=
\frac{\Delta G_{2,\mathrm{iso}}\,[e_{\rm bg}+e_p(d)]}
     {[T_{\rm ref}E(d)]^2\,W
       [r_w/(d-r_w)]^2},
\qquad T_{\rm ref}=12,
\]

with the reference value \(\Pi=1.50\) calibrated on \(P_4\). Here
\(E(d)\) is the uncompensated bare-core strain scale, \(e_{\rm bg}\) is
the prescribed background strain and \(e_p=(1-\eta)E\) uses the nominal
compensation fraction

\[
\eta=-\frac{\mathcal W[q_{\rm sh}]}{\mathcal W[q_{\rm core}]}.
\]

Using the radial weighting in (5), the two quantities characterising the
outer-placement shield are

\[
W=\frac{\mathcal W[|q_{\rm sh,O}|]}{\mathcal W[q_{\rm core}]},
\qquad
r_w=\frac{\mathcal W[r|q_{\rm sh,O}|]}
           {\mathcal W[|q_{\rm sh,O}|]}.
\]

These quantities enter a strain scaling, not an exact exterior-field
evaluation for profiles with non-compact tails.

The gain contrast \(\Delta G_{2,\mathrm{iso}}\) compares the two
placements in separate weak-strain experiments on isolated vortices. The
gain was \(G_{2,\mathrm{iso}}=m_2(12)/e_{\rm ext}\), where
\(e_{\rm ext}\) is the applied strain and

\[
m_2^2=
\frac{2\sum_j r_j|\widehat q_2(r_j)|^2}
     {\sum_j r_j|\widehat q_0(r_j)|^2}.
\]

The angular Fourier coefficients of total PV were sampled at 180
azimuths on each of ten radii between 0.35 and 1.25.

For a measured difference \(X(d)\), a sign change bracketed by
successive separations \(d_j,d_{j+1}\) gives the interpolated location

\[
d_j-\frac{X(d_j)(d_{j+1}-d_j)}
{X(d_{j+1})-X(d_j)}.
\]

The first root is the first zero encountered as separation increases.
Selecting a negative-to-positive crossing instead can select a different
root. In one resting, purely negative Gaussian-ring case, the PV-mode
difference changed from positive to negative at 3.367 and from negative
to positive at 3.990. The material-elongation difference changed sign
only at 4.467. The two-moment estimate of 3.861 was closer to the second
PV-mode root than to either of the other targets. The transferred
\(P_4\) comparator in table 6 was introduced retrospectively and
requires no additional isolated-vortex integration for a new profile.

The Gaussian-ring controls also qualify the placement and source
comparisons in Appendix E.2. In two wide-separation cases the mean
receiving-ring effect accounted for only 35.0\% and 41.1\% of the
simultaneous-placement contrast. The single-negative and double-Gaussian
constructions differed in bare-core exponent and ring geometry as well
as in the presence of a positive compensating lobe. They do not isolate
the effect of that lobe.

For the close, counterclockwise double-Gaussian case with the more
compact pair of rings, the absolute elongation-budget residual for
\(OO\) on \(256^2\) reached 0.03842 over \(0\leq t\leq12\) and 0.03733
over \(0\leq t\leq16\). These residuals concern the integrated source
allocation. The measured elongation endpoints and the initial-field
interaction in (14) are distinct quantities.

\hypertarget{appendix-f.-two-radius-alignment-sensitivity-contact-convergence-and-recovery-windows}{%
\subsection{Appendix F. Two-radius alignment sensitivity, contact
convergence and recovery
windows}\label{appendix-f.-two-radius-alignment-sensitivity-contact-convergence-and-recovery-windows}}

\hypertarget{f.1.-complete-core-centroid-alignment-tests}{%
\subsubsection{F.1. Complete-core centroid alignment
tests}\label{f.1.-complete-core-centroid-alignment-tests}}

The angle in (21) depends on how a complete core is defined. Weighting
its centroid by a higher power of \(T\) suppresses the far tail. A
radial label initially supported entirely within the velocity-matched
disk has zero initial angular-rate difference relative to that disk.
Sensitivity to the centre definition and the radius used to determine it
has also been found in tropical-cyclone diagnostics (Nguyen, Molinari \&
Thomas 2014, figures 8--9). We therefore distinguish a change in the
position of a reference centre from a relative displacement of material
sampled at two specified radii.

We examined the dependence on this choice by rotating the sampling
points of the two marker populations about their midpoint at each output
time. The rotation imposes the same \(\eta_{R_s}\) in the \(II\) and
\(OO\) configurations while leaving the velocity fields fixed. Each
placement in turn supplies the target angle.

Using the original spiral markers and transported positive-core
centroids, both alignment directions reversed the sign of the
accumulated positive-core radial contrast in all 20 selected comparisons
at time 24. Using centroids weighted by the instantaneous \(T^4\) gave
no such two-direction sign changes. Independently transporting the
initial profile \(f^4\) gave nine.

These operations differ under hyperviscosity and spectral truncation.
The complete-core moment calculation also uses a coordinate window
tapering between 8 and 11 in \(\max(|x|,|y|)\) to avoid the periodic
seam. The result includes the effects of the centre definition, spectral
projection, transport and windowing.

Restoring all velocity sources reduced the number of two-direction sign
changes to nine on the finer grid and ten on the primary grid. These
alignment experiments resample existing fields. Their sensitivity
motivates a measurement in which the complete-core reference cancels.

These sensitivities motivate the complete-core-independent two-radius
formulation (26)--(28) introduced in §4.4.

\hypertarget{f.2.-initial-contact-quadrature-convergence-and-formal-leading-order-classification}{%
\subsubsection{F.2. Initial contact, quadrature convergence and formal
leading-order
classification}\label{f.2.-initial-contact-quadrature-convergence-and-formal-leading-order-classification}}

Let \(F=\psi_I-\psi_O\) be the change of one ring streamfunction under
inward displacement. Equation (3) gives

\[
v_0(s)=F'(s)=-\frac{0.28}{s}
\left[
H\left(\frac{s-1.29}{0.52}\right)
-H\left(\frac{s-1.80}{0.52}\right)
\right].
\tag{29}
\]

At \(d=3.125\) the large disk extends to within 2.075 of the companion
centre, inside the changed-velocity region. The small disk avoids this
region. The receiving vortex's own ring has zero initial velocity change
on both disks.

Integrating the transverse velocity over the intersecting circular arcs
gives

\[
\Phi'(0)=\frac{4}{\pi R_b^2d}
  \int_{d-R_b}^{2.32}s v_0(s)\sqrt{1-c_s^2}\,\mathrm ds,
\qquad
c_s=\frac{s^2+d^2-R_b^2}{2sd}.
\tag{30}
\]

The continuum integral gives \(\Phi'(0)=-4.09486097226\times10^{-4}\)
for all 120 intersecting pairs. Their common first derivative follows
from the common geometry and ring-velocity change, independently of the
bare-core profile or environment.

The finite-node result depends on the radial nodes and their azimuthal
phases. In the present geometry, a node at radius \(\rho>0\) from the
receiving centre and local companion-pointing azimuth \(\vartheta\)
(§2.3) lies in the changed region precisely when

\[
\cos\vartheta>
\frac{d^2+\rho^2-2.32^2}{2d\rho}.
\]

The inner boundary at 1.29 cannot be reached here. For equal weights and
half-turn-related nodes with local azimuths
\(\vartheta_{j\ell}=\gamma_j+2\pi\ell/16\), put

\[
s_{j\ell}^2=d^2+\rho_j^2-2d\rho_j\cos\vartheta_{j\ell}.
\]

The small disk makes no contribution to the initial difference, and the
finite-node counterpart of (30) is

\[
\Phi'_{\rm nodes}(0)=
\frac{2}{128d}\sum_{j,\ell}
v_0(s_{j\ell})
\frac{d-\rho_j\cos\vartheta_{j\ell}}{s_{j\ell}} .
\]

With the explicit node placement \(\xi_j=1/2\), \(\gamma_j=0\) of §2.3,
the outermost three circles of the \(8\times16\) disk contain 1, 3 and 3
nodes inside the companion velocity-change support (7 nodes per disk; a
half-step shift \(\gamma_j=\pi/16\) would instead give 2, 2 and 2).
Evaluating the exact continuum velocity on this \(8\times16\) quadrature
yields \(-3.811753\times10^{-4}\), 6.91\% smaller in magnitude than the
continuous-disk integral \(-4.094861\times10^{-4}\). Refining the
equal-area quadrature mesh to \(n_r=16,32,64,128\) and \(256\) (with
\(n_a=2n_r\)) increases the contact count to 27, 113, 450, 1807 and 7212
nodes and converges monotonically to \(-4.066543\), \(-4.086983\),
\(-4.092895\), \(-4.094371\) and \(-4.094738\times10^{-4}\), confirming
that the 6.91\% offset is purely a finite-quadrature discretization step
prior to spectral truncation and velocity interpolation (the combined
grid-discretized rates are reported in table 1a).

In the other 364 pairs, \(d\geq3.4\). Both disks lie in an open region
of zero continuum velocity change, with a minimum gap of 0.03. The
initial \(\Phi'\) vanishes. For each source, the initial PV change is
either zero or locally constant. The advecting velocities agree there,
as do the PV gradients, so the difference of the initial PV tendencies
vanishes locally.

The minimum gap is smaller than the grid spacings \(24/176\simeq0.136\)
and \(24/224\simeq0.107\). To distinguish the continuum cancellation
from its sampled counterpart, let \(\boldsymbol D_R\) be the \(II-OO\)
difference of the initial right-minus-left mean velocities on the
symmetric quadrature of radius \(R\), using the spatially discretised
velocities. With \(\boldsymbol e_\perp=(-\sin\alpha,\cos\alpha)\), the
corresponding instantaneous angular rate is \[
\dot\Phi_{\rm sampled}(0)=
\frac{\boldsymbol e_\perp\cdot
  (\boldsymbol D_{R_b}-\boldsymbol D_{R_s})}{d}.
\] If \(\epsilon_R\) is the largest norm of the sampled velocity
difference over the initial nodes in the two disks of radius \(R\), then
\[
|\dot\Phi_{\rm sampled}(0)|
\leq\frac{2(\epsilon_{R_b}+\epsilon_{R_s})}{d}.
\] The axial mean residual in §2.2 uses a different projection and
marker pattern. It does not supply these two residuals or a bound on the
initial gradient error.

Let \(a_k=\Delta\partial_t u_k\) in complex velocity notation. Inverting
the source-tendency difference gives a homogeneous modified Helmholtz
field for each component of \(a_k\) within the disk. Its circular mean
is proportional to \(I_0(\kappa r)\), giving the area mean

\[
\langle a_k\rangle_R
=\frac{2}{R^2}\int_0^R I_0(\kappa r)r\,\mathrm dr\,
            a_k(\mathrm{centre})
=b(R)a_k(\mathrm{centre}).
\]

This is the disk mean-value relation for a modified Helmholtz field
(Kuznetsov 2021). The second derivative in (27) reduces to

\[
\Phi''_k(0)=[b(R_b)-b(R_s)]
\operatorname{Im}\left[
\frac{\delta a_k(\mathrm{centre})}{d e^{i\alpha}}
\right],
\tag{31}
\]

where \(\delta\) denotes the right-minus-left difference.

For finite positive \(L_d\),

\[
b(R)=\frac{2I_1(\kappa R)}{\kappa R}
=\sum_{m=0}^{\infty}
\frac{(\kappa R/2)^{2m}}{m!(m+1)!}
\]

is strictly increasing for \(R>0\). Hence \(b(R_b)-b(R_s)>0\) whenever
\(R_b>R_s>0\). Provided both radii remain inside the non-contact region,
changing the two receiving radii rescales every second-order source
contribution in (31) by the same positive factor. The signs and relative
ranking at this order are therefore independent of the chosen radii.
This property need not persist at third order or at finite time.

For oblique shear, taking half the difference between positive and
negative shear isolates the terms linear in the shear. For each ring
change, the ring transport and background-gradient response supply the
respective PV sources

\[
-U\partial_x[(\nabla^2-\kappa^2)F],
\qquad
-(K^2+\kappa^2)U\partial_xF.
\tag{32}
\]

Their sum is

\[
-U\partial_x[(\nabla^2+K^2)F].
\]

Thus ring transport and gradient response enter at the same derivative
order, and their explicit \(\kappa^2\) terms cancel in the combined PV
source. The inversion and receiving-disk averages still depend on
\(\kappa\). In 55 positive--negative shear comparisons, the response
cancelled 37.43--90.18\% of the combined ring contribution to the
half-difference.

On an unbounded resting plane, reflection about the line of centres
removes the second-order angular signal. The initial \(\beta\)
contribution induces an even velocity under midpoint inversion and
cancels in the right-minus-left difference. The periodic square
preserves reflection about its axes and diagonals, but not about an
arbitrary centre line. For 14 non-intersecting pairs without shear, the
static calculation gave a negative second-order square-domain correction
of magnitude approximately \((0.74\text{–}1.44)\times10^{-9}\). This
contribution vanishes on the unbounded plane. Its identification in the
initial-coefficient calculation does not imply that the ordinary
trajectory sampling resolves it.

For 240 pairs the first two orders cancel by symmetry in the
initial-coefficient calculation. The third-order expression includes
motion of the sampling points and changes of the centre lines as well as
the second time derivative of the velocity. Appendix B derives the
expression under the required right-differentiability assumptions. For
the actual non-integer core exponents and truncated transitions, we
evaluate the remaining terms by static spectral calculation. Their
interpretation as a third-order expansion of the continuum solution is
conditional on the regularity discussed there.

\textbf{Table 9. Initial deflection classified by contact, symmetry and
static spectral evaluation.} The assigned order refers to the sum of the
source contributions. Within each pair we compare absolute contributions
at that same order, not the onset time of each source separately. The
final column gives the sign of their sum. The third-order row uses the
formal coefficients of appendix B.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Initial geometry or symmetry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Pairs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Assigned order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Companion ring largest
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Companion core largest
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Net negative / positive
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Large disk intersects changed region & 120 & 1 & 120 & 0 & 120 / 0 \\
No intersection, oblique shear & 110 & 2 & 110 & 0 & 55 / 55 \\
No intersection, square-domain correction & 14 & 2 & 14 & 0 & 14 / 0 \\
First two orders cancel & 240 & 3 & 232 & 8 & 228 / 12 \\
\textbf{Total} & \textbf{484} & & \textbf{476} & \textbf{8} &
\textbf{417 / 67} \\
\end{longtable}

All eight exceptions to companion-ring dominance occurred at \(d=3.4\),
with \(\alpha=0^\circ,\sigma>0\) or \(\alpha=90^\circ,\sigma<0\), in A,
B, E and the reference profile. Four were \(DD\) and four were \(?D\).
At the same geometry, four matched pairs in C and D had a negative
companion-ring contribution of largest absolute magnitude but a positive
sum.

For example, in C at \(\alpha=90^\circ\), \(d=3.40\) and
\(\sigma=-0.025\), the negative companion-ring term and positive
companion-core term were the two largest terms of the formal third-order
calculation. The difference between their magnitudes was 23.3\% of the
larger magnitude, yet the positive sum of all six terms was only 0.454\%
of the sum of their absolute values. A clear ranking of the two largest
individual terms can therefore coexist with near cancellation of the
total.

In the 120 intersecting pairs the companion ring is the sole first-order
contributor by construction. The non-intersecting pairs provide a
different test. The companion ring ranks first in magnitude in 356 of
364: the 110 oblique-shear cases, the 14 square-domain corrections and
232 of the 240 third-order calculations. The overall count of 476
therefore combines contributions established at different orders and
with different numerical qualifications. The largest absolute term need
not determine the sign of the sum.

\textbf{Inclusion--exclusion lower-bound cross-check from table 10.}
Without joining individual pair identifiers, table 10 alone implies that
at \(t=1.60\) exactly \((463+465-4)/2=462\) pairs were led by the
companion ring on both grids, and at \(t=24\) exactly 374 pairs were led
by the receiving positive core on both grids (\(16+19+374+71+0+1=481\)
equals the agreement count). Inclusion--exclusion therefore guarantees
at least \(462+374-484=352\) pairs overall and at least \(352-120=232\)
non-contact pairs, consistent with the exact pair-joined counts of
363/484 and 304/364 reported in §4.4.

\hypertarget{f.3.-cross-condition-angular-differences-for-the-20-selected-reversals}{%
\subsubsection{F.3. Cross-condition angular differences for the 20
selected
reversals}\label{f.3.-cross-condition-angular-differences-for-the-20-selected-reversals}}

For the twenty previously identified reversals, define

\[
\mathcal D\Phi=\Phi_{DM}-\Phi_{MD}.
\tag{33}
\]

These twenty comparisons use 33 distinct matched pairs. Both their
selection and the subtraction order in (33) depend on the original late
outcomes. Nineteen reversals remained definite on refinement. The
exception was the bearing comparison involving \(OO\) in family C at
\(90^\circ\), \(d=3.825\), in negative shear, which became unresolved
(§3.2). We retain the original selection for the trajectory comparison.

As established in §3.2, both receiving disks are initially
non-intersecting in each of the 33 conditions. The absence of a
first-order term in (33) therefore holds separately at both conditions
of every comparison.

Appendix C gives the assigned orders for both conditions and their
difference. Fifteen differences have a non-zero second-order
coefficient. In the other five, both individual second-order
contributions vanish by symmetry and the difference is evaluated at
formal third order, subject to appendix B. When the individual leading
orders differ, the second-order difference uses the zero second-order
coefficient of the symmetric condition, not its third-order coefficient.

The companion ring supplied the largest negative contribution at the
assigned leading order in all twenty differences. Ranking absolute
contributions accumulated from initialisation instead gave the receiving
positive core first in all twenty at time 12. At time 24 the companion
positive core led in fifteen and the receiving positive core in five.

For each contrast we identified the minimum preceding its final crossing
into positive values through time 24. Over the interval from that
minimum to the crossing, the largest positive contribution to the
increase in \(\mathcal D\Phi\) came from the own ring in eleven
comparisons, the own core in six and the companion ring in three.
Ranking the instantaneous positive contributions at the crossing gave
the own core first in fourteen, the own ring in three and the companion
ring in three. Nine comparisons changed leader between the two
definitions.

The two individual angular contrasts need not recover for their
difference to increase. In all eleven comparisons led by the own ring
over the recovery interval, both \(\Phi_{DM}\) and \(\Phi_{MD}\)
decreased over that interval. They met at negative values because
\(\Phi_{MD}\) decreased further. In eight of the eleven comparisons both
individual contrasts decreased during every sampled interval.

In one such fine-grid comparison, the interval extended from
approximately 6.72 to 8.30. The changes in \(\Phi_{DM}\) and
\(\Phi_{MD}\) were \(-1.030\) and \(-1.928\) milliradians, respectively,
and the curves met near \(-3.228\) milliradians. Their difference
increased by 0.897 milliradians using the unrounded values. The own-ring
contributions were \(-0.010\) and \(-0.861\) milliradians, giving a
positive cross-condition contribution of 0.851 milliradians. The
increase in the difference arose predominantly from the more negative
own-ring contribution at \(MD\).

The recovery ranking depended on the endpoint threshold. Raising it from
zero to 0.001 and 0.01 radians reduced the number of own-ring leaders
from eleven to seven and zero.

An earlier comparison at a common output interval of 0.32 found that
\(\mathcal D\Phi\) entered its final strictly positive sampled interval
through time 24 earlier than \(\mathcal D L_s\) in all twenty
comparisons. The difference was 2.56--4.48 time units on the finer grid.
At thresholds of 0.01 in the respective angular and length units,
fourteen retained this ordering. These thresholds have no common
observational error calibration.

The sequence describes the realised trajectories of a subset selected by
its eventual outcomes. A forecast lead time cannot be inferred from this
ordering.

\hypertarget{f.4.-proposed-diagnostic-separating-ring-induced-field-from-material-sampling}{%
\subsubsection{F.4. Proposed diagnostic separating ring-induced field
from material
sampling}\label{f.4.-proposed-diagnostic-separating-ring-induced-field-from-material-sampling}}

For a fixed condition and time, let \(i,o\) denote the complete
\(II,OO\) evolutions. Define

\[
F_{xy}=F(u_x,G_y),
\]

where \(F\) is the own-ring angular projection inside the placement
difference in (27). The two ring-source velocity fields are taken from
evolution \(x\), and the receiving populations at both radii and their
centroid lines from evolution \(y\).

The symmetric field and sampling contrasts are

\[
\begin{aligned}
D_{\rm field}
&=\tfrac12(F_{ii}-F_{oi}+F_{io}-F_{oo}),\\
D_{\rm sample}
&=\tfrac12(F_{ii}-F_{io}+F_{oi}-F_{oo}),\\
D_{\rm field}+D_{\rm sample}
&=F_{ii}-F_{oo}.
\end{aligned}
\]

The interaction

\[
J=F_{ii}-F_{io}-F_{oi}+F_{oo}
\]

measures the dependence of the field effect on sampling geometry. It is
not an additional term in the sum.

Applying these contrasts within each condition before taking the
\(DM-MD\) difference would test the origin of the more negative own-ring
contribution described in Appendix F.3. The sampling contrast includes
changes in the locations and internal shapes of the material populations
and in the directions and lengths of their centroid lines. The existing
source budgets do not separate these effects.

\hypertarget{appendix-g.-historical-prediction-tests-sensitivities-and-parallel-simulation-ordering}{%
\subsection{Appendix G. Historical prediction tests, sensitivities and
parallel-simulation
ordering}\label{appendix-g.-historical-prediction-tests-sensitivities-and-parallel-simulation-ordering}}

\hypertarget{g.1.-historical-trainingtransfer-collections-and-completion-bound-identities}{%
\subsubsection{G.1. Historical training/transfer collections and
completion-bound
identities}\label{g.1.-historical-trainingtransfer-collections-and-completion-bound-identities}}

The historical training collection crossed ten families with four
environments, three separations and four ring treatments. Its
\((p,L_d,\alpha)\) combinations were

\[
\begin{array}{llll}
(1.8,2.4,0^\circ), &(2.0,3.0,25^\circ),\\
(2.2,3.6,50^\circ), &(2.4,2.4,75^\circ),\\
(2.6,3.0,100^\circ), &(2.8,3.6,125^\circ),\\
(1.7,2.8,15^\circ), &(2.1,2.2,62.5^\circ),\\
(2.5,3.4,112.5^\circ), &(2.9,2.6,155^\circ).
\end{array}
\]

Its initial separations were 3.10, 3.45 and 3.80. The treatments were no
ring, an inner ring with velocity coefficient 0.16, and the two
placements with coefficient 0.28 in (3). Thus the historical training
population included changes in amplitude as well as changes in
placement. The fixed-amplitude training comparison in Appendix G.3
removes the former variation.

\textbf{Table G.1 (reference copy of Table 12). Collections used in
prediction.} All counts refer to configurations.

\begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
Collection & Total & \(D\) & \(M\) & Unresolved \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Historical training, ten families & 480 & 233 & 104 & 143 \\
Historical transfer, two families & 60 & 15 & 35 & 10 \\
Five held-out families & 160 & 94 & 17 & 49 \\
Separate reference family & 32 & 17 & 4 & 11 \\
\end{longtable}

For the historical ten-family evaluation we omitted one complete family
at a time, fitting the binary models only on definite configurations in
the other nine. For the separate historical transfer test we fitted on
the complete historical training collection of definite configurations,
without refitting on the transfer profiles. The transfer collection
contained 24 intermediate-amplitude quintic-ring configurations and 36
Gaussian-ring configurations. The latter used an additional negative PV
contribution of the form

\[
-A_g\exp\left[-\left(\frac{r-r_g}{0.35}\right)^2\right]
H\left(\frac{r-0.60}{0.35}\right),
\]

where \(A_g\) and \(r_g\) specify the amplitude and radius. The transfer
labels lacked the additional boundary-margin condition of §2.4. Both
historical collections had known outcomes when the new prediction
experiment was designed.

The five new families were held out as combinations of \(p,L_d\) and
\(\alpha\) relative to the historical fitting collection. The bare-core
parameters of A, B and C had also been used in the different
unequal-width experiment of §4.3; its outcomes were not assigned to the
new configurations. The four environment types were represented in
training.

The five new families were predicted using the 337 definite historical
training configurations. For the separate reference family, the
corresponding historical family was excluded from training. The protocol
required initial and early-motion measurements through time 12, followed
by storage of the pre-specified linear and full-quadratic predictions
for all 192 new configurations before continuing the integrations to
112. The run records place prediction before continuation, and the
archived prediction file matches the stored pre-continuation copy. This
ordering applies to the new configurations, not to the historical
collections whose outcomes were already known.

The early classification summary reports two retained cores at all
\(732\times4=2928\) observations at \(t=0,4,8,12\). A two-core
classification is a stronger condition than the absence of an early
merger, which would also allow an unresolved frame. Neither condition
establishes that approach had not begun. The \(\mathsf{BM}\) comparison
measures the conditional increment after early motion has been observed.

The logistic models use an \(L^2\) penalty, inverse penalty parameter 1
and the limited-memory BFGS optimiser. Standardisation is fitted on the
training data of each comparison. The quadratic model includes all
squares and pairwise products of the standardised variables, followed by
a second training-set standardisation. For binary prediction we fit only
definite outcomes but also produce probabilities for unresolved
configurations. There is no class reweighting or subsequent probability
calibration. Prescribed ring position, family identity, bare-core
exponent and terminal measurements are excluded from the predictors.

The binary outcome is \(y=1\) for merger and \(y=0\) for two retained
cores. We evaluate the Brier improvement

\[
g=\frac1n\sum_{i=1}^n
 [(p_{0i}-y_i)^2-(p_{1i}-y_i)^2],
\]

where \(p_0\) and \(p_1\) are predictions without and with the
circulation measurements. Positive values favour their inclusion. We
also report the area under the receiver operating characteristic curve
(AUC), expected calibration error (ECE) in ten equal-width probability
bins, and classifications at a merger probability of at least 0.5.

For unresolved configurations, define

\[
g_i(y)=(p_{0i}-y)^2-(p_{1i}-y)^2.
\]

The lower completion bound adds \(\min\{g_i(0),g_i(1)\}\) for each
unresolved configuration to the definite contributions. The upper bound
uses the corresponding maximum. Both sums are divided by the full
collection size \(N\). These bounds retain the fitted predictions and
allow either binary completion at each unresolved configuration, without
refitting. They are not confidence intervals and do not assume that all
unresolved states are delayed mergers or persistent pairs.

For the set \(\mathcal U\) of unresolved configurations, the interval
width satisfies

\[
g_{\rm high}-g_{\rm low}
=\frac{2}{N}\sum_{i\in\mathcal U}|p_{0i}-p_{1i}|.
\]

This follows from \(g_i(1)-g_i(0)=-2(p_{0i}-p_{1i})\). The interval
therefore also measures how strongly the forecasts differ on
configurations excluded from the definite-case score.

\hypertarget{g.2.-historical-tests-of-the-initial-measurements}{%
\subsubsection{G.2. Historical tests of the initial
measurements}\label{g.2.-historical-tests-of-the-initial-measurements}}

In a preliminary six-family comparison, adding circulation reduced both
the Brier score and the AUC, with complete velocities and with a Jovian
resolution proxy. Only four of six families improved in Brier score in
each test (Appendix G.6).

The larger historical ten-family evaluation gave linear initial-only
Brier scores of 0.14965 for \(\mathsf B\), 0.10297 with \(S_{\rm net}\),
0.08853 with \(S_{\rm in}\) and 0.08169 with both. The quadratic scores
were 0.17326 and 0.06150 without and with the two measurements.

Each of the ten omitted historical families improved in the full-field
linear comparison. AUC increased from 0.8111 to 0.9015, whereas ECE
increased from 0.0626 to 0.0956. The completion interval for the linear
improvement, including all 143 unresolved configurations, was
\([-0.00954,+0.08980]\). Thus the improvement in the definite-case Brier
score was accompanied by a larger binned calibration error and was not
guaranteed under every binary completion.

Among the 120 same-amplitude historical pairs, 44 had both outcomes
definite. Thirty were \(DD\), nine were \(DM\) and five were \(MD\). The
linear augmented model correctly ordered nine of the fourteen changing
pairs and none of the five \(MD\) pairs. The quadratic model correctly
ordered thirteen, although it classified both members correctly at 0.5
in only five.

Transfer also depended on the ring function. Among 35 definite
Gaussian-ring cases, the linear Brier score was 0.09310 with the net
circulation measurement alone and 0.11117 with both measurements. Thus
the advantage of the two-measurement model in the ten-family comparison
did not extend to every profile class. Appendix G.6 distinguishes this
subset from the pooled transfer scores and the alternative preprocessing
conventions.

\hypertarget{g.3.-sensitivity-to-observation-time-feature-subset-amplitude-range-three-class-fit-and-vorticity-network}{%
\subsubsection{G.3. Sensitivity to observation time, feature subset,
amplitude range, three-class fit and vorticity
network}\label{g.3.-sensitivity-to-observation-time-feature-subset-amplitude-range-three-class-fit-and-vorticity-network}}

At observation times 4, 8 and 12, the linear \(\mathsf{BM}\)
improvements were 0.01874, 0.04289 and 0.03198. The quadratic values
were 0.00325, 0.00360 and 0.01239. Time 12 remained the principal
comparison.

The additional value of circulation also depended on which early-motion
variables were supplied. On the same 111 definite configurations at time
12, the linear and quadratic improvements, respectively, were
\(+0.05971\) and \(+0.08593\) with mean log aspect ratio alone,
\(+0.04589\) and \(+0.05423\) with the four motion variables alone, and
\(+0.03750\) and \(+0.04562\) with the nine initial measurements and
mean log aspect ratio. Adding the three absolute left--right differences
in \(Y,C,S_T\) to \(\mathsf{BM}\) gave circulation improvements of
\(+0.03237\) and \(+0.01857\). These comparisons retain the same
historical fitting population and change the conditioning measurements.

Restricting training to the 138 definite historical configurations with
the same ring amplitude as the new experiment gave time-12
\(\mathsf{BM}\) scores of \(0.08267\to0.07512\) for the linear model and
\(0.05341\to0.04402\) for the quadratic model. The circulation
improvements, calculated before rounding, were 0.00756 and 0.00940,
compared with 0.03198 and 0.01239 under mixed-amplitude training. The
corresponding initial-only improvements under restricted training were
0.00954 and 0.02884.

The smaller conditional improvements do not indicate worse absolute
performance: both \(\mathsf{BM}\) fits and both augmented fits had lower
scores under restricted training. The restriction changes the number and
composition of training configurations as well as the amplitude range,
so it does not isolate an effect of amplitude alone.

The historical leave-family-out comparison gives a further limitation.
When both fitting and evaluation were restricted to the same amplitude,
the 138 definite historical configurations gave initial-only
improvements of \(-0.00210\) and \(+0.01789\) for the linear and
quadratic models, respectively. With the early-motion snapshot the
corresponding improvements were \(+0.00256\) and \(-0.00228\). These are
within-collection results, distinct from transfer to the five new
families.

With the principal training collection, the linear \(\mathsf{BM}\)
improvement was \(-0.0140\) in the resting environment and \(+0.1115\)
in negative shear. All sixteen definite configurations of family D
retained two cores. In family B the quadratic improvement was
\(-0.05327\), with an upper completion bound of \(-0.02811\). Even the
most favourable binary completion in that family did not give a positive
quadratic improvement.

A separate fit treated unresolved outcomes as a third window state.
Training used all 480 historical configurations and evaluation used all
160 new configurations, including the 49 unresolved cases. For class
probabilities \(p_{ik}\) and observed class \(y_i\), the loss was \[
\mathrm{BS}_3=\frac1{160}\sum_{i=1}^{160}
\sum_{k\in\{D,M,?\}}
\left(p_{ik}-\mathbf 1_{\{y_i=k\}}\right)^2 .
\] Adding circulation to \(\mathsf{BM}\) changed the linear score from
0.49885 to 0.47512, an improvement of 0.02374, and the quadratic score
from 0.36463 to 0.41592, a deterioration of 0.05130. This comparison
changes the prediction target and the training population. It is
distinct from the binary completion bounds, which keep the original
fitted probabilities fixed.

We also conditioned on an early vorticity-network measurement adapted
from De et al.~(2023). With the recorded network variables added to
\(\mathsf{BM}\), the circulation improvement was \(+0.01371\) for the
linear model and \(-0.00709\) for the quadratic model. Replacing the
recorded time-12 network level by the specified initial level, while
retaining its change, gave retrospective improvements of \(+0.01492\)
and \(-0.01102\), respectively. Appendix G.6 describes the measurement,
the deviation from the specified parameterisation and the other network
comparisons. Neither network variable enters the principal comparison in
tables 13--15.

\hypertarget{g.4.-resolution-sensitivity-and-the-separate-reference-family}{%
\subsubsection{G.4. Resolution sensitivity and the separate reference
family}\label{g.4.-resolution-sensitivity-and-the-separate-reference-family}}

All 192 new configurations were subsequently integrated on the finer
grid with the original predictions held fixed.

In the five-family test, \(OO\) in B under negative shear at \(d=3.125\)
changed from merger to unresolved. At time 108 and the highest
threshold, the smaller retained population decreased from 94/128 to
86/128. All eleven changing pairs remained definite. In the reference
family, \(II\) at \(d=3.625\) and 3.825 in the \(\beta\) environment
changed from unresolved to two retained cores.

\textbf{Table 16. Sensitivity of the time-12 \(\mathsf{BM}\) comparison
to the outcome grid.} The reference family uses a different training
exclusion and remains separate. Common-definite scores retain only
outcomes confirmed on both grids.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Evaluation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Unresolved or inconsistent
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Linear improvement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Quadratic improvement
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Five families, primary & 94 & 17 & 49 & +0.03198 & +0.01239 \\
Five families, common definite & 94 & 16 & 50 & +0.03222 & +0.01141 \\
Reference, primary & 17 & 4 & 11 & +0.14281 & +0.18077 \\
Reference, refined & 19 & 4 & 9 & +0.13040 & +0.16505 \\
\end{longtable}

The conditional improvement signs for \(\mathsf{BM}\) in table 14
persist on the common-definite five-family subset. In the separate
reference family the primary-grid completion intervals are
\([+0.07473,+0.10683]\) and \([+0.11802,+0.11907]\). This family gives a
substantially more favourable result than the five-family aggregate.

These computations test sensitivity to the outcome labels at fixed
predictions. The finer-grid velocities were not used to retrain the
models.

\hypertarget{g.5.-ordering-two-parallel-simulations-by-early-marker-separation}{%
\subsubsection{G.5. Ordering two parallel simulations by early marker
separation}\label{g.5.-ordering-two-parallel-simulations-by-early-marker-separation}}

The distance between the original populations permits a different
prediction test. Given two parallel simulations of the same condition,
choose the placement with the smaller \(d_m\) at an early time as the
one expected to merge. In the five held-out families, this rule
correctly ordered four of the eleven changing pairs at time 12. It uses
the two distances alone, unlike the single-configuration probability
models in table 15.

In the 33 conditions selected for appendix C, \(II\) was nearer at time
12 in every case. The rule therefore favoured the same placement in
seventeen \(MD\) and sixteen \(DM\) conditions. At times 20 and 24 it
agreed with the subsequent ordering in all 33, consistent with the
displacement balances in §4.1. This agreement need not persist. For C at
\(90^\circ\), \(d=3.40\) in negative shear, \(\Delta d_m\) changed from
\(-0.81927\) at time 24 to \(+0.40325\) at 32 and back to \(-1.32264\)
at 48. Its late outcome was \(MD\). These comparisons are retrospective.

Time 24 was selected after examining the orientation experiment. To
assess transfer, two additional profiles, \((p,L_d)=(2.18,3.08)\) and
\((2.56,2.91)\), were combined with bearings
\(15^\circ,60^\circ,105^\circ,150^\circ\), separations 3.50 and 3.75 and
the four environments. The nearer placement at times 12 and 24 was
recorded before the late integrations. Eligibility required both
placements to retain two cores at every four-unit observation through
24.

\textbf{Table 17. Correct ordering by smaller early marker separation.}
Scores are conditional on a definite change of material outcome.
Eligibility for the common comparison was defined using observations
through time 24. The time-12 score on an eligible subset is therefore a
retrospective comparison on the same set of pairs, not an eligibility
rule available at time 12.

\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Comparison & At \(t=12\) & At \(t=24\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Orientation experiment, all changing pairs & 29/63 & 63/63 \\
Orientation experiment, eligible changing pairs & 29/41 & 41/41 \\
Historical same-amplitude changing pairs & 4/14 & 11/14 \\
Historical eligible changing pairs & 4/12 & 9/12 \\
Two additional profiles, eligible changing pairs & 6/11 & 11/11 \\
\end{longtable}

All three historical failures at 24 were \(DM\). Their \(\Delta d_m\)
values were \(-0.0152,-0.2466,-0.1792\) at that time. On the four-unit
observation schedule used for the ordering test, the first subsequent
positive readings occurred at 28, 32 and 32, respectively. These are
sampled times, not continuous crossing times. Refinement retained the
eventual outcomes.

Of the 64 additional pairs, 56 met the early eligibility condition.
Their late outcomes were six \(MD\), five \(DM\), eighteen \(DD\) and 27
pairs containing unresolved outcomes. The eight ineligible pairs
included two further \(DM\) pairs and six with unresolved outcomes.
Across all thirteen changing pairs the counts were six and thirteen at
times 12 and 24.

The recorded time-24 rule correctly ordered the eleven eligible changing
pairs in the two additional profiles. These are different pairs from the
eleven in table 15. The 63/63 result in the orientation experiment
describes the collection used to select the time, whereas the historical
cases exhibit three failures at that time. All these tests require both
parallel simulations. They do not identify in advance which pairs will
have different definite outcomes, and they do not constitute a forecast
for a single observed encounter.

\hypertarget{g.6.-preliminary-six-family-transfer-and-vorticity-network-comparisons}{%
\subsubsection{G.6. Preliminary six-family, transfer and
vorticity-network
comparisons}\label{g.6.-preliminary-six-family-transfer-and-vorticity-network-comparisons}}

The preliminary six-family experiment had 21 mergers, 38 two-core
outcomes and 13 unresolved configurations. On the 59 definite
configurations, adding the circulation measurements reduced the
complete-field Brier score from 0.12451 to 0.09357, while AUC decreased
from 0.8885 to 0.8747. With a Jovian wind-resolution proxy, the scores
changed from 0.11135 to 0.09822 and AUC from 0.8872 to 0.8684. Only four
of six families improved in Brier score in each comparison. For the
resolution proxy the reported binary completion interval for the
improvement was \([-0.01348,+0.03673]\).

The historical transfer collection contained 24 quintic-ring and 36
Gaussian-ring configurations. Fifteen of the former and 35 of the latter
had definite outcomes. For all 50 definite configurations combined,
using the traceless axial strain in table 11 gave \(0.13502\to0.10256\)
for the linear initial-only model and \(0.34445\to0.07124\) for the
quadratic model.

With the historical uncorrected axial projection, the augmented
quadratic score was 0.07158 with standardisation before and after
quadratic expansion, compared with 0.06871 under the earlier
preprocessing. Changing the axial projection and changing the
standardisation are distinct operations. None of these pooled scores
describes the Gaussian cases alone.

The network comparison in Appendix G.3 adapts the high-in-degree
statistic of De et al.~(2023), whose two documented systems involved
mergers. We use a fixed central \(25\times25\) array of nodes with
spacing \(3\Delta x\). For source node \(i\) and receiving node \(j\),
the directed weight is

\[
w_{ij}=\frac{|\zeta_i|(3\Delta x)^2}
                  {2\pi|\boldsymbol x_i-\boldsymbol x_j|},
\qquad w_{ii}=0,
\]

using non-periodic Euclidean distance and total relative vorticity
\(\zeta=\nabla^2\psi-\partial_yU\). We retain edges strictly above the
95th percentile of the full matrix. The statistic \(N_t\) is the mean
in-degree of the 32 highest-ranked nodes.

The recorded forecasts used \((N_t,N_t-N_0)\) rather than the specified
\((N_0,N_t-N_0)\). These parameterisations contain the same information
but need not yield identical regularised fits. Appending the recorded
variables to \(\mathsf B\) gave linear and quadratic circulation
improvements of \(+0.01667\) and \(-0.00194\), respectively, in the five
held-out families. Appending them to \(\mathsf{BM}\) gave \(+0.01371\)
and \(-0.00709\). Both comparisons use an observation at time 12.

The retrospective calculation with the specified parameterisation and
\(\mathsf{BM}\) gave \(+0.01492\) and \(-0.01102\) in the five-family
test. In the historical transfer collection, the corresponding lower
binary completion bounds changed from \(-0.00025,-0.00428\) to
\(+0.00084,+0.00341\). The network parameterisation does not affect the
principal comparison, which uses neither network variable.

\hypertarget{appendix-h.-observational-processing-and-synthetic-sparse-sampling-specifications}{%
\subsection{Appendix H. Observational processing and synthetic
sparse-sampling
specifications}\label{appendix-h.-observational-processing-and-synthetic-sparse-sampling-specifications}}

\hypertarget{h.1.-juno-fourth-perijove-north-polar-circulation-analysis}{%
\subsubsection{H.1. Juno fourth-perijove north-polar circulation
analysis}\label{h.1.-juno-fourth-perijove-north-polar-circulation-analysis}}

The wind retrievals associated with Juno's fourth perijove provide two
nearly contemporaneous estimates of the circulation in the north polar
region. The derived vectors lie on a grid of approximately 45 km, while
the tracking window is approximately 225 km across (Ingersoll et
al.~2022). Each wind retrieval is derived from an image pair 16 minutes
apart, and the two retrievals (n0103 and n0204) are separated by about
eight minutes.

The analysis used 34 derived wind files for each retrieval. The nominal
centre was recorded as grid bin \((603,405)\) in the wind-product
indexing. At both 2,000 and 3,000 km the nominal profiles reported full
circular sampling for both retrievals. We use the planar circulation
estimate \(\Gamma(r)=2\pi r\overline V_\theta(r)\). The two retrievals
and the variations of centring, smoothing and screening sample the same
polar scene. They are not independent vortex encounters.

\textbf{Table H.1 (reference copy of Table 18). North-polar circulation
from two wind retrievals during the same Juno passage.} Positive
tangential velocity is counterclockwise. The final column is the number
of closed-ring estimates under changes in centring, smoothing and
screening.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Retrieval
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\overline V_\theta(2000\ {\rm km})\), m s\(^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\overline V_\theta(3000\ {\rm km})\), m s\(^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\Gamma(3000)-\Gamma(2000)\), m\(^2\) s\(^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Closed estimates
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
n0103 & 42.25 & 14.69 & \(-2.541\times10^8\) & 81/81 \\
n0204 & 39.92 & 18.73 & \(-1.486\times10^8\) & 63/81 \\
\end{longtable}

All 81 closed estimates for n0103 and all 63 for n0204 gave negative
circulation differences. The other 18 requested variants for n0204 did
not yield closed estimates and are not assigned a sign. The ranges among
the closed estimates were approximately \([-3.051,-1.953]\times10^8\)
and \([-2.464,-1.248]\times10^8\ {\rm m^2\,s^{-1}}\), respectively.
These ranges describe sensitivity to processing choices, not confidence
intervals. Both nominal mean tangential velocities remained positive in
each retrieval. For concentric circles in the planar representation,
Stokes' theorem gives

\[
\Gamma(3000\ {\rm km})-\Gamma(2000\ {\rm km})
=\int_{\rm annulus}\zeta\,\mathrm dA.
\]

The negative difference corresponds to negative area-integrated relative
vorticity in this representation, not a reversal of the mean tangential
wind. Interpretation on the planetary surface requires a consistent
metric for the contours and projected wind components. The nominal
magnitudes differ by approximately 52\% of their mean.

The agreement in sign supports detection of an outer relative-vorticity
contribution in this passage, with appreciable uncertainty in its
magnitude. The two radii do not reproduce the three measurement radii in
(34). The estimates neither determine the PV content of a deep vortex
column nor distinguish an individual cyclone's outer circulation from a
band shared by neighbouring cyclones or the common polar background.

\hypertarget{h.2.-oceanic-coverage-upper-bounds-and-divergence-free-non-uniqueness}{%
\subsubsection{H.2. Oceanic coverage upper bounds and divergence-free
non-uniqueness}\label{h.2.-oceanic-coverage-upper-bounds-and-divergence-free-non-uniqueness}}

Satellite and glider observations of the Lofoten vortex in 2023
(Damerell, Bosse \& Fer 2025) supported absorption of one neighbouring
eddy, while the fate of another remained uncertain. Sampling the
published map in figure 8(a) revealed gaps on both candidate \(1.5R\)
circles. This image-based coverage check does not reconstruct the
missing velocities. Water-mass observations in the East Australian
Current (Rykova \& Oke 2022) illustrate a different ambiguity: an
apparent horizontal merger of two anticyclonic vortices can involve
vertical rearrangement of the original water masses. Evidence of
subsequent material fate and coverage of the initial circulation are
separate observational requirements.

For a single approximately 50 km-wide SWOT swath, the geometric
requirement that a circle of diameter \(4.6R\) fit within the swath is

\[
R\leq\frac{50}{4.6}\ {\rm km}\simeq10.87\ {\rm km}.
\]

This is a necessary width condition. The placement of the vortex
relative to the swath and gaps in usable observations impose further
restrictions.

A separate coverage assessment used quality-controlled velocity profiles
at 60 m from six Spray gliders in the CALYPSO observations. Using the
study-selected cutoff 2022-03-29 00:00 UTC (set at the start of the
reported 29 March--1 April 2022 window; the Scripps Level-3
\texttt{binnedCalypso} Spray product supplies the observed velocity
profiles and does not itself assign a confirmed merger timestamp), the
six Spray trajectories (trajectories 8--13, 10 m depth bins; 60 m layer,
identical profile support at 20, 30, 60 and 100 m) contained 36 profiles
in the preceding 24 hours and 111 in 72 hours. The 2 km UTM 31N
candidate-centre grid (\(x=428\)--\(550\) km, \(y=4394\)--\(4552\) km;
4,960 points) was formed by a 25 km expansion around the combined
72-hour glider envelope of Slocum gliders 0128 and 0129 together with
the six Spray gliders, while the 60 m velocity coverage maxima were
evaluated strictly from the six Spray gliders using 360 discrete azimuth
points per circle on the \(1.15R\) and \(2.30R\) rings (\(R=10\) km) and
a spatial support radius of \(3+2/\sqrt{2}\simeq4.414\) km (3 km
physical support plus the half-diagonal grid relaxation). At each
candidate centre, the discrete two-ring coverage is the minimum of the
two ring coverages, and the domain maximum across all 4,960 centres is
37.2\% (134/360, 24 h) and 75.0\% (270/360, 72 h) on the 360-azimuth
grid (compared with 37.04\% and 75.14\% for continuous-arc union at the
same 4.414 km relaxed radius). These are coverage estimates, not
circulation measurements. The simulated-field sampling experiment in
§5.4 and Appendix H.3 used the subset of 27 unique station positions
(deduplicated by rounding longitude and latitude to four decimal places,
retaining the first original coordinate) within \(3.2R\) of the
reference origin \((2.7426^\circ\text{E}, 40.3988^\circ\text{N})\) in
the 24-hour selection.

An unsampled arc can leave circulation non-unique even among
divergence-free velocity fields. Let \(r_o\) denote the outer
measurement radius and suppose that an arc has a two-dimensional
neighbourhood disjoint from the spatial supports of all measurements.
Choose a smooth angular function \(h\) supported in the missing arc,
with non-zero integral, and a smooth radial function \(\chi\) equal to
one near \(r_o\). Restrict their joint support to this neighbourhood,
away from the inner measurement circle. Set

\[
\delta\psi=A(r-r_o)\chi(r)h(\theta),
\qquad
\delta\boldsymbol u=\nabla^\perp\delta\psi.
\]

The velocity perturbation vanishes near all measured stations and has
zero divergence. On the target circle,
\(\delta V_\theta=\partial_r\delta\psi=Ah(\theta)\), so

\[
\delta\Gamma(r_o)=Ar_o\int h(\theta)\,\mathrm d\theta.
\]

For a fixed, non-zero inner circulation, the change of the single-vortex
ratio entering (34) is therefore

\[
\delta S_{{\rm net},i}
=-\frac{Ar_o\int h(\theta)\,\mathrm d\theta}
{\Gamma_i(r_{\rm in})}.
\]

The change in the two-vortex average carries a factor of one half if the
other ratio is unchanged. For adaptive measurement radii, the peak-speed
determination imposes an additional condition.

Let \(W(r)\) be the unperturbed mean tangential velocity, with a unique
maximum at \(R_i\), and let \(\mathcal R\) be the radial support of its
perturbation, excluding \(R_i\). A sufficient condition for both
\(W+\delta W\) and \(W-\delta W\) to retain this maximum is

\[
\sup_{r\in\mathcal R}|\delta W(r)|
<W(R_i)-\sup_{r\in\mathcal R}W(r).
\]

For the discrete peak search in §5.1, it suffices to preserve the
maximising sample and the three values used for interpolation. With the
radii and inner circulation fixed, the two perturbation signs give
opposite signs of the single-centre circulation ratio precisely when

\[
|\delta\Gamma(r_o)|
>
|\Gamma_0(r_o)-\Gamma_0(r_{\rm in})|,
\]

where \(\Gamma_0\) denotes the unperturbed circulation. Non-uniqueness
of the outer circulation alone does not ensure a change of sign of the
ratio.

For the 24-hour sampling geometry, a constructed example used a 125.4°
missing arc and a base field with peak-speed radius 10 km. Perturbations
changing the outer circulation by approximately
\(\pm690.5\ {\rm m^2\,s^{-1}}\) left the station velocities and
peak-speed radius unchanged. The two values of the single-centre
measurement were

\[
1-\frac{\Gamma(23\ {\rm km})}{\Gamma(11.5\ {\rm km})}
=-0.11752
\qquad\text{and}\qquad
+0.04469.
\]

The peak-radius constraint is consequential. For a different base field
with measured peak-speed radius 10.994 km, a sign change on the same
fixed circles disappeared when the radii were recomputed from the peak.
The successful construction concerns the sign of the adaptive ratio at
the tested centre, not a reversal of the outer circulation itself or
necessarily of the two-centre average.

\hypertarget{h.3.-synthetic-sparse-sampling-operator-and-station-sharing-definition}{%
\subsubsection{H.3. Synthetic sparse-sampling operator and
station-sharing
definition}\label{h.3.-synthetic-sparse-sampling-operator-and-station-sharing-definition}}

We used the 27-station geometry from the 24-hour interval to sample
simulated initial velocity fields. The station positions come from the
observations; the velocities and subsequent merger labels in this
experiment come from the model. The supplemental two-circle designs
targeted \(1.15R\) and \(2.30R\). The three-circle designs additionally
sampled \(1.55R\). In the 48-point glider route for an individual
vortex, the three circles received 15, 15 and 18 additional points,
respectively. A separate shared budget supplied 24 additional points to
each vortex.

\textbf{Table H.2 (reference copy of Table 19). Recovery of the inner
circulation measurement and prediction scores under alternative sampling
designs.} Positive counts and sign agreement use all 480 historical
simulated fields. The quadratic Brier scores use the 337 definite
outcomes in the reported ten-fold comparisons. The first two rows use
complete-field circulation with the historical and shared baselines,
respectively. The sampling tests retained dense-field baseline
information rather than applying the same observation mask to all
predictors.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Sampling design
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Additional points per vortex
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Positive \(S_{\rm in}\) estimates
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Correct sign
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Brier score
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Complete velocity field (historical baseline, Appendix G.2) & --- & 249
& 100\% & 0.06150 \\
Complete velocity field (unified sparse-test baseline) & --- & 249 &
100\% & 0.06343 \\
Original 27-station geometry & 0 & 2 & 48.54\% & 0.09020 \\
Two circles & 48 & 0 & 48.13\% & 0.08723 \\
Three-circle glider route & 48 & 62 & 61.04\% & 0.06255 \\
Three uniformly sampled circles & 48 & 248 & 99.38\% & 0.06601 \\
Two circles, shared budget & 24 & 0 & 48.13\% & 0.08985 \\
Three circles, ten gliders shared & 24 & 46 & 57.71\% & 0.08628 \\
Three circles, twelve gliders shared & 24 & 8 & 49.79\% & 0.07945 \\
Three uniform circles, shared budget & 24 & 193 & 88.33\% & 0.06539 \\
\end{longtable}

The three-circle glider route with 48 additional points per vortex
recovered 293 of 480 signs. Its performance on positive values was
considerably poorer. The complete fields contain 249 positive and 231
non-positive values. At least \(293-231=62\) of the agreements must
therefore be positive. Since the route produced only 62 positive
estimates, it recovered exactly

\[
\frac{62}{249}=24.9\%
\]

of the positive reference values, missing the other 187. Its overall
sign agreement of 61.04\% thus masks a strong asymmetry in recovery.

In the synthetic sparse-sampling operator (evaluated on a single fixed
random realisation across all 480 simulated fields), the 27-station
pattern was scaled by the two-vortex mean complete-field peak-speed
radius \(\bar R\) and mean peak tangential speed \(\overline V_{\max}\)
and independently randomly rotated for each vortex core. A common
Gaussian rigid-translation perturbation per vortex core (standard
deviation \(0.05\bar R\), rather than independent per-station jitter)
was applied to the velocity-sampling coordinates, with independent
Gaussian velocity-component noise of standard deviation
\(0.04\overline V_{\max}\). At each target circle (\(1.15\bar R\),
\(1.55\bar R\) and \(2.30\bar R\)), each of 720 equally spaced azimuths
was assigned the noisy velocity of its nearest station using the rotated
but unshifted nominal station coordinates. The station-sharing statistic
is the fraction of all \(480\times2\times720=691,200\)
field--vortex--azimuth evaluations in which the \(1.15\bar R\) and
\(1.55\bar R\) rings selected the identical nearest station; for the
48-point three-circle glider route this fraction was 51.1\%. Because the
comparison uses a single random realisation and retains dense-field
baseline features, small Brier differences between routes cannot be
interpreted as stable superiority of the glider route. The route failed
both design targets: at least 85\% overall sign recovery and no more
than 15\% station sharing. Uniform three-circle sampling at the same
per-vortex budget gave 477 correct signs and no reported sharing between
these two radii.

If two measurement circles use identical non-zero weighted means of
tangential velocity because they share the same samples and weights,
their estimated circulation ratio is determined by the radius ratio
alone. For the inner-band measurement this gives

\[
1-\frac{1.55}{1.15}\simeq-0.348.
\]

Partial sharing does not imply this exact degeneracy in every
configuration. Nevertheless, the two-circle design with 48 additional
points per vortex recovered none of the positive inner-band signs,
despite agreement in the sign of \(S_{\rm net}\) in 462 of 480 fields.
Sampling the outer circle well cannot substitute for resolving the
intermediate radius.

The augmented score of 0.06255 for the three-circle glider route is
numerically close to the complete-field score of 0.06150, despite poor
sign recovery. Conversely, the uniform design recovered the sign in
99.38\% of fields but had a higher Brier score than the glider route.
The prediction and measurement criteria therefore select different
designs.

There is a further limitation to comparison with the complete-field
reference. The reported quadratic baseline without circulation was
0.16490 for the original 27 stations and the three 48-point-per-vortex
designs, compared with 0.17326 in the complete-field analysis of
Appendix G.2. Under the unified sparse-test baseline---combining the
nine dense-field baseline predictors from the sparse-sampling suite
(\texttt{calypso\_focus48}) with the two complete-field circulation
ratios---the complete-field leave-family-out quadratic score is
\(0.06343\) (above the single-realisation glider-route score of
\(0.06255\)), reversing the apparent ordering; the difference therefore
cannot be interpreted as stable superiority of any sampling design.

For an observational deployment, sign and magnitude recovery should be
assessed directly, alongside the outcome score. All competing
measurements, including the baseline and any early-motion measurements,
require the same spatial masks, timing constraints and error model. The
scores in table 19 do not establish prediction performance for oceanic
encounters.

\clearpage\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25588875}.\end{document}